\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
colorlinks=true, linkcolor={blue!45!black}, citecolor={blue!45!black}, urlcolor={blue!45!black}, pdftitle={Predictive Contraction in the Smoluchowski--Kramers Limit: Initial-Velocity Experiments and Inherited Fisher Geometry}, pdfauthor={Edan-David Eyon} }

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathsf E}
\newcommand{\cG}{\mathsf G}
\newcommand{\cF}{\mathsf F}
\newcommand{\Tr}{\operatorname{tr}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Id}{I_d}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}

\title{Predictive Contraction in the Smoluchowski--Kramers Limit:\\
Initial-Velocity Experiments and Inherited Fisher Geometry}
\author{Edan-David Eyon\\[-1pt]
  {\small\href{https://orcid.org/0009-0007-8000-2821}{ORCID: 0009-0007-8000-2821}}}
\date{\small 29 December 2026}

\begin{document}
\maketitle
\begin{abstract}
How much can one delayed position measurement reveal about the initial velocity of a Langevin particle? Let \(\lambda\) be the velocity relaxation time and \(z=\sqrt\lambda V_0\) the thermally scaled velocity. For a known start, smooth drift on the torus and a fixed delay \(\tau>0\), the leading statistical effect of a launch is a shift of the starting point by \(\sqrt\lambda z\). In particular, the Fisher matrix for \(z\) at zero is \(\lambda\) times the starting-position Fisher matrix of the overdamped diffusion, up to \(o(\lambda)\). The same matrix gives the leading squared Hellinger distance and relative entropy between bounded launch labels, and the mutual information for a Maxwell input. We prove this by comparing two inertial particles with the same initial value of \(X+\lambda V\), then controlling the endpoint density and its derivatives. We also obtain uniform estimates as \(\tau\to0\) with \(\lambda/\tau\to0\). At \(\tau=c\lambda\) for fixed \(c>0\), an exact Euclidean position retains a nontrivial Gaussian limit experiment for bounded Lipschitz drift in positive dimension. Independent Gaussian readout noise of fixed positive variance makes the Maxwell information decay linearly in \(\lambda\).
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction and main results}
\label{sec:introduction}

Convergence of a trajectory does not by itself imply loss of information about its initial state. For example, the observation \(\varepsilon Z\) converges to zero while revealing \(Z\) exactly for every \(\varepsilon>0\). A statistical formulation of the Smoluchowski--Kramers limit must therefore compare the observation laws indexed by the initial velocity, rather than infer information loss from convergence of positions.

We observe one position at time \(\tau\), knowing the starting point \(x\). In free space without drift, changing the initial velocity from zero to \(z/\sqrt\lambda\) translates that observation by
\[
       \sqrt\lambda\,(1-e^{-\tau/\lambda})z.
\]
The standard deviation of the position noise in one coordinate is of order one at fixed positive time and of order \(\sqrt\lambda\) at \(\tau=c\lambda\). For fixed \(z\ne0\), the separation from rest vanishes in the first experiment and has a positive limit in the second. Section~2 gives the exact comparison.

For nonlinear drift a translation of the observed position need not reproduce the launch law. Instead, consider a second particle released from rest at \(x+\sqrt\lambda z\). The two particles start with the same value of \(Y=X+\lambda V\). They can be driven by the same Brownian motion, in which case their slow coordinates differ only through the drift. A change of measure bounds the remaining discrepancy between their endpoint laws. This comparison explains why the relevant derivative of the overdamped transition law acts on its \emph{starting point}.

\subsection*{Methodology and contributions}
Edan-David Eyon initiated the research by asking what information about past motion is lost in a Markovian description of position. He requested a Lean formalization and a comparison of its statements with the intended observations. Eyon understands the main ideas and results. OpenAI ChatGPT models developed the mathematical formulation and proofs, wrote the manuscript and Lean code, compared related work and carried out internal checks. No further human verification of individual proofs or references is claimed. The work has not undergone external peer review.

The companion archive (version 0.1.4) contains the Lean~4.33.0 sources, dependency versions, build records and a guide to all numbered results. The guide identifies hypotheses, results used in combination and differences between written and formal arguments. No empirical data or simulations were used.

\subsection{Langevin dynamics}

Write
\[
\lambda:=\frac{m}{\gamma},
\qquad
D:=\frac{k_B T}{\gamma}.
\]
Assume \(D>0\) and \(\lambda>0\). Here \(m\) is mass, \(\gamma\) the friction coefficient, \(T\) the absolute temperature and \(k_B\) Boltzmann's constant. We keep \(D\) fixed as \(\lambda\downarrow0\). Write \(W\) for standard \(d\)-dimensional Brownian motion. For a drift \(b:\R^d\to\R^d\) we consider
\begin{equation}
\label{eq:langevin}
\dd X_t^\lambda=V_t^\lambda\,\dd t,
\qquad
\dd V_t^\lambda
=
\frac{-V_t^\lambda+b(X_t^\lambda)}{\lambda}\,\dd t
+
\frac{\sqrt{2D}}{\lambda}\,\dd W_t.
\end{equation}
The overdamped limiting diffusion is
\begin{equation}
\label{eq:overdamped}
\dd \bar X_t=b(\bar X_t)\,\dd t+\sqrt{2D}\,\dd W_t.
\end{equation}

When the state space is the torus \(\T^d=\R^d/(2\pi\mathbb Z)^d\), we take \(b\) to be periodic and perform pathwise calculations on a chosen lift to \(\R^d\).  Endpoint densities on \(\T^d\) are always taken with respect to normalized Haar measure
\[
m(\dd y):=(2\pi)^{-d}\,\dd y.
\]

For fixed \(X_0=x\), the physically natural initial-velocity parameter is
\begin{equation}
\label{eq:zscale}
z:=\sqrt{\lambda}\,v.
\end{equation}
A Maxwellian conditional velocity has
\[
V_0\sim N\!\left(0,\frac{D}{\lambda}\Id\right),
\qquad\text{equivalently}\qquad
Z:=\sqrt{\lambda}V_0\sim N(0,D\Id).
\]

\subsection{Velocity experiment}

For fixed \(x\), lag \(\tau>0\), and parameter \(z\in\R^d\), define
\begin{equation}
\label{eq:vel-experiment}
P_{\lambda,z}^{x,\tau}
:=
\Law\!\left(
X_\tau^\lambda
\,\middle|\,
X_0^\lambda=x,\;
V_0^\lambda=\frac{z}{\sqrt{\lambda}}
\right).
\end{equation}
The law in \eqref{eq:vel-experiment} is defined by solving the dynamics from the displayed deterministic initial state. It is defined for every \(x,z\); it does not require choosing a conditional-law version on a null event. The corresponding statistical experiment is
\[
\cE_{\lambda,\tau}^{\mathrm{vel},x}
:=
\{P_{\lambda,z}^{x,\tau}:z\in\R^d\}.
\]
When a compact parameter set \(K\subset\R^d\) is imposed, we write \(\cE_{\lambda,\tau}^{\mathrm{vel},x}|_K\).

The experiment is prior-free. A prior is imposed only when mutual information is considered, and is always independent of the driving Brownian motion. In particular, the Maxwell prior is a prescribed initial law; no invariant distribution for the full nonlinear process is assumed.

\subsection{Distances and Le Cam convention}

All logarithms are natural, and information is measured in nats. Relative entropy is \(\KL(P\Vert Q)=\int\log(\dd P/\dd Q)\,\dd P\) when \(P\ll Q\), and is infinite otherwise. If \(P,Q\) are probability measures dominated by a common measure, define
\[
H^2(P,Q)
:=
\frac12\int(\sqrt{\dd P}-\sqrt{\dd Q})^2
=
1-\int\sqrt{\dd P\,\dd Q},
\]
and
\[
\norm{P-Q}_{\mathrm{TV}}
:=
\sup_A\abs{P(A)-Q(A)}
=
\frac12\int\abs{\dd P-\dd Q}.
\]
We use Pinsker's inequality in the form
\begin{equation}
\label{eq:pinsker}
\norm{P-Q}_{\mathrm{TV}}
\le
\sqrt{\frac12\KL(P\Vert Q)}.
\end{equation}

For experiments \(\cE=\{P_\theta:\theta\in K\}\) and \(\cF=\{Q_\theta:\theta\in K\}\), define the deficiency
\[
\delta_K(\cE,\cF)
:=
\inf_{\mathsf K}
\sup_{\theta\in K}
\norm{\mathsf K P_\theta-Q_\theta}_{\mathrm{TV}},
\]
where the infimum is over Markov kernels from the observation space of \(\cE\) to that of \(\cF\).  The Le Cam distance is
\[
\Delta_K(\cE,\cF)
:=
\max\{\delta_K(\cE,\cF),\delta_K(\cF,\cE)\}.
\]
If the two experiments have the same observation space, the identity kernel gives
\begin{equation}
\label{eq:lecam-id}
\Delta_K(\cE,\cF)
\le
\sup_{\theta\in K}\norm{P_\theta-Q_\theta}_{\mathrm{TV}}.
\end{equation}

\subsection{Fixed-time contraction theorem}

For \(b\in C^\infty(\T^d;\R^d)\), let \(p_\tau(y\mid a)\) be the overdamped transition density relative to normalized Haar measure. Define its starting-position Fisher matrix by
\begin{equation}
\label{eq:I-pos}
\cI_\tau^{\mathrm{pos}}(x)
=\int_{\T^d}p_\tau(y\mid x)\,
\nabla_x\log p_\tau(y\mid x)\,
\nabla_x\log p_\tau(y\mid x)^\top\,m(\dd y).
\end{equation}
The derivative is with respect to the starting point, not the observed endpoint. For each fixed \(\tau>0\), ellipticity and compactness make this matrix finite.

\begin{theorem}[Fixed-time initial-velocity experiment]
\label{thm:main}
Let \(b\in C^\infty(\T^d;\R^d)\), fix \(x\in\T^d\) and \(\tau>0\), and let \(K\subset\R^d\) be compact. With \(P_{\lambda,z}=P_{\lambda,z}^{x,\tau}\), as \(\lambda\downarrow0\),
\begin{align}
H^2(P_{\lambda,z},P_{\lambda,z'})
&=\frac{\lambda}{8}(z-z')^\top\cI_\tau^{\mathrm{pos}}(x)(z-z')+o_K(\lambda),\label{eq:main-overview-H}\\
\KL(P_{\lambda,z}\Vert P_{\lambda,z'})
&=\frac{\lambda}{2}(z-z')^\top\cI_\tau^{\mathrm{pos}}(x)(z-z')+o_K(\lambda),\label{eq:main-overview-KL}
\end{align}
uniformly for \(z,z'\in K\). For all sufficiently small positive \(\lambda\), the family has a density differentiable at every \(z\), and its Fisher matrix for \(z\), evaluated at \(z=0\), satisfies
\begin{equation}
\label{eq:main-overview-Fisher}
\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)
=\lambda\cI_\tau^{\mathrm{pos}}(x)+o(\lambda).
\end{equation}
Moreover, \(\cE_{\lambda,\tau}^{\mathrm{vel},x}|_K\) is at Le Cam distance \(O_K(\sqrt{\lambda})\) from a parameter-independent experiment. Under the Maxwell prior \(Z=\sqrt{\lambda}V_0\sim N(0,D\Id)\),
\begin{equation}
\label{eq:main-overview-MI}
I(V_0;X_\tau^\lambda\mid X_0=x)
=\frac{D\lambda}{2}\Tr\cI_\tau^{\mathrm{pos}}(x)+o(\lambda).
\end{equation}
\end{theorem}

\paragraph{How to read the coefficients.}
If the endpoint likelihood ratio relative to a common reference has first variation \(a\), its square root has first variation \(a/2\). Squaring the difference of two such square roots and using our factor \(1/2\) gives the coefficient \(1/8\) in \eqref{eq:main-overview-H}. The second derivative of \(r\log r\) at one is one, giving \(1/2\) in \eqref{eq:main-overview-KL}. These are additive uniform expansions. When the two labels approach one another, the theorem does not assert that the remainder divided by the displayed quadratic term tends to zero.

\paragraph{What needs to be controlled.}
The proof in \cref{sec:hellinger,sec:outer-entropy} uses a likelihood ratio with a moving reference. Let \(q_{\lambda,\tau}(y\mid a)\) be the inertial position density with initial data \((a,0)\), let \(Q_\lambda=P_{\lambda,0}\), and put \(S_\lambda=\nabla_a\log q_{\lambda,\tau}(\cdot\mid a)|_{a=x}\). For every fixed finite \(p\ge2\),
\[
\frac{\dd P_{\lambda,z}}{\dd Q_\lambda}
=1+\sqrt{\lambda}\,z^\top S_\lambda+\rho_{\lambda,z},
\qquad
\norm{\rho_{\lambda,z}}_{L^p(Q_\lambda)}=O_K(\lambda).
\]
The score \(S_\lambda\) converges uniformly to \(\nabla_x\log p_\tau(\cdot\mid x)\). A stronger remainder estimate retaining its dependence on \(z\) permits both integration against the Maxwell prior and an ordinary derivative at \(z=0\). These are separate steps: a finite-separation Hellinger expansion alone would not justify either entropy asymptotics or differentiation in the parameter.

The superscript \(\mathrm{vel}\) identifies the experiment, not an unscaled parameter. Fisher information for the physical velocity \(v\) equals \(\lambda\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)=\lambda^2\cI_\tau^{\mathrm{pos}}(x)+o(\lambda^2)\) at \(v=0\), by the change of variables \(z=\sqrt{\lambda}v\). Mutual information is unchanged by that invertible change of parameter. Uniform contraction over the entire velocity-label space does not hold in general. For \(d>0\), the free Euclidean example below stays at Le Cam distance at least \(1/4\) from every parameter-independent experiment when all labels are allowed.

\subsection{Kinetic times, overlap, and proof organization}

On \(\R^d\), the free experiment depends only on \(u=\tau/\lambda\). Its Maxwell-prior information is \(dF(u)\), where
\[
F(u)=\frac12\log\!\left(1+\frac{(1-e^{-u})^2}{2u-4(1-e^{-u})+(1-e^{-2u})}\right).
\]
For bounded Lipschitz drift, the same endpoint experiment is the limit at \(\tau=c\lambda\). A comparison with the constant drift \(b(x)\) gives the stronger uniform estimate
\[
I(V_0;X_\tau^\lambda\mid X_0=x)
=dF(\tau/\lambda)+O(\sqrt{\lambda\tau}+\tau^2),
\qquad 0<\lambda\le\tau\le\tau_0,
\]
for an endpoint on \(\R^d\). A torus endpoint adds an error \(O(e^{-c/\tau})\). The same comparison holds conditionally in \(z\), giving prior-free Hellinger and relative-entropy estimates on the overlap \(\lambda\ll\tau\ll\lambda^{1/3}\), and absolute Le Cam matching whenever \(\tau\downarrow0\) and \(\lambda/\tau\to0\).

The overlap restriction belongs to that comparison argument, rather than to the final matching theorem. For smooth periodic drift on the torus, \cref{sec:matching} uses an endpoint-preserving perturbation of a baseline path to obtain a direct likelihood-ratio representation. With \(\kappa=\lambda/\tau\), its score satisfies
\[
\norm{s_{\lambda,\tau}^{\mathrm{vel}}-\sqrt\lambda\,s_\tau^{\mathrm{pos}}}_{L^p(P_{\lambda,0}^{x,\tau})}
\le C_p\sqrt\kappa\,(\tau+\kappa),\qquad 0<\lambda\le\tau\le\tau_0,
\]
for every fixed finite \(p\ge2\), uniformly in \(x\). Together with a quantitative likelihood-ratio remainder, this proves all four information-geometric matching laws throughout \(\tau\downarrow0\), \(\kappa\to0\); see \cref{thm:uniform-score,thm:full-matching}. Finite-separation geometry and a derivative-defined score are proved separately.

\paragraph{A route through the fixed-delay proof.}
The intermediate law is the \emph{kinetic} rest law started at \(x+\sqrt\lambda z\). In \cref{sec:erasure} the likelihood error in replacing the launch by this law is of order \(\lambda^{3/2}\) on bounded labels. In \cref{sec:kernel-stability} we pass to the overdamped limit in the derivative of the rest kernel. In this order of comparison no rate of convergence of the unshifted density to its limit is needed. \Cref{thm:velocity-LR} puts the two estimates together. \Cref{thm:main-H,thm:outer-MI,thm:outer-KL,thm:velocity-Fisher} then give the four conclusions. The short-delay argument in \cref{sec:matching} is separate because a fixed-time density lower bound deteriorates as \(\tau\downarrow0\).

\subsection{Relation to earlier work}

The high-friction reduction of phase dynamics to position dynamics has a long history. Kramers \cite{Kramers1940} studied Brownian motion in a force field. Titulaer \cite{Titulaer1978} treated the initial transient explicitly, including the choice of initial data for the reduced equation. This distinction matters here. A correction to initial data suggests a displacement, but the coefficient of an information distance requires comparing that displacement with the spread of the observation law.

Small-mass convergence and higher-order approximations for Langevin positions have been studied under substantially more general coefficients; see Birrell and Wehr \cite{BirrellWehr2020}. Blassel \cite{Blassel2026} derives overdamped limits for equilibrium models with position-dependent coefficients by hypocoercive estimates. Son, Le and Duong \cite{SonLeDuong} also prove total-variation rates for one-time laws in a mean-field Smoluchowski--Kramers model. Here we compare two kinetic laws with different thermal initial velocities. The overdamped starting-position Fisher matrix determines the leading coefficient in this comparison.

Bally and Caramellino \cite{BallyCaramellino2014} provide general criteria for controlling distances between densities of Wiener functionals. The proof below uses adapted endpoint shifts, normalized Girsanov likelihoods, and Banach-space differentiation to obtain Fourier decay on the torus with constant nondegenerate noise. For background on Malliavin calculus see Nualart \cite{Nualart2006}. For related work on solution derivatives in the Smoluchowski--Kramers approximation see Tan \cite{Nguyen2026}. Here we prove the initial-flow and density estimates directly.

Kostal \cite{Kostal2010} relates weak-signal information to input covariance and channel Fisher information. We justify this relation in a singular Langevin limit by controlling entropy and parameter derivatives. Reale and ChatGPT Astra \cite[Theorem~2.2]{Reale2026} already give the exact free delayed-phase information in their comparison with a split integrator. Appendix~B translates their normalization and computes the additional Maxwell information in a delayed path over one endpoint, to second order at fixed delay. The nonlinear fixed-time result here concerns one endpoint of the continuous dynamics.

\section{The exact free-particle experiment}

Set \(b\equiv0\) on \(\R^d\).  The velocity has stationary Maxwell marginal
\[
V_0\sim N\!\left(0,\frac{D}{\lambda}\Id\right),
\]
although, for \(d>0\), the free position itself has no normalizable stationary distribution on \(\R^d\).

\subsection{Exact Gaussian channel}

The explicit solution is
\begin{align}
V_t
&=
e^{-t/\lambda}V_0
+
\frac{\sqrt{2D}}{\lambda}
\int_0^t e^{-(t-s)/\lambda}\,\dd W_s,
\label{eq:free-V}\\
X_t-X_0
&=
\lambda(1-e^{-t/\lambda})V_0
+
\sqrt{2D}
\int_0^t
\left(1-e^{-(t-s)/\lambda}\right)\dd W_s.
\label{eq:free-X}
\end{align}

Define
\[
u:=\frac{\tau}{\lambda},
\qquad a(u):=1-e^{-u},\qquad
Q(u):=
2u-4(1-e^{-u})+(1-e^{-2u}).
\]

Here \(Q(u)=2\int_0^u a(r)^2\,\dd r>0\) for \(u>0\). The formulas also justify the stationarity distinction above. In \eqref{eq:free-V} the two independent centered Gaussian terms under Maxwell initialization have covariances \((D/\lambda)e^{-2t/\lambda}\Id\) and \((D/\lambda)(1-e^{-2t/\lambda})\Id\). In contrast, for any initial pair independent of future Brownian increments, the Gaussian term in \eqref{eq:free-X} gives
\[
\abs{\E e^{i\xi^\top X_t}}\le \exp\!\left(-\tfrac12 D\lambda Q(t/\lambda)\abs\xi^2\right).
\]
For every nonzero \(\xi\) this tends to zero as \(t\to\infty\). A time-independent position law would therefore have a characteristic function discontinuous at zero when \(d>0\).

We use \(y\) for the observed displacement \(X_\tau-x\) in the rescaling below. Write \(P_u^z\) for the law of \(Y_u=(X_\tau-x)/\sqrt{\lambda}\) at label \(z\).

\begin{theorem}[Exact thermally scaled velocity experiment]
\label{thm:free-experiment}
Condition on \(X_0=x\) and \(V_0=z/\sqrt{\lambda}\).  Then
\begin{equation}
\label{eq:free-cond}
X_\tau-X_0\mid z
\sim
N\!\left(
\sqrt{\lambda}(1-e^{-u})z,\,
D\lambda Q(u)\Id
\right).
\end{equation}
Consequently the experiment is statistically equivalent, by the invertible observation transformation \(y\mapsto y/\sqrt{\lambda}\), to
\begin{equation}
\label{eq:free-G}
\cG_u:
\qquad
Y_u\mid z
\sim
N\!\left(
(1-e^{-u})z,\,
DQ(u)\Id
\right).
\end{equation}
Its Fisher information matrix for \(z\) is
\begin{equation}
\label{eq:free-J}
\cJ(u)
=
\frac{(1-e^{-u})^2}{D\,Q(u)}\Id.
\end{equation}
For \(z,z'\in\R^d\),
\begin{equation}
\label{eq:free-KL}
\KL(P_u^z\Vert P_u^{z'})
=
\frac12
(z-z')^\top\cJ(u)(z-z').
\end{equation}
\end{theorem}

\begin{proof}
Equation \eqref{eq:free-cond} follows from \eqref{eq:free-X}.  For one coordinate, the conditional noise variance equals
\begin{align*}
2D\int_0^\tau
\left(1-e^{-(\tau-s)/\lambda}\right)^2\dd s
&=
2D\lambda
\int_0^u(1-e^{-r})^2\dd r\\
&=
D\lambda
\left[
2u-4(1-e^{-u})+(1-e^{-2u})
\right].
\end{align*}
Independence of coordinates gives the covariance in \eqref{eq:free-cond}. For the scaled observation,
\[
\nabla_z\log p_u^z(y)=\frac{a(u)}{D Q(u)}\bigl(y-a(u)z\bigr),
\]
where \(p_u^z\) is the Lebesgue density of \(P_u^z\). Taking the covariance gives \eqref{eq:free-J}. The expected log density ratio under \(P_u^z\) is \(a(u)^2\abs{z-z'}^2/(2D Q(u))\), since the cross term in the difference of squared residuals has mean zero.
\end{proof}

\begin{corollary}[Inner Gaussian experiment and outer contraction]
\label[corollary]{cor:free-inner-outer}
For every fixed \(c>0\),
\[
\cE_{\lambda,c\lambda}^{\mathrm{vel},x}
\equiv
\cG_c
\]
for every \(\lambda>0\).  At fixed \(\tau>0\),
\begin{equation}
\label{eq:free-J-outer}
\cJ(\tau/\lambda)
=
\frac{\lambda}{2D\tau}\Id
+
O(\lambda^2).
\end{equation}
Hence for every compact \(K\subset\R^d\),
\[
\sup_{z,z'\in K}
\KL(P_{\lambda,z}^{x,\tau}\Vert P_{\lambda,z'}^{x,\tau})
=
O_K(\lambda),
\]
and
\[
\sup_{z,z'\in K}
\norm{P_{\lambda,z}^{x,\tau}-P_{\lambda,z'}^{x,\tau}}_{\mathrm{TV}}
=
O_K(\sqrt{\lambda}).
\]
Thus the restricted fixed-\(\tau\) experiment is asymptotically equivalent to a parameter-independent experiment.
\end{corollary}

\begin{proof}
The first statement is immediate from \eqref{eq:free-G}.  Since
\[
Q(u)=2u-3+O(e^{-u}),
\qquad
(1-e^{-u})^2=1+O(e^{-u}),
\]
\eqref{eq:free-J-outer} follows from \(u=\tau/\lambda\).  The KL and TV bounds follow
from \eqref{eq:free-KL} and Pinsker's inequality.
\end{proof}

To see why compactness matters, fix \(d>0\) and any \(\lambda,\tau>0\). In the Gaussian experiment \eqref{eq:free-G} the mean ranges over all of \(\R^d\). Choose two labels whose means differ by \(\sqrt{8}\) standard deviations in one coordinate and agree in the others. Their squared Hellinger distance is \(1-e^{-1}>1/2\), so their total variation exceeds \(1/2\). Any kernel applied to a parameter-independent observation produces the same law for both labels. By the triangle inequality its error on at least one label is at least \(1/4\). The pair may depend on \(\lambda\).

\subsection{Maxwell-prior mutual information}

Let \(Z\sim N(0,D\Id)\).  Since \(V_0\mapsto Z=\sqrt{\lambda}V_0\) is invertible,
\[
I(V_0;X_\tau\mid X_0=x)
=
I(Z;X_\tau\mid X_0=x).
\]

\begin{proposition}[Exact crossover function]
\label[proposition]{prop:F}
Define
\begin{equation}
\label{eq:F-def}
F(u)
:=
\frac12
\log\left[
1+
\frac{(1-e^{-u})^2}{Q(u)}
\right].
\end{equation}
Then
\begin{equation}
\label{eq:MI-free-d}
I(V_0;X_\tau\mid X_0=x)
=
dF(\tau/\lambda).
\end{equation}
Moreover \(F\) is strictly decreasing on \((0,\infty)\),
\begin{equation}
\label{eq:F-small}
F(u)
=
\frac12\log\frac{3}{2u}
+
O(u)
\qquad
(u\downarrow0),
\end{equation}
and
\begin{equation}
\label{eq:F-large}
F(u)
=
\frac{1}{4u}
+
O(u^{-2})
\qquad
(u\to\infty).
\end{equation}
Consequently, at fixed \(\tau>0\),
\begin{equation}
\label{eq:MI-free-outer}
I(V_0;X_\tau\mid X_0=x)
=
\frac{d\lambda}{4\tau}
+
O(\lambda^2),
\end{equation}
while
\[
I(V_0;X_{c\lambda}\mid X_0=x)
=
dF(c)
\]
exactly for every \(\lambda>0\).
\end{proposition}

\begin{proof}
For an additive Gaussian channel \(Y=AZ+N\) with independent centered Gaussian input and noise of covariances \(C\) and \(\Sigma>0\), the difference of the output and noise entropies is
\[
I(Z;Y)=\tfrac12\log\frac{\det(\Sigma+ACA^\top)}{\det\Sigma}.
\]
For scalar input of variance \(v\) and signal column \(h\), the determinant ratio is \(1+v h^\top\Sigma^{-1}h\) by the matrix determinant lemma. We also use this form in \cref{sec:other-targets}. In \eqref{eq:free-G} the input covariance is \(D\Id\), so
\[
I(Z;Y_u)
=
\frac12
\log\det
\left[
\Id+
D\frac{(1-e^{-u})^2}{DQ(u)}\Id
\right],
\]
which gives \eqref{eq:MI-free-d}.

Let
\[
s(u):=\frac{(1-e^{-u})^2}{Q(u)}.
\]
Direct differentiation gives
\[
s'(u)
=
\frac{
2(e^u-1)e^u
\left(2ue^u-e^{2u}+1\right)
}{
\left(2ue^{2u}-3e^{2u}+4e^u-1\right)^2
}.
\]
All factors outside the parentheses are positive for \(u>0\), while
\[
2ue^u-e^{2u}+1
=
-2e^u(\sinh u-u)
<
0.
\]
Thus \(s\), and hence \(F\), is strictly decreasing.

Taylor expansion gives
\[
Q(u)
=
\frac23u^3-\frac12u^4+O(u^5),
\qquad
(1-e^{-u})^2=u^2+O(u^3),
\]
which yields \eqref{eq:F-small}.  The large-\(u\) expansion follows from \(Q(u)=2u-3+O(e^{-u})\).
\end{proof}

\paragraph{What spatial resolution does the inner signal require?}
Fix \(D>0\), \(c>0\), a known \(x\in\R^d\), and independent Maxwell input
\(Z=\sqrt\lambda V_0\sim N(0,D\Id)\). Suppose the sole observation is
\(X_{c\lambda}^\lambda+\xi_\lambda\), where
\(\xi_\lambda\sim N(0,s_\lambda^2\Id)\) is independent of the entire experiment.
Set \(a=1-e^{-c}\), \(A=Da^2\), \(V=DQ(c)>0\), and
\(r_\lambda=s_\lambda^2/\lambda\).
In the free model, subtracting \(x\) and dividing by \(\sqrt\lambda\) gives the
channel \(aZ+\eta\), with \(\eta\sim N(0,(V+r_\lambda)\Id)\) independent of \(Z\).
Subtracting conditional from marginal Gaussian entropy thus gives the exact answer in nats:
\[
 M_c(r_\lambda):= I(Z;X_{c\lambda}^\lambda+\xi_\lambda)
   =\frac d2\log\!\left(1+\frac{A}{V+r_\lambda}\right).
\]
In positive dimension there are three limits. As \(r_\lambda\to0\) the information
tends to the exact-readout value \(dF(c)\); as \(r_\lambda\to r\in(0,\infty)\)
it tends to \(M_c(r)\), strictly between zero and \(dF(c)\); as
\(r_\lambda\to\infty\) it tends to zero. In particular a sensor of fixed
variance \(s^2>0\) gives \(I/\lambda\to dA/(2s^2)\), by
\(\log(1+t)/t\to1\). This is a statement about one additive Gaussian readout
on \(\R^d\) with known start. A noisy initial-position measurement, rounding, and
a wrapped readout are different experiments.

\section{The bounded-force kinetic limit}\label{sec:inner}

We now return to nonlinear dynamics on \(\R^d\).  Assume throughout this section that \(b\) is globally bounded and globally Lipschitz:
\begin{equation}
\label{eq:b-bounded}
\norm{b}_\infty\le B<\infty.
\end{equation}

Fix \(x\in\R^d\), rescaled time \(s=t/\lambda\), and define
\begin{equation}
\label{eq:inner-rescale}
Y_s^\lambda
:=
\frac{X_{\lambda s}^\lambda-x}{\sqrt{\lambda}},
\qquad
U_s^\lambda
:=
\sqrt{\lambda}V_{\lambda s}^\lambda.
\end{equation}
Brownian scaling gives
\begin{equation}
\label{eq:inner-SDE}
\dd Y_s^\lambda=U_s^\lambda\,\dd s,
\qquad
\dd U_s^\lambda
=
-U_s^\lambda\,\dd s
+
\sqrt{\lambda}\,
b(x+\sqrt{\lambda}Y_s^\lambda)\,\dd s
+
\sqrt{2D}\,\dd B_s.
\end{equation}
The limiting integrated Ornstein--Uhlenbeck system is
\begin{equation}
\label{eq:IOU}
\dd Y_s=U_s\,\dd s,
\qquad
\dd U_s=-U_s\,\dd s+\sqrt{2D}\,\dd B_s.
\end{equation}

For fixed \(z\), let \(\mathbb P_{\lambda,z}^c\) be the law on \(C([0,c];\R^{2d})\) of \((Y^\lambda,U^\lambda)\) with \((Y_0^\lambda,U_0^\lambda)=(0,z)\), and let \(\mathbb Q_z^c\) be the corresponding law of \eqref{eq:IOU} with \((Y_0,U_0)=(0,z)\).

\begin{theorem}[Uniform comparison with integrated Ornstein--Uhlenbeck dynamics]
\label{thm:inner-exp}
For every fixed \(c>0\),
\begin{equation}
\label{eq:inner-KL}
\sup_{z\in\R^d}
\KL(\mathbb P_{\lambda,z}^c\Vert\mathbb Q_z^c)
\le
\frac{\lambda cB^2}{4D},
\end{equation}
and therefore
\begin{equation}
\label{eq:inner-TV}
\sup_{z\in\R^d}
\norm{\mathbb P_{\lambda,z}^c-\mathbb Q_z^c}_{\mathrm{TV}}
\le
B\sqrt{\frac{\lambda c}{8D}}.
\end{equation}
The comparison holds uniformly over all thermally scaled initial velocities. Every measurable target obtained from the path satisfies the same TV bound by data processing. In particular, the endpoint position experiment converges to \(\cG_c\).
\end{theorem}

\begin{proof}
On the Brownian space carrying the free solution \((Y,U)\) of \eqref{eq:IOU}, set
\[
\theta_s=\frac{\sqrt{\lambda}}{\sqrt{2D}}b(x+\sqrt{\lambda}Y_s),
\qquad
L=\exp\!\left(\int_0^c\theta_s\cdot\dd B_s
                 -\tfrac12\int_0^c\abs{\theta_s}^2\dd s\right).
\]
The deterministic bound \(\abs{\theta_s}^2\le\lambda B^2/(2D)\) gives Novikov's condition. Under the tilt by \(L\), \(B_s^*=B_s-\int_0^s\theta_r\dd r\) is Brownian and the \emph{same} pair \((Y,U)\) solves \eqref{eq:inner-SDE} with driver \(B^*\). Lipschitz uniqueness identifies its tilted law with \(\mathbb P_{\lambda,z}^c\). In \(\log L\), substituting \(\dd B=\dd B^*+\theta\dd s\) leaves a mean-zero stochastic integral plus half the control energy. Data processing under the map to the phase path now gives
\[
\KL(\mathbb P_{\lambda,z}^c\Vert\mathbb Q_z^c)
\le
\frac12
\E_{\mathbb P_{\lambda,z}^c}
\int_0^c\norm{\theta_s}^2\,\dd s
\le
\frac{\lambda cB^2}{4D}.
\]
Here \(\theta\) in the path expectation is the displayed function of the position coordinate. This proves \eqref{eq:inner-KL}, and \eqref{eq:inner-TV} follows from Pinsker. Neither bound depends on \(z\).  Data processing gives the result for measurable functions of the path.
\end{proof}

\begin{remark}[What the full path observes]
The phase-space path on \([0,c]\) contains \(U_0=z\). Its statistical experiment is therefore equivalent to observing \(z\) without error, for every \(\lambda\), and, when \(d>0\), its non-atomic Maxwell-prior mutual information is infinite. For \(d=0\), that information is zero. The position path alone also reveals \(z\) on every interval of positive length starting at zero, through its right derivative there. A position observation at time zero alone does not recover an unknown velocity. The path-law estimate above is useful because it controls \emph{delayed} targets after data processing; it is not itself a finite-information boundary-layer statement.
\end{remark}

\subsection{Inner mutual-information convergence}

Let \(Z\sim N(0,D\Id)\), and let \(\mathbb P_\lambda^c\) and \(\mathbb Q^c\) denote the corresponding joint laws of \(Z\) and the path under the forced and free inner systems.

\begin{lemma}[A chi-square bound for the inner change of measure]
\label[lemma]{lem:inner-chi}
For fixed \(c\),
\begin{equation}
\label{eq:inner-chi}
\chi^2(\mathbb P_\lambda^c\Vert\mathbb Q^c)
\le
\exp\!\left(\frac{\lambda cB^2}{2D}\right)-1.
\end{equation}
\end{lemma}

\begin{proof}
For each initial label \(z\), work on the underlying Brownian probability space with law \(\mathbb P_{\rm base}\). Let \(L=L_z\) be the normalized Girsanov likelihood whose tilted pushforward is the forced phase-path law at that label; the base pushforward is the free phase-path law. On this latent space,
\[
L
=
\exp\left(
\int_0^c\theta_s\cdot\dd B_s
-
\frac12\int_0^c\norm{\theta_s}^2\dd s
\right),
\]
with \(\norm{\theta_s}^2\le\lambda B^2/(2D)\).  Hence
\begin{align*}
\E_{\mathbb P_{\rm base}}L^2
&=
\E_{\mathbb P_{\rm base}}
\left[
\exp\left(
2\int_0^c\theta_s\cdot\dd B_s
-
2\int_0^c\norm{\theta_s}^2\dd s
\right)
\exp\left(
\int_0^c\norm{\theta_s}^2\dd s
\right)
\right]\\
&\le
\exp\left(\frac{\lambda cB^2}{2D}\right),
\end{align*}
because the first exponential is a mean-one stochastic exponential. Thus
\[
\chi^2(L_z\mathbb P_{\rm base}\Vert\mathbb P_{\rm base})
\le\exp\!\left(\frac{\lambda cB^2}{2D}\right)-1.
\]
Data processing under the phase-path observation, followed by the actual path-law identification, gives the same bound for each initial label. The bound is uniform in that label. Averaging the conditional chi-square bounds with the common initial prior proves \eqref{eq:inner-chi} for the joint label/path laws. This argument does not identify the observed path Radon--Nikodym derivative pointwise with the latent stochastic exponential; such an alternative identification would additionally use recovery of the driver from the full phase path.
\end{proof}

\begin{lemma}[Information difference under a common input marginal]
\label[lemma]{lem:info-diff}
Let \(P_{ZY}\) and \(Q_{ZY}\) have the same \(Z\)-marginal \(\mu\), and assume \(P_{ZY}\ll Q_{ZY}\).  Let
\[
i_Q(z,y)
:=
\log
\frac{\dd Q_{ZY}}{\dd(\mu\otimes Q_Y)}(z,y).
\]
Assume \(Q_{ZY}\ll\mu\otimes Q_Y\), \(i_Q\in L^2(Q_{ZY})\), and \(\chi^2(P\Vert Q)<\infty\), where \(\chi^2(P\Vert Q)=\int(\dd P/\dd Q-1)^2\,\dd Q\). Then both mutual informations are finite and
\begin{equation}
\label{eq:info-diff}
\abs{I_P(Z;Y)-I_Q(Z;Y)}
\le
\sqrt{\Var_Q(i_Q)}
\sqrt{\chi^2(P\Vert Q)}
+
\KL(P\Vert Q).
\end{equation}
\end{lemma}

\begin{proof}
Put \(L=\dd P_{ZY}/\dd Q_{ZY}\). Using the common \(Z\)-marginal,
\begin{align*}
I_P(Z;Y)
&=
\E_P i_Q
+
\KL(P_{ZY}\Vert Q_{ZY})
-
\KL(P_Y\Vert Q_Y).
\end{align*}
Subtract \(I_Q(Z;Y)=\E_Q i_Q\).  By data processing,
\[
0\le
\KL(P_{ZY}\Vert Q_{ZY})-\KL(P_Y\Vert Q_Y)
\le
\KL(P_{ZY}\Vert Q_{ZY}).
\]
Also,
\[
\abs{(\E_P-\E_Q)i_Q}
=
\abs{\E_Q[(L-1)(i_Q-\E_Qi_Q)]}
\le
\sqrt{\Var_Q(i_Q)}
\sqrt{\E_Q(L-1)^2}.
\]
Here \(\E_Q(L-1)=0\), which permits centering the information density. For finiteness, Cauchy--Schwarz gives \(\E_P\abs{i_Q}<\infty\), and \(\KL(P\Vert Q)\le\log(1+\chi^2(P\Vert Q))<\infty\). Thus \(\KL(P_{ZY}\Vert\mu\otimes Q_Y)=\KL(P_{ZY}\Vert Q_{ZY})+\E_Pi_Q\) is finite. Its relative-entropy chain rule justifies the information-radius identity above, with both terms finite. Combining the estimates proves \eqref{eq:info-diff}.
\end{proof}

\begin{corollary}[Universal one-point inner mutual information]
\label[corollary]{cor:inner-MI}
Under \eqref{eq:b-bounded}, for every fixed \(c>0\),
\begin{equation}
\label{eq:inner-MI}
I(V_0;X_{c\lambda}^\lambda\mid X_0=x)
\longrightarrow
dF(c)
\qquad
(\lambda\downarrow0),
\end{equation}
where \(F\) is defined in \eqref{eq:F-def}. The same argument applies to any fixed finite collection of inner sampling times.
\end{corollary}

\begin{proof}
Because \(Z=\sqrt{\lambda}V_0\) is an invertible transform of \(V_0\), it suffices to compute \(I(Z;Y_c^\lambda)\).  Apply \cref{lem:info-diff} to the joint forced and integrated-OU endpoint laws.  The reference information density is a quadratic polynomial in jointly Gaussian variables and hence lies in \(L^2\).  By \cref{thm:inner-exp,lem:inner-chi}, both the chi-square and KL error terms vanish. The limiting Gaussian channel is exactly the free inner channel \eqref{eq:free-G}, whose information is \(dF(c)\).  For a finite vector of positions, discard repeated times and the deterministic time-zero coordinate. If no times remain the information is zero. Otherwise the free conditional covariance is nonsingular by the kernel argument in \cref{prop:finite-inner}, so the reference information density again lies in \(L^2\). Apply the same bounds through the largest sampling time.
\end{proof}

\paragraph{Finite resolution under a bounded force.}
Keep the known Euclidean start, Maxwell input and independent Gaussian readout
of Section~2, with \(c>0\) fixed. Write \(I_b\) for the noisy endpoint
information under the bounded Lipschitz drift of this section, \(I_0=M_c(r_\lambda)\)
for its free counterpart, and \(e_\lambda=\exp(\lambda cB^2/(2D))-1\). Then
\[
 |I_b-I_0|\le \sqrt{d\,e_\lambda}+e_\lambda
 \quad\text{for every }s_\lambda^2\ge0 .
\]
Indeed, adjoining independent noise leaves the path-law chi-square divergence
unchanged. Taking the noisy endpoint is a measurable map, so conditional Jensen
and \cref{lem:inner-chi} bound the joint-law chi-square divergence by \(e_\lambda\).
The input marginals agree. For the free channel, in each coordinate the centered
information density equals \((H^2-G^2)/2\), where \(H\) is the standardized output
and \(G\) is the standardized total noise. They are jointly standard normal with
correlation \(\sqrt{(V+r_\lambda)/(A+V+r_\lambda)}\). Since
\(\operatorname{Cov}(H^2,G^2)=2(\E HG)^2\), the variance over the independent
coordinates is \(dA/(A+V+r_\lambda)\le d\). Now apply \cref{lem:info-diff} and
\(\KL\le\log(1+\chi^2)\le\chi^2\). The three limits of Section~2 therefore hold
for the forced endpoint as well. This absolute error does not determine the
coefficient for a sensor of fixed variance.

For fixed \(s^2>0\) there is a sharper conclusion:
\[
 I_b(Z;X_{c\lambda}^\lambda+\xi_\lambda)
 =\lambda\,\frac{dD(1-e^{-c})^2}{2s^2}+O(\lambda^{3/2}).
\]
To see this, drive the forced and free solutions with the same \(Z,W\), and use the
same readout noise. Their physical endpoint difference satisfies, pathwise,
\[
 \delta=\int_0^{c\lambda}(1-e^{-(c\lambda-t)/\lambda})b(X_t^\lambda)\,\dd t,
 \qquad \norm{\delta}\le B\lambda(c-1+e^{-c}).
\]
Denote the joint laws of \(Z\) and the centered noisy readout by \(P,Q\) (forced,
free). Conditional on \((Z,W)\) the two readouts are Gaussian with common covariance
\(s^2\Id\) and means differing by \(\delta\). The relative-entropy chain rule and
data processing give \(\KL(P\Vert Q)\le \E\norm{\delta}^2/(2s^2)=O(\lambda^2)\).

For the free law put \(m=\sqrt\lambda\,aZ\), \(v=s^2+\lambda V\),
\(w=v+\lambda A\). Its information density, up to a constant, is
\(i_Q(z,y)=-\norm{y-m}^2/(2v)+\norm{y}^2/(2w)\).
Writing \(Y\) for the centered free readout, the coupling gives the exact difference
\[
 i_Q(Z,Y+\delta)-i_Q(Z,Y)=
 \left\langle m/v+(1/w-1/v)Y,\delta\right\rangle
       +(1/w-1/v)\norm{\delta}^2/2 .
\]
Here \(\E\norm m=O(\sqrt\lambda)\), \(\E\norm Y=O(1)\), and
\(\abs{1/w-1/v}=O(\lambda)\). The expectation of the difference is
\(O(\lambda^{3/2})\), without assuming \(\delta\) independent of \(Y\) or \(Z\).
All displayed logarithms are integrable under both laws by their quadratic form and
the moment bounds. The common-input identity in the proof of \cref{lem:info-diff}
now yields
\(0\le I_b-I_0-(\E_P-\E_Q)i_Q\le\KL(P\Vert Q)\).
Finally \(I_0=\lambda dA/(2s^2)+O(\lambda^2)\) by the free formula. The remainder
here is for fixed \(c,D,d,B,s^2\); it is not uniform as \(s^2\downarrow0\).

\subsection{Exact delayed-path inner target}

For an exact delayed path observed over an interval of positive duration, \cref{prop:path-reduction} reduces the target to \((X_\tau,V_\tau)\). The two experiments are also equivalent for deterministic labels. The right derivative recovers the velocity, and solving the dynamics forward from that phase point with independent Brownian increments simulates the path by a kernel independent of the initial label. On the inner scale \(\tau=c\lambda\), this is equivalent under the invertible rescaling to \((Y_c^\lambda,U_c^\lambda)\).  Theorem
\ref{thm:inner-exp} therefore yields convergence of the associated joint experiment
to the integrated-OU pair \((Y_c,U_c)\), and \cref{lem:info-diff} gives convergence of the Maxwell-prior path information to the free profile \(dH(c)\).

Indeed, the free phase endpoint has a nonsingular conditional Gaussian covariance in positive dimension: its two noise kernels in each coordinate, \(1-e^{-(c-s)}\) and \(e^{-(c-s)}\), are linearly independent on \([0,c]\). Its information density is therefore a square-integrable Gaussian quadratic polynomial. The joint chi-square estimate in \cref{lem:inner-chi} passes to the phase endpoint by data processing, as required by \cref{lem:info-diff}. Total variation alone would not justify this information limit.

\section{Frozen-force comparisons and statistical experiments}
\label{sec:overlap}

The path comparison with zero force gives an error of order \(\sqrt{\tau}\). Two refinements improve it. The fluctuating part of the free information density vanishes at large inner times, and the constant drift \(b(x)\) changes the free endpoint only by a deterministic translation. Comparing with this constant drift therefore removes a first-order contribution to the path-law error.

\begin{lemma}[Variance of the free information density]
\label[lemma]{lem:free-info-L2}
Let \(i_c\) be the information density of the free endpoint channel under the Maxwell prior, and put \(\rho(c)=(1-e^{-c})^2/Q(c)\). Then
\begin{equation}
\label{eq:info-variance}
\Var(i_c)=\frac{d\rho(c)}{1+\rho(c)}\le\frac{C_d}{c},\qquad c\ge1.
\end{equation}
\end{lemma}
\begin{proof}
After whitening, one coordinate is \(Y=\sqrt\rho\,Z+N\), with independent standard normal variables \(Z,N\). Substitution into the Gaussian density ratio gives
\[
i_\rho-\E i_\rho
=\frac{\rho}{2(1+\rho)}(Z^2-N^2)
+\frac{\sqrt\rho}{1+\rho}ZN.
\]
The two terms are uncorrelated, with variances \(\rho^2/(1+\rho)^2\) and \(\rho/(1+\rho)^2\). Add the independent coordinates. The bound follows from \(\rho(c)=O(c^{-1})\), uniformly for \(c\ge1\).
\end{proof}

\begin{lemma}[Conditional comparison with the initial force frozen]
\label[lemma]{lem:frozen-force}
Suppose \(\norm b_\infty\le B\) and \(b\) is globally \(L\)-Lipschitz on \(\R^d\). For fixed \(X_0=x\), \(V_0=z/\sqrt\lambda\), let \(\mathbf P_z\) and \(\mathbf G_z\) be the phase-space path laws through time \(\tau\) with drift \(b\) and constant drift \(\beta=b(x)\), respectively. For every compact \(K\subset\R^d\) and finite \(p\ge2\), there are \(C_{p,K},\tau_0>0\) such that, with \(L_z=\dd\mathbf P_z/\dd\mathbf G_z\),
\begin{equation}
\label{eq:conditional-frozen}
\sup_{x\in\R^d,\,z\in K}\left(
\norm{L_z-1}_{L^p(\mathbf G_z)}+
\norm{L_z^{-1}-1}_{L^p(\mathbf P_z)}\right)
\le C_{p,K}\tau,
\qquad 0<\lambda\le\tau\le\tau_0.
\end{equation}
Both bounds pass to endpoint laws, including torus projections for periodic drift. If instead \(Z\sim N(0,D\Id)\), let \(\mathbf P,\mathbf Q\) be the joint laws of \(Z\) and the respective paths. Then the same \(L^p\) bounds hold for these joint laws, and in particular
\begin{equation}
\label{eq:frozen-force}
\KL(\mathbf P\Vert\mathbf Q)+\chi^2(\mathbf P\Vert\mathbf Q)\le C\tau^2.
\end{equation}
All constants are uniform in the initial point.
\end{lemma}
\begin{proof}
Under the frozen law, put \(\theta_t=(b(X_t)-\beta)/\sqrt{2D}\), \(E=\int_0^\tau|\theta_t|^2\dd t\), and \(L=\exp(M-E/2)\), where \(M=\int_0^\tau\theta_t\cdot\dd W_t\) and \(W\) is the frozen driving Brownian motion. Boundedness of the control gives normalized exponentials for every real multiplier and finite terminal likelihood moments. Under either path law, the integrated equation reads
\[
X_t-x=\sqrt\lambda(1-e^{-t/\lambda})z
+\int_0^t(1-e^{-(t-s)/\lambda})\widetilde b(X_s)\dd s
+\sqrt{2D}\int_0^t(1-e^{-(t-s)/\lambda})\dd W_s,
\]
where \(\widetilde b=b\) or \(\beta\), and \(W\) is Brownian under that law. Since \(\sqrt\lambda(1-e^{-t/\lambda})\le\sqrt t\), the bounded force and Gaussian moments give, for every finite \(q\ge1\),
\[
\E\abs{X_t-x}^{2q}\le C_{q,K}(t^q+t^{2q}),
\qquad
\E\left(\int_0^\tau\abs{\theta_t}^2\dd t\right)^q\le C_{q,K}\tau^{2q}.
\]
Indeed, Lipschitz continuity and H\"older's inequality in time give, for \(\tau\le1\),
\[
\E[E^q]\le \tau^{q-1}\int_0^\tau \E\abs{\theta_t}^{2q}\dd t
\le C_{q,K}\tau^{q-1}\int_0^\tau t^q\,\dd t.
\]
 Thus \(\norm E_{2p}=O_{p,K}(\tau^2)\) and, by the Burkholder--Davis--Gundy inequality, \(\norm M_{2p}\le C_p\norm E_p^{1/2}=O_{p,K}(\tau)\). Since \(E\le 2B^2\tau/D\), normalization of the exponential with multiplier \(2p\) bounds \(\norm L_{2p}\) uniformly. Applying \(\abs{e^w-1}\le(1+e^w)\abs w\) to \(w=M-E/2\) now gives
\[
\norm{L-1}_p\le (1+\norm L_{2p})\bigl(\norm M_{2p}+\tfrac12\norm E_{2p}\bigr)\le C_{p,K}\tau.
\]
Girsanov's theorem and uniqueness in law identify the changed phase law with \(\mathbf P_z\). Conditioning the likelihood on the phase path, and then on any endpoint observation, preserves this bound by Jensen's inequality. Interchanging the drifts gives the reverse estimate.

For a Maxwell initial velocity, the displacement and energy bounds hold under the joint laws as well: replace the compact-label bound on \(\abs z^{2q}\) by the finite moment \(\E\abs Z^{2q}\). The Girsanov exponentials have conditional mean one given \(Z\), so the prior is preserved. The compatible initial-label filtration is also part of the change-of-measure construction: the corrected driving process is Brownian relative to that filtration, whose time-zero sigma-field contains \(Z\). Its independence of the initial label follows from this Brownian property, not from conditional normalization alone. The preceding proof therefore applies to the joint laws. Finally, \(\KL\le\chi^2\), and the \(p=2\) bound proves \eqref{eq:frozen-force}.
\end{proof}

\begin{theorem}[Quantitative overlap on \(\R^d\)]
\label{thm:overlap}
Under the assumptions of \cref{lem:frozen-force}, prescribe the Maxwell initial velocity \(V_0\sim N(0,D\lambda^{-1}\Id)\), independent of the Brownian driver, and let \(J_\lambda(\tau)=I(V_0;X_\tau^\lambda\mid X_0=x)\). Uniformly for \(0<\lambda\le\tau\le\tau_0\),
\begin{align}
J_\lambda(\tau)&=dF(\tau/\lambda)+O(\sqrt{\lambda\tau}+\tau^2),\label{eq:overlap1}\\
J_\lambda(\tau)&=\frac{d\lambda}{4\tau}
+O\!\left(\frac{\lambda^2}{\tau^2}+\sqrt{\lambda\tau}+\tau^2\right).\label{eq:overlap2}
\end{align}
In particular, in positive dimension,
\begin{equation}
\label{eq:overlap-window}
\lambda/\tau\longrightarrow0,\qquad \tau^3/\lambda\longrightarrow0
\quad\Longrightarrow\quad
J_\lambda(\tau)\sim\frac{d\lambda}{4\tau}.
\end{equation}
\end{theorem}
\begin{proof}
The frozen-force endpoint is the free endpoint plus \(\beta[\tau-\lambda(1-e^{-\tau/\lambda})]\). This translation does not depend on \(Z\), so its mutual information and information-density variance are exactly the free ones. Apply \cref{lem:info-diff} to the joint endpoint laws and use data processing, \cref{lem:frozen-force}, and \cref{lem:free-info-L2} with \(c=\tau/\lambda\). The error is at most
\[
C\sqrt{\lambda/\tau}\,\tau+C\tau^2
=C\sqrt{\lambda\tau}+C\tau^2.
\]
The large-\(c\) expansion of \(F\) gives \eqref{eq:overlap2}; it is a uniform bound for \(c\ge1\) after increasing its constant on a compact interval. Dividing its three errors by \(\lambda/\tau\) gives \(\lambda/\tau\), \(\sqrt{\tau^3/\lambda}\), and \(\tau^3/\lambda\). These tend to zero under \eqref{eq:overlap-window}.
\end{proof}

\begin{lemma}[Information lost by wrapping an endpoint]
\label[lemma]{lem:wrapping}
Let \(b:\R^d\to\R^d\) be bounded, Borel measurable and periodic, and let \(D>0\). Consider any supplied weak kinetic solution on \([0,\tau]\), driven by a globally defined standard Brownian motion with a globally compatible filtration. Thus future Brownian increments are independent of the entire past filtration. Assume that \(Z=\sqrt\lambda V_0\sim N(0,D\Id)\) is measurable at time zero, the initial position \(x\) is fixed, and the position has a progressive version agreeing, simultaneously on the horizon almost surely, with a measurable continuous phase version satisfying the integrated kinetic equations. Write \(\widetilde X_\tau\) for its lifted endpoint and \(X_\tau\) for its torus projection. There are \(C,c,\tau_0>0\), depending only on \(D,d\) and a bound for \(b\), such that both informations below are finite and
\begin{equation}
\label{eq:wrapping}
0\le I(Z;\widetilde X_\tau)-I(Z;X_\tau)\le Ce^{-c/\tau},
\qquad 0<\lambda\le\tau\le\tau_0.
\end{equation}
The same bound holds with \(V_0\) in place of \(Z\). The constants are independent of the supplied weak solution, its probability space, \(x\), and \(\lambda\).
\end{lemma}
\begin{proof}
Let \(X^{\rm prog}\) be the progressive position version; it agrees with the continuous lift simultaneously throughout the horizon on one full-probability event. Put \(\sigma=\sqrt{2D}\), \(H_t=-b(X^{\rm prog}_t)/\sigma\), and \(E=\int_0^\tau|H_t|^2\,dt\le K:=\tau B^2/(2D)\), where \(|b|\le B\). Bounded progressiveness gives a stochastic integral \(M=\int_0^\tau H_t\cdot dW_t\) whose exponential tilts are normalized for every real multiplier. Set \(L=e^{M-E/2}\) and \(dQ=L\,dP\). Since \(\E_P[L\mid\mathcal F_0]=1\), the tilt preserves the law of \(Z\). Girsanov's theorem makes \(W^Q_t=W_t-W_0-\int_0^tH_s\,ds\) a Brownian motion under \(Q\) relative to the same filtration on \([0,\tau]\). Thus \(W^Q\) and \(Z\) are independent under \(Q\), just as \(W-W_0\) and \(Z\) are under \(P\).

Substitution in the integrated kinetic equations cancels the force. Uniqueness for the linear zero-force equation, not for the Borel forced equation, identifies the phase under \(Q\) with the free phase driven by \(W^Q\). Consequently the actual normalized joint endpoint law is
\[
\bigl(Z,(\widetilde X_\tau-x)/\sqrt\lambda\bigr)
\ \stackrel{Q}{\sim}\ (Z,a(\tau/\lambda)Z+N),
\qquad N\sim N(0,DQ(\tau/\lambda)\Id),
\]
with independent \(Z,N\). The conditional covariance is positive for positive \(D,\lambda,\tau\).

Since \(L>0\), \(dP/dQ=L^{-1}\). Normalization at multiplier \(-1\) and the energy cap give
\[
E_Q[L^{-2}]=E_P[L^{-1}]\le e^K,
\qquad \chi^2(P\Vert Q)\le e^K-1<\infty.
\]
Data processing transfers this bound to the joint endpoint laws, with unchanged initial marginal. The Gaussian-reference information density is square-integrable, so the information perturbation inequality of \cref{lem:info-diff} proves finite own-marginal endpoint information. Projection gives finite wrapped information as well.

Under \(Q\), the full displacement is centered Gaussian with covariance
\[
D\lambda\bigl[a(\tau/\lambda)^2+Q(\tau/\lambda)\bigr]\Id
=2D\bigl[\tau-\lambda a(\tau/\lambda)\bigr]\Id\le2D\tau\Id.
\]
Choose \(a_0>0\), depending only on \(D\), small enough that its Gaussian exponential-square moment at coefficient \(2a_0/\tau\) is uniformly bounded. Cauchy--Schwarz and the reciprocal-density estimate yield
\[
E_P e^{a_0|\widetilde X_\tau-x|^2/\tau}
\le e^{K/2}\bigl(E_Q e^{2a_0|\widetilde X_\tau-x|^2/\tau}\bigr)^{1/2}\le C_0
\]
uniformly for \(\tau\le1\). Let \(N_{\rm wind}\in\mathbb Z^d\) reconstruct the displacement from its representative in \([-\pi,\pi)^d\). For \(n\ne0\), its cell requires \(|\widetilde X_\tau-x|\ge\pi|n|_\infty\), so the exponential moment gives \(p_n:=P(N_{\rm wind}=n)\le C_0e^{-a_0\pi^2|n|_\infty^2/\tau}\). Choose \(\tau_0\le1\) small enough that these upper bounds are at most \(e^{-1}\). Monotonicity of \(-r\log r\) on \([0,e^{-1}]\) and summation over lattice shells then give
\[
\sum_{n\ne0}-p_n\log p_n
\le C\sum_{n\ne0}(1+|n|_\infty^2/\tau)e^{-c_1|n|_\infty^2/\tau}
\le Ce^{-c_2/\tau}.
\]
Also \(-p_0\log p_0\le1-p_0\), bounded by the same tail sum. Thus the actual winding entropy is finite and \(H_P(N_{\rm wind})\le Ce^{-c/\tau}\). Given \(x\), the pair \((X_\tau,N_{\rm wind})\) and \(\widetilde X_\tau\) determine each other measurably. The information chain rule therefore gives
\[
I(Z;\widetilde X_\tau)-I(Z;X_\tau)
= I(Z;N_{\rm wind}\mid X_\tau)
\le H_P(N_{\rm wind}\mid X_\tau)\le H_P(N_{\rm wind}).
\]
Both mutual informations are finite, so the subtraction is well defined. Finally, invertible scaling of the input gives the assertion for \(V_0\). Periodicity identifies the projected lifted dynamics with the torus dynamics; the tail and information argument itself uses only bounded Borel drift.
\end{proof}

\paragraph{Separate finite-horizon existence statement.}
For completeness, start with an independent Maxwell label and Brownian motion, and let \((X^{\rm free},V^{\rm free})\) be the free solution. In the exponential above take \(H_t=+b(X^{\rm free}_t)/\sqrt{2D}\). This bounded progressive control preserves the Maxwell law, and substitution of \(\dd W_t=\dd W_t^Q+H_t\dd t\) in the free velocity equation produces the drift \(b(X_t^{\rm free})/\lambda\). Thus the tilted pair gives a weak solution with Brownian compatibility through the chosen horizon. This argument only uses a driver on that horizon. It makes no assertion about a prescribed driver's continuation beyond the horizon or about strong solvability or uniqueness for Borel drift.

\begin{corollary}[Torus overlap]
\label[corollary]{cor:torus-overlap}
For bounded Lipschitz periodic drift and the same independent Maxwell initialization, \eqref{eq:overlap1}--\eqref{eq:overlap2} hold for the torus endpoint with an additional error \(O(e^{-c/\tau})\). In positive dimension the asymptotic in \eqref{eq:overlap-window} is unchanged.
\end{corollary}
\begin{proof}
Apply \cref{lem:wrapping} to the periodic lift. Under \(\tau^3/\lambda\to0\), eventually \(\lambda\ge\tau^3\), so \((\tau/\lambda)e^{-c/\tau}\le\tau^{-2}e^{-c/\tau}\to0\).
\end{proof}

\subsection{Prior-free endpoint comparisons}

Throughout this subsection, \(K\subset\R^d\) is compact. The conditional estimate contains more than the Maxwell-prior statement. We first record the resulting pairwise laws; the relative-entropy argument uses cancellation of the first-order change in each normalized density.

\begin{theorem}[Pairwise geometry from frozen Gaussian endpoints]
\label{thm:frozen-pairwise}
Let \(b\) be bounded and globally Lipschitz, let \(K\subset\R^d\) be compact, and put \(\kappa=\lambda/\tau\). Uniformly in \(x\), \(z,z'\in K\), and \(0<\lambda\le\tau\le\tau_0\), the lifted endpoint laws satisfy
\begin{align}
H^2(P_{\lambda,z}^{x,\tau},P_{\lambda,z'}^{x,\tau})
&=\frac{\lambda}{16D\tau}\abs{z-z'}^2
+O_K(\kappa^2+\sqrt{\lambda\tau}+\tau^2),\label{eq:frozen-pair-H}\\
\KL(P_{\lambda,z}^{x,\tau}\Vert P_{\lambda,z'}^{x,\tau})
&=\frac{\lambda}{4D\tau}\abs{z-z'}^2
+O_K(\kappa^2+\sqrt{\lambda\tau}+\tau^2).\label{eq:frozen-pair-KL}
\end{align}
For periodic drift and torus endpoints, both formulas hold with an additional \(O_K(e^{-c/\tau})\) error.
\end{theorem}
\begin{proof}
Write \(u=\tau/\lambda\) and \(a(u)=1-e^{-u}\). The frozen endpoint is
\[
G_z=N\!\left(x+\beta[\tau-\lambda a(u)]+\sqrt\lambda a(u)z,
\ D\lambda Q(u)\Id\right).
\]
For \(\delta^2=a(u)^2\abs{z-z'}^2/(DQ(u))\), Gaussian integration gives
\[
H^2(G_z,G_{z'})=1-e^{-\delta^2/8},\qquad
\KL(G_z\Vert G_{z'})=\delta^2/2.
\]
Since \(a(u)^2/Q(u)=(2u)^{-1}+O(u^{-2})\), uniformly for \(u\ge1\), these have the displayed leading terms and errors \(O_K(\kappa^2)\). By \cref{lem:frozen-force}, \(H(P_z,G_z)\le C_K\tau\). The triangle inequality for \(H\) therefore changes its square by at most \(C_K(\tau\delta+\tau^2)\).

For relative entropy, use \cref{lem:pairwise-perturbation} below, with \(\eta=\tau\). Its hypotheses follow from \cref{lem:frozen-force} and the Gaussian identities
\[
\E_{G_{z'}}r^q=e^{q(q-1)\delta^2/2},\qquad r=\dd G_z/\dd G_{z'}.
\]
In particular, \(\norm{r-1}_{L^2(G_{z'})}=O_K(\delta)\) and \(\norm r_{L^2(G_z)}=O_K(1)\). Also \(\norm{\log r}_{L^2(G_z)}=O_K(\delta)\). This gives an error \(O_K(\tau\delta+\tau^2)\), proving the lifted formulas.

For torus endpoints write \(G=G_z\), \(G'=G_{z'}\), and let \(\pi\) be the projection. The projected reference density ratio, pulled back to the lift, is
\[
\left(\frac{\dd(\pi_*G)}{\dd(\pi_*G')}\right)\circ\pi
=\E_{G'}[r\mid\sigma(\pi)].
\]
This follows by integrating over inverse images of measurable sets. Thus its reference-law moments of orders \(q\ge1\) cannot increase, by conditional Jensen; for \(0<q<1\) the inequality reverses. Here one needs the centered second moment under \(G'\) and the third moment under \(G'\), since \(\E_G r^2=\E_{G'}r^3\). The centered fourth-moment and reverse chi-square errors from the frozen-force comparison also cannot increase. The logarithmic moment needed in the perturbation lemma follows from
\[
(\log t)^2\le (t-1)^2/t,\qquad t>0,
\]
and the projected chi-square bound. Thus the same perturbation argument applies directly to the wrapped Gaussian references. After removing their common translation, their means have norm \(O_K(\sqrt\lambda)\) and their variance lies between two positive multiples of \(\tau\). The wrapped-Gaussian estimate in \cref{lem:wrapped-gaussian-pair} supplies the stated exponential error for both divergences.
\end{proof}

\begin{theorem}[Absolute matching of velocity and position-shift experiments]
\label{thm:lecam-short}
For bounded globally Lipschitz drift, define
\[
\bar\cE_{\lambda,\tau}^{\mathrm{shift},x}|_K
=\{\Law(\bar X_\tau\mid\bar X_0=x+\sqrt\lambda z):z\in K\}.
\]
On \(\R^d\), or on \(\T^d\) for periodic drift, there are \(C_K,\tau_0>0\) such that
\begin{equation}
\label{eq:lecam-short}
\Delta_K\!\left(\cE_{\lambda,\tau}^{\mathrm{vel},x}|_K,
\bar\cE_{\lambda,\tau}^{\mathrm{shift},x}|_K\right)
\le C_K(\tau+\lambda/\tau),\qquad 0<\lambda\le\tau\le\tau_0,
\end{equation}
uniformly in \(x\). In particular, the distance tends to zero whenever \(\tau\downarrow0\) and \(\lambda/\tau\to0\).
\end{theorem}
\begin{proof}
The kinetic endpoint is within \(C_K\tau\) in total variation of \(G_z\). Freeze the overdamped force at the same \(\beta=b(x)\), rather than at a parameter-dependent point. Its reference endpoint is
\[
G_z^{\mathrm{od}}=N(x+\sqrt\lambda z+\beta\tau,\,2D\tau\Id).
\]
Under either overdamped path law, \(\E\abs{\bar X_t-x}^2\le C_K(\lambda+t+t^2)\). Hence the path relative entropy is at most \(C_K(\lambda\tau+\tau^2)\le C_K\tau^2\), and Pinsker gives the same \(C_K\tau\) endpoint error.

Translate the kinetic observation by the known vector \(\beta\lambda a(u)\), where \(u=\tau/\lambda\). This is an invertible, parameter-independent transformation. The translated Gaussian has mean \(x+\beta\tau+\sqrt\lambda a(u)z\) and covariance ratio
\[
s=\frac{Q(u)}{2u}\in[c_0,1],\qquad |s-1|\le C/u
\]
relative to \(G_z^{\mathrm{od}}\). Gaussian relative entropy is bounded by
\[
C_K\big((s-1)^2+(\lambda/\tau)e^{-2u}\big)
\le C_K(\lambda/\tau)^2.
\]
Pinsker, the identity kernel, and the triangle inequality for Le Cam distance give \eqref{eq:lecam-short}. Torus projection contracts the comparison errors and commutes with the known translation, so it introduces no additional term here.
\end{proof}

Both experiments approach a parameter-independent one in this regime. Indeed, each is within \(C_K(\tau+\sqrt{\lambda/\tau})\) of its constant frozen Gaussian family. Absolute Le Cam convergence therefore does not by itself identify geometry at the shrinking separation scale \(\sqrt{\lambda/\tau}\). The pairwise estimates do so on the overlap window, and \cref{sec:matching} gives a derivative-level statement throughout the larger regime.

\section{The exact slow coordinate and fast-coordinate erasure}
\label{sec:erasure}

We compare two kinetic particles, one given an initial velocity and the other a small initial displacement. The slow coordinate below makes their initial states agree in one variable. Driving both by the same noise then makes the full states close after a fixed positive time. A change of measure on the remaining time interval converts that pathwise estimate into a bound on ratios of endpoint laws.

\begin{proposition}[Exact slow coordinate]
\label[proposition]{prop:slow-coordinate}
Define
\begin{equation}
\label{eq:slow-coordinate}
Y_t^\lambda:=X_t^\lambda+\lambda V_t^\lambda.
\end{equation}
Then
\begin{equation}
\label{eq:slow-SDE}
\dd Y_t^\lambda
=
b(X_t^\lambda)\,\dd t+\sqrt{2D}\,\dd W_t.
\end{equation}
If
\[
X_0=x,
\qquad
V_0=\frac{z}{\sqrt{\lambda}},
\]
then
\begin{equation}
\label{eq:slow-init}
Y_0^\lambda=x+\sqrt{\lambda}z.
\end{equation}
\end{proposition}

\begin{proof}
Multiply the \(V\)-equation in \eqref{eq:langevin} by \(\lambda\) and add it to \(\dd X_t=V_t\,\dd t\).  The \(V_t\)-terms cancel exactly.
\end{proof}

\subsection{A uniform bridge/Girsanov endpoint bound}

In this subsection \(b:\R^d\to\R^d\) is globally \(L\)-Lipschitz.  The result also applies to a periodic lift of a torus drift.

Let
\[
K_{\lambda,T}((x,v),\cdot)
\]
denote the terminal phase-space transition law at time \(T\) for
\eqref{eq:langevin}.

\begin{lemma}[Hermite bridge entropy bound]
\label[lemma]{lem:bridge}
Fix \(T>0\).  There exists \(C_{T,L,D}<\infty\), independent of \(0<\lambda\le1\), such that for all \(\xi=(x,v)\), \(\xi'=(x',v')\),
\begin{equation}
\label{eq:bridge-KL}
\KL\!\left(
K_{\lambda,T}(\xi,\cdot)
\Vert
K_{\lambda,T}(\xi',\cdot)
\right)
\le
C_{T,L,D}
\left(
\abs{x-x'}^2+\abs{v-v'}^2
\right).
\end{equation}
The same estimate holds with \(\xi,\xi'\) interchanged.
\end{lemma}

\begin{proof}
Set
\[
a:=x-x',
\qquad
w:=v-v',
\qquad
s:=t/T,
\]
and define
\[
\phi(s):=1-3s^2+2s^3,
\qquad
\psi(s):=s-2s^2+s^3,
\]
\begin{equation}
\label{eq:hermite-h}
h(t):=a\,\phi(t/T)+Tw\,\psi(t/T).
\end{equation}
Then
\[
h(0)=a,\quad h'(0)=w,\qquad h(T)=0,\quad h'(T)=0.
\]
If \((X,V)\) starts at \(\xi\), define
\[
\bar X_t:=X_t-h(t),
\qquad
\bar V_t:=V_t-h'(t).
\]
Then \((\bar X_0,\bar V_0)=\xi'\), while
\[
(\bar X_T,\bar V_T)=(X_T,V_T).
\]
A direct calculation gives
\[
\dd\bar V_t
=
\frac{-\bar V_t+b(\bar X_t)}{\lambda}\,\dd t
+
\frac{\sqrt{2D}}{\lambda}
\left(\dd W_t+\theta_t\,\dd t\right),
\]
where
\begin{equation}
\label{eq:bridge-theta}
\theta_t
=
\frac{
b(\bar X_t+h_t)-b(\bar X_t)-h'_t-\lambda h''_t
}{
\sqrt{2D}
}.
\end{equation}
By Lipschitz continuity,
\begin{equation}
\label{eq:theta-bound}
\norm{\theta_t}
\le
\frac{
L\norm{h_t}+\norm{h'_t}+\lambda\norm{h''_t}
}{
\sqrt{2D}
}.
\end{equation}
The right side is deterministic and square-integrable, so Novikov's condition holds. Changing measure so that \(W_t+\int_0^t\theta_s\,\dd s\) is Brownian, the process \((\bar X,\bar V)\) has the original Langevin law starting from \(\xi'\). Because the transformed and untransformed terminal variables coincide, data processing and the entropy formula for Girsanov give
\begin{equation}
\label{eq:bridge-KL-pre}
\KL(K_{\lambda,T}(\xi,\cdot)\Vert K_{\lambda,T}(\xi',\cdot))
\le
\frac1{4D}
\int_0^T
\left(
L\norm h+\norm{h'}+\lambda\norm{h''}
\right)^2\dd t.
\end{equation}

For completeness, the bridge energies are
\begin{align}
\int_0^T\norm h^2\dd t
&=
\frac{13T}{35}\abs a^2
+
\frac{11T^2}{105}a\cdot w
+
\frac{T^3}{105}\abs w^2,
\label{eq:h-energy}\\
\int_0^T\norm{h'}^2\dd t
&=
\frac{6}{5T}\abs a^2
+
\frac15a\cdot w
+
\frac{2T}{15}\abs w^2,
\label{eq:hp-energy}\\
\int_0^T\norm{h''}^2\dd t
&=
\frac{12}{T^3}\abs a^2
+
\frac{12}{T^2}a\cdot w
+
\frac4T\abs w^2.
\label{eq:hpp-energy}
\end{align}
These follow by substituting \eqref{eq:hermite-h}, changing variables \(t=Ts\), and integrating the resulting polynomials on \([0,1]\).

Using \((r+s+t)^2\le3(r^2+s^2+t^2)\), \(\lambda\le1\), and Young's inequality on \(a\cdot w\),
\[
\int_0^T
\left(
L\norm h+\norm{h'}+\lambda\norm{h''}
\right)^2\dd t
\le
C_{T,L}(\abs a^2+\abs w^2).
\]
Substitution in \eqref{eq:bridge-KL-pre} proves \eqref{eq:bridge-KL}. Interchanging \(\xi\) and \(\xi'\) proves the reverse estimate.
\end{proof}

\begin{lemma}[Stochastic-exponential \(L^p\) bound]
\label[lemma]{lem:stoch-exp-Lp}
Let \(p\ge2\), let \(Q\) be a probability measure carrying a Brownian motion \(B\), and let
\[
L_t
=
\mathcal E\!\left(\int_0^\cdot \vartheta_s\cdot \dd B_s\right)_t
\]
be a stochastic exponential such that, \(Q\)-almost surely,
\[
\int_0^T\norm{\vartheta_s}^2\,\dd s\le A
\]
for a deterministic \(A<\infty\).  Then
\begin{equation}
\label{eq:stoch-exp-Lp}
\E_Q\abs{L_T-1}^p
\le
C_p A^{p/2}\exp(C_pA).
\end{equation}
\end{lemma}

\begin{proof}
Write \(M=\int_0^T\vartheta_s\cdot\dd B_s\) and
\(E=\int_0^T|\vartheta_s|^2\dd s\le A\). For any real \(q\), the control \(q\vartheta\) satisfies
Novikov's condition since \(\E_Q e^{q^2E/2}\le e^{q^2A/2}\).
Linearity of the It\^o integral and normalization of the exponential give
\[
\E_Q e^{qM-q^2E/2}=1.
\]
Consequently
\(\E_Q e^{qM}\le e^{q^2A/2}\), and the resulting sub-Gaussian tail bound
gives \(\E_Q|M|^{2p}\le C_p A^p\). Also,
\[
\E_Q L_T^{2p}\le \exp\big((2p^2-p)A\big).
\]
Apply \(|e^w-1|\le |w|(e^w+1)\) with \(w=M-E/2\), followed by
Cauchy--Schwarz. The \(2p\)-moment of \(w\) is bounded by
\(C_p(A^p+A^{2p})\); the exponential factor is controlled by the preceding
display. Absorbing the additional polynomial factor into \(e^{C_pA}\)
proves \eqref{eq:stoch-exp-Lp}. If \(A=0\), the \(L^2\) It\^o isometry
gives \(M=0\) almost surely, so the conclusion is immediate.
\end{proof}

\subsection{Synchronous erasure estimate}

Compare two solutions driven by the same Brownian motion:
\begin{align*}
A_z:&\quad
(X_0,V_0)=\left(x,\frac{z}{\sqrt{\lambda}}\right),\\
B_z:&\quad
(\widetilde X_0,\widetilde V_0)
=
\left(x+\sqrt{\lambda}z,0\right).
\end{align*}
They have exactly the same initial slow coordinate:
\[
X_0+\lambda V_0
=
\widetilde X_0+\lambda\widetilde V_0
=
x+\sqrt{\lambda}z.
\]
Set
\[
\Delta X_t:=X_t-\widetilde X_t,
\qquad
\Delta V_t:=V_t-\widetilde V_t.
\]

\begin{lemma}[Fast-coordinate erasure after positive burn-in]
\label[lemma]{lem:path-erasure}
Assume \(b\) is globally \(L\)-Lipschitz.  Then
\begin{equation}
\label{eq:DX-exact}
\Delta X_t
=
-\sqrt{\lambda}e^{-t/\lambda}z
+
\int_0^t
\left(1-e^{-(t-s)/\lambda}\right)
[b(X_s)-b(\widetilde X_s)]\,\dd s.
\end{equation}
Moreover,
\begin{equation}
\label{eq:DX-gronwall}
\abs{\Delta X_t}
\le
\sqrt{\lambda}\abs z
\left[
e^{-t/\lambda}
+
Le^{Lt}
\frac{1-e^{-(L+1/\lambda)t}}{L+1/\lambda}
\right].
\end{equation}
For every fixed \(t_0>0\), there exists \(C_{t_0,L}\) such that
\begin{align}
\abs{\Delta X_{t_0}}
&\le
C_{t_0,L}\lambda^{3/2}\abs z
+
\sqrt{\lambda}e^{-t_0/\lambda}\abs z,
\label{eq:DX-fixed}\\
\abs{\Delta V_{t_0}}
&\le
C_{t_0,L}\lambda^{3/2}\abs z
+
C_{t_0,L}\lambda^{-1/2}e^{-t_0/\lambda}\abs z.
\label{eq:DV-fixed}
\end{align}
In particular, on every compact \(K\subset\R^d\),
\begin{equation}
\label{eq:state-erasure}
\sup_{z\in K}
\left(
\abs{\Delta X_{t_0}}+\abs{\Delta V_{t_0}}
\right)
=
O_{K,t_0,L}(\lambda^{3/2}).
\end{equation}
\end{lemma}

\begin{proof}
Solving the linear equation for \(\Delta V\),
\[
\Delta V_t
=
e^{-t/\lambda}\frac{z}{\sqrt{\lambda}}
+
\frac1\lambda
\int_0^t
e^{-(t-s)/\lambda}
[b(X_s)-b(\widetilde X_s)]\,\dd s.
\]
Integrating in time and using \(\Delta X_0=-\sqrt{\lambda}z\) gives \eqref{eq:DX-exact}.

Lipschitz continuity implies
\[
\abs{\Delta X_t}
\le
\sqrt{\lambda}e^{-t/\lambda}\abs z
+
L\int_0^t\abs{\Delta X_s}\,\dd s.
\]
The integral form of Gronwall's inequality yields
\begin{align*}
\abs{\Delta X_t}
&\le
\sqrt{\lambda}e^{-t/\lambda}\abs z
+
L\sqrt{\lambda}\abs z
\int_0^t e^{L(t-s)}e^{-s/\lambda}\,\dd s\\
&=
\sqrt{\lambda}\abs z
\left[
e^{-t/\lambda}
+
Le^{Lt}
\frac{1-e^{-(L+1/\lambda)t}}{L+1/\lambda}
\right],
\end{align*}
which is \eqref{eq:DX-gronwall}.  Since
\[
\frac1{L+1/\lambda}
=
\frac{\lambda}{1+L\lambda}
\le\lambda,
\]
\eqref{eq:DX-fixed} follows.

For velocity,
\[
\abs{\Delta V_t}
\le
\lambda^{-1/2}e^{-t/\lambda}\abs z
+
\frac{L}{\lambda}
\int_0^t
e^{-(t-s)/\lambda}
\abs{\Delta X_s}\,\dd s.
\]
Insert \eqref{eq:DX-gronwall}.  The contribution of its first term is
\[
\frac{L}{\lambda}\sqrt{\lambda}\abs z
\int_0^t
e^{-(t-s)/\lambda}e^{-s/\lambda}\,\dd s
=
Lt\,\lambda^{-1/2}e^{-t/\lambda}\abs z.
\]
For the second term, use
\[
\frac{L}{L+1/\lambda}\le L\lambda
\]
and
\[
\int_0^t
e^{-(t-s)/\lambda}e^{Ls}\,\dd s
=
\frac{e^{Lt}-e^{-t/\lambda}}{L+1/\lambda}
\le
\lambda e^{Lt}.
\]
This gives a contribution bounded by \(L^2e^{Lt}\lambda^{3/2}\abs z\).  Equation
\eqref{eq:DV-fixed} follows.  The exponentially small terms are
\(o(\lambda^N)\) for every \(N\) at fixed \(t_0>0\), proving
\eqref{eq:state-erasure}.
\end{proof}

\subsection{Fast-coordinate erasure in experiment distance}

Define the endpoint position experiments
\begin{align}
P_{\lambda,z}^{\mathrm{vel},x,\tau}
&:=
\Law\!\left(
X_\tau^\lambda
\middle|
X_0=x,\,
V_0=z/\sqrt{\lambda}
\right),
\label{eq:Pvel}\\
R_{\lambda,z}^{\mathrm{shift},x,\tau}
&:=
\Law\!\left(
X_\tau^\lambda
\middle|
X_0=x+\sqrt{\lambda}z,\,
V_0=0
\right).
\label{eq:Rshift}
\end{align}

\begin{theorem}[Fast-coordinate erasure in Le Cam distance]
\label{thm:fast-erasure}
Assume \(b\) is globally Lipschitz.  Fix \(\tau>0\), \(x\), and a compact \(K\subset\R^d\).  Then
\begin{equation}
\label{eq:erasure-KL}
\sup_{z\in K}
\KL\!\left(
P_{\lambda,z}^{\mathrm{vel},x,\tau}
\Vert
R_{\lambda,z}^{\mathrm{shift},x,\tau}
\right)
=
O_{K,\tau}(\lambda^3),
\end{equation}
and
\begin{equation}
\label{eq:erasure-TV}
\sup_{z\in K}
\norm{
P_{\lambda,z}^{\mathrm{vel},x,\tau}
-
R_{\lambda,z}^{\mathrm{shift},x,\tau}
}_{\mathrm{TV}}
=
O_{K,\tau}(\lambda^{3/2}).
\end{equation}
Consequently,
\begin{equation}
\label{eq:erasure-LeCam}
\Delta_K
\left(
\cE_{\lambda,\tau}^{\mathrm{vel},x},
\cE_{\lambda,\tau}^{\mathrm{shift},x}
\right)
=
O_{K,\tau}(\lambda^{3/2}),
\end{equation}
where
\[
\cE_{\lambda,\tau}^{\mathrm{shift},x}|_K
:=
\{R_{\lambda,z}^{\mathrm{shift},x,\tau}:z\in K\}.
\]
\end{theorem}

\begin{proof}
Synchronously couple the two systems up to \(t_0=\tau/2\). By \cref{lem:path-erasure}, the coupled intermediate phase-space states \(\Xi_{t_0}\) and \(\widetilde\Xi_{t_0}\) satisfy pathwise
\[
\norm{\Xi_{t_0}-\widetilde\Xi_{t_0}}
\le
C_{K,\tau}\lambda^{3/2}
\]
for sufficiently small \(\lambda\), uniformly in \(z\in K\).

Let \(\pi_z\) be the joint law of the coupled intermediate pair.  Conditional on \((\xi,\xi')\), evolve each system for another time \(T=\tau/2\) with its ordinary transition kernel.  Joint convexity of relative entropy gives
\begin{align*}
&
\KL\!\left(
\int K_{\lambda,T}(\xi,\cdot)\,\pi_z(\dd\xi,\dd\xi')
\Big\Vert
\int K_{\lambda,T}(\xi',\cdot)\,\pi_z(\dd\xi,\dd\xi')
\right)\\
&\qquad\le
\int
\KL\!\left(
K_{\lambda,T}(\xi,\cdot)
\Vert
K_{\lambda,T}(\xi',\cdot)
\right)
\pi_z(\dd\xi,\dd\xi').
\end{align*}
By \cref{lem:bridge}, the right-hand side is bounded by \(C_{\tau,L,D}\E_{\pi_z}\norm{\xi-\xi'}^2\), hence by \(C_{K,\tau}\lambda^3\).  Data processing from terminal phase space to terminal position proves \eqref{eq:erasure-KL}.  Pinsker gives
\eqref{eq:erasure-TV}.  Finally, the two experiments have the same parameter and
observation spaces, so \eqref{eq:lecam-id} proves \eqref{eq:erasure-LeCam}.
\end{proof}

\begin{proposition}[Higher-moment fast-coordinate erasure]
\label[proposition]{prop:erasure-Lp}
Assume \(b\) is globally Lipschitz and fix \(x\), \(\tau>0\), and \(p\ge2\). For all sufficiently small \(\lambda>0\), and every \(z\in\R^d\), the endpoint law \(P_{\lambda,z}^{\mathrm{vel},x,\tau}\) is absolutely continuous with respect to \(R_{\lambda,z}^{\mathrm{shift},x,\tau}\), and
\begin{equation}
\label{eq:erasure-Lp}
\int
\left|
\frac{\dd P_{\lambda,z}^{\mathrm{vel},x,\tau}}
     {\dd R_{\lambda,z}^{\mathrm{shift},x,\tau}}
-1
\right|^p
\dd R_{\lambda,z}^{\mathrm{shift},x,\tau}
\le
C_{p,\tau}
\lambda^{3p/2}\abs z^p
\exp\!\left(C_{p,\tau}\lambda^3\abs z^2\right).
\end{equation}
The constants and the smallness threshold for \(\lambda\) are independent of \(z\). The estimate is uniform on compact \(z\)-sets.  The analogous estimate with the two endpoint laws interchanged also holds.
\end{proposition}

\begin{proof}
Synchronously couple the velocity and shifted systems to \(t_0=\tau/2\), as in \cref{thm:fast-erasure}.  Conditional on the coupled intermediate pair \((\xi,\xi')\), use the Hermite bridge on the remaining interval \(T=\tau/2\).  The bridge control in \eqref{eq:bridge-theta} satisfies
\[
\int_0^T\norm{\theta_s}^2\,\dd s
\le
C_{\tau,L,D}
\norm{\xi-\xi'}^2.
\]
By \cref{lem:path-erasure}, for sufficiently small \(\lambda\),
\[
\norm{\xi-\xi'}^2
\le
C_{\tau,L}\lambda^3\abs z^2
\]
pathwise. Conditional on \((\xi,\xi')\), use the two measures on the common Brownian construction in \cref{lem:bridge}. Write \(\mathsf P\) for the original measure, \(\mathsf Q\) for the changed measure, and \(B=W+\int_0^\cdot\theta_s\dd s\). The common terminal variable has laws \(K_{\lambda,T}(\xi,\cdot)\) under \(\mathsf P\) and \(K_{\lambda,T}(\xi',\cdot)\) under \(\mathsf Q\). In the direction needed here, the reciprocal likelihood is
\[
L_T=\frac{\dd\mathsf P}{\dd\mathsf Q}
=\exp\!\left(\int_0^T\theta_s\cdot\dd B_s-\frac12\int_0^T|\theta_s|^2\dd s\right),
\]
with \(B\) Brownian under \(\mathsf Q\). The conditional quadratic-variation bound is deterministic:
\[
A_{\lambda,z}
\le
C_{\tau,L,D}\lambda^3\abs z^2.
\]
Hence \cref{lem:stoch-exp-Lp} gives
\[
\E_{\mathsf Q}\!\left[
\left.
\abs{L_T-1}^p
\right|
\xi,\xi'
\right]
\le
C_{p,\tau}
\lambda^{3p/2}\abs z^p
\exp\!\left(C_{p,\tau}\lambda^3\abs z^2\right).
\]

Now \(f_p(r)=\abs{r-1}^p\) is convex.  The associated \(f\)-divergence is jointly convex and contracts under Markov kernels.  Mixing over the coupling of the intermediate pair and then projecting the terminal phase-space path to terminal position can therefore only decrease this divergence.  This proves
\eqref{eq:erasure-Lp}.  Reversing the bridge proves the reverse-direction estimate.
\end{proof}

\section{Fixed-time initial-position kernel stability on the torus}
\label{sec:kernel-stability}

Throughout Sections~6--8,
\begin{equation}
\label{eq:torus-assumption}
b\in C^\infty(\T^d;\R^d),
\qquad
D>0,
\qquad
\tau>0
\ \text{is fixed}.
\end{equation}
All derivatives of the periodic lift of \(b\) are therefore bounded.

Let
\[
q_{\lambda,\tau}(y\mid a)
\]
be the position transition density at time \(\tau\) of the underdamped process started from
\[
X_0=a,\qquad V_0=0,
\]
and let
\[
p_\tau(y\mid a)
\]
be the transition density at time \(\tau\) of the overdamped diffusion
\eqref{eq:overdamped}.  Both densities are with respect to normalized Haar measure
on \(\T^d\). The Fourier series below will construct continuous versions of both densities. To see why coefficientwise convergence alone is insufficient, recall that the desired score involves a derivative in \(a\) and division by a density. We first prove convergence for each mode using a common Brownian path. A separate shift of the observed endpoint then controls the tails of the series, uniformly in the starting point and the mass.

\subsection{Endpoint and initial-flow convergence}

Define
\[
K_\lambda(t):=1-e^{-t/\lambda}.
\]
Eliminating velocity gives, on the lift,
\begin{equation}
\label{eq:volterra-X}
X_t^{\lambda,a}
=
a
+
\int_0^t
K_\lambda(t-s)b(X_s^{\lambda,a})\,\dd s
+
\sqrt{2D}
\int_0^t
K_\lambda(t-s)\,\dd W_s.
\end{equation}
The overdamped solution satisfies
\begin{equation}
\label{eq:OD-X}
\bar X_t^a
=
a
+
\int_0^t b(\bar X_s^a)\,\dd s
+
\sqrt{2D}W_t.
\end{equation}

\begin{lemma}[Uniform endpoint convergence]
\label[lemma]{lem:endpoint-conv}
For every \(p\ge2\) and fixed \(T>0\), there exists \(C_{p,T}<\infty\) such that for all sufficiently small \(\lambda\),
\begin{equation}
\label{eq:X-conv}
\sup_{a\in\T^d}
\sup_{0\le t\le T}
\norm{X_t^{\lambda,a}-\bar X_t^a}_{L^p}
\le
C_{p,T}\sqrt{\lambda}.
\end{equation}
\end{lemma}

\begin{proof}
Subtract \eqref{eq:OD-X} from \eqref{eq:volterra-X}:
\begin{align*}
X_t^{\lambda,a}-\bar X_t^a
={}&
\int_0^t
K_\lambda(t-s)
[b(X_s^{\lambda,a})-b(\bar X_s^a)]\,\dd s\\
&-
\int_0^t
e^{-(t-s)/\lambda}b(\bar X_s^a)\,\dd s
-
\sqrt{2D}
\int_0^t
e^{-(t-s)/\lambda}\,\dd W_s.
\end{align*}
Let \(B=\norm b_\infty\) and \(L=\norm{\nabla b}_\infty\). The deterministic remainder is bounded by
\[
B\int_0^t e^{-(t-s)/\lambda}\dd s
\le
B\lambda.
\]
By the Burkholder--Davis--Gundy inequality,
\[
\norm{
\int_0^t e^{-(t-s)/\lambda}\dd W_s
}_{L^p}
\le
C_p
\left(
\int_0^t e^{-2(t-s)/\lambda}\dd s
\right)^{1/2}
\le
C_p\sqrt{\lambda}.
\]
Therefore
\[
f(t)
:=
\sup_a
\norm{X_t^{\lambda,a}-\bar X_t^a}_{L^p}
\le
L\int_0^t f(s)\,\dd s
+
C_{p,T}\sqrt{\lambda}.
\]
Gronwall's inequality proves \eqref{eq:X-conv}.
\end{proof}

Let
\[
J_t^{\lambda,a}
:=
\partial_aX_t^{\lambda,a},
\qquad
\bar J_t^a
:=
\partial_a\bar X_t^a.
\]
Differentiating the stochastic flow with respect to the initial position gives
\begin{align}
J_t^{\lambda,a}
&=
\Id
+
\int_0^t
K_\lambda(t-s)
\nabla b(X_s^{\lambda,a})
J_s^{\lambda,a}\,\dd s,
\label{eq:J-lambda}\\
\bar J_t^a
&=
\Id
+
\int_0^t
\nabla b(\bar X_s^a)
\bar J_s^a\,\dd s.
\label{eq:J-bar}
\end{align}

\begin{lemma}[Uniform initial-flow derivative convergence]
\label[lemma]{lem:J-conv}
For every \(p\ge2\) and fixed \(T>0\),
\begin{equation}
\label{eq:J-conv}
\sup_{a\in\T^d}
\sup_{0\le t\le T}
\norm{J_t^{\lambda,a}-\bar J_t^a}_{L^p}
\le
C_{p,T}\sqrt{\lambda}.
\end{equation}
\end{lemma}

\begin{proof}
From \eqref{eq:J-lambda} and \(\norm{\nabla b}_\infty=L\),
\[
\norm{J_t^{\lambda,a}}
\le
1+
L\int_0^t\norm{J_s^{\lambda,a}}\dd s,
\]
hence
\[
\sup_{a,t\le T}\norm{J_t^{\lambda,a}}
\le
e^{LT}.
\]
The same bound holds for \(\bar J\).

Subtract \eqref{eq:J-bar} from \eqref{eq:J-lambda}.  Writing \(M_2=\norm{\nabla^2b}_\infty\), we obtain
\begin{align*}
\norm{J_t^{\lambda,a}-\bar J_t^a}_{L^p}
\le{}&
L\int_0^t
\norm{J_s^{\lambda,a}-\bar J_s^a}_{L^p}\dd s\\
&+
M_2e^{LT}
\int_0^t
\norm{X_s^{\lambda,a}-\bar X_s^a}_{L^p}\dd s\\
&+
Le^{LT}
\int_0^t e^{-(t-s)/\lambda}\dd s.
\end{align*}
By \cref{lem:endpoint-conv}, the last two terms are bounded by \(C_{p,T}\sqrt{\lambda}\).  Taking the supremum over \(a\) and applying Gronwall proves \eqref{eq:J-conv}.
\end{proof}

\subsection{Adapted output shifts and likelihood derivatives}
Throughout this subsection fix \(D>0\) and \(\tau>0\), take the smooth periodic
lift of \(b\), and restrict \(0<\lambda\le1\). Constants may depend on
\(D,\tau,b,d\) and prescribed finite derivative orders and exponents, but not
on the starting point or the mass in this range. No uniform assertion as
\(\tau\downarrow0\) is intended.

\begin{lemma}[Normalized output-shift law]
\label[lemma]{lem:output-shift-law}
Let \(X_t=X_t^{\lambda,a}\), with initial velocity zero, and put
\[
\chi(t)=3(t/\tau)^2-2(t/\tau)^3,
\qquad
c_h(t)=\frac{(\lambda\chi''(t)+\chi'(t))h
-b(X_t+\chi(t)h)+b(X_t)}{\sqrt{2D}}.
\]
Then \((X+\chi h,V+\chi'h)\) is the kinetic solution with the same initial
state driven by \(W+\int_0^\cdot c_h(s)\dd s\). Its position endpoint is
\(X_\tau+h\). The likelihood
\[
L_h=\exp\left(-\int_0^\tau c_h(t)\cdot\dd W_t
-\frac12\int_0^\tau|c_h(t)|^2\dd t\right)
\]
is strictly positive, has expectation one, and satisfies
\[
\Law_{L_h\dd\Pp}(X_\tau+h)=\Law_\Pp(X_\tau).
\]
In particular, for every real linear functional \(\ell\),
\begin{equation}
\label{eq:output-shift-fourier}
\E[L_h e^{i\ell(X_\tau)}]
=e^{-i\ell(h)}\E[e^{i\ell(X_\tau)}].
\end{equation}
\end{lemma}
\begin{proof}
The four endpoint conditions on \(\chi,\chi'\) give the initial and terminal
identities. Substitution in the integrated kinetic equations gives the
stated positive correction to the driving path. If \(L\) is a Lipschitz
constant for \(b\), then
\[
|c_h(t)|\le (2D)^{-1/2}
\bigl(|\chi''(t)|+|\chi'(t)|+L|\chi(t)|\bigr)|h|.
\]
This deterministic bound on the fixed interval gives bounded energy and
normalization of the stochastic exponential. Under the changed measure,
\(W+\int c_h\) is Brownian. Uniqueness for the integrated equation proves
the law identity. Multiplying the phase of \(X_\tau+h\) by
\(e^{-i\ell(h)}\) proves \eqref{eq:output-shift-fourier}.
With the Fourier convention \(\ell(x)=-n\cdot x\),
the multiplier on the right is \(e^{+in\cdot h}\).
\end{proof}

\begin{lemma}[Uniform bounds for likelihood derivatives]
\label[lemma]{lem:output-likelihood-jets}
For each finite \(p\ge1\), each integer \(m\ge0\), and fixed directions
\(u,w\), the map \(s\mapsto L_{sw}\) is \(C^m\) into \(L^p(\Pp)\).
The initial-position derivative \(D_aL_{sw}[u]\) exists in that Banach
space and is \(C^m\) in \(s\). There are finite nonnegative constants
\(B_{m,p}(w),M_{m,p}(u,w)\), uniform in \(a,0<\lambda\le1\), such that
\[
\left\|\left.\partial_s^mL_{sw}\right|_{s=0}\right\|_p\le B_{m,p}(w),
\qquad
\left\|\left.\partial_s^mD_aL_{sw}[u]\right|_{s=0}\right\|_p
\le M_{m,p}(u,w).
\]
These are bounds at zero displacement, not bounds independent of arbitrary
\(h\). Smoothness on bounded displacement sets has locally bounded constants.
\end{lemma}
\begin{proof}
Write
\(Z_s=\log L_{sw}\). For clarity, the mixed derivative starts with
\[
D_a c_{sw}(t)[u]=\frac{\big[\nabla b(X_t)-\nabla b(X_t+\chi(t)sw)\big]J_t^{\lambda,a}u}{\sqrt{2D}}.
\]
On bounded \(s\)-intervals, \(c_{sw}\), this derivative and all their
\(s\)-derivatives have deterministic uniform bounds, by periodicity and
\(\|J_t^{\lambda,a}\|\le e^{Lt}\). For each such derivative, difference
quotients in the next differentiation converge in
\(L^p(\Pp;L^2[0,\tau])\) by dominated convergence. The
Burkholder--Davis--Gundy inequality therefore permits differentiation
of the stochastic integral in \(L^p\) for \(p\ge2\), and hence also
for \(1\le p<2\). Ordinary differentiation under the time integral
handles the quadratic energy. This gives the claimed smoothness and
bounds for the log likelihood.

To exponentiate, the deterministic energy bound and Novikov's condition
for every multiple of the control give locally uniform bounds for
\(\E e^{qZ_s}\) for every real \(q\). The inequality
\[
|e^v-e^u-e^u(v-u)|\le\tfrac12(e^v+e^u)|v-u|^2
\]
and H\"older's inequality give the first derivative of the exponential
in every finite \(L^p\). For higher orders, apply the product rule to
\(\partial_s L_{sw}=L_{sw}\partial_s Z_s\). If \(C_{j,p}\) bounds
\(\|\partial_s^j Z_s|_{s=0}\|_p\) for \(j\ge1\), we may take
\[
B_{0,p}=1,\qquad
B_{m+1,p}=\sum_{j=0}^m\binom mj B_{j,2p}C_{m-j+1,2p}.
\]
The same argument on a bounded interval uses its local moment bound
in place of \(B_{0,p}=1\). Finally, apply this product rule to
\(D_a L_{sw}[u]=L_{sw} D_a Z_s[u]\) and use the mixed log likelihood
bounds. All required exponents are finite.
\end{proof}

\subsection{Fourier decay by adapted shifts}
For \(n\in\mathbb Z^d\), define
\begin{equation}
\label{eq:qhat}
\widehat q_\lambda(n;a)=\E[e^{-in\cdot X_\tau^{\lambda,a}}].
\end{equation}
\begin{lemma}[Uniform Fourier decay]
\label[lemma]{lem:fourier-decay}
For every integer \(N\ge1\), there is \(C_N<\infty\), independent of
\(a\in\T^d\) and \(0<\lambda\le1\), such that
\begin{align}
|\widehat q_\lambda(n;a)|&\le C_N(1+|n|)^{-N},\label{eq:qhat-decay}\\
\|\nabla_a\widehat q_\lambda(n;a)\|&\le C_N(1+|n|)^{1-N}.
\label{eq:qhat-der-decay}
\end{align}
\end{lemma}
\begin{proof}
For \(n\ne0\), choose a coordinate direction \(w=e_j\) with
\(|n_j|\ge|n|/\sqrt d\). Repeated differentiation of
\eqref{eq:output-shift-fourier} along \(h=sw\) yields
\[
(in\cdot w)^m\widehat q_\lambda(n;a)
=\E[(\partial_s^mL_{sw}|_0)e^{-in\cdot X_\tau}].
\]
The expectation is a bounded linear functional on \(L^1\), so this
interchange follows from the Banach derivatives of
\cref{lem:output-likelihood-jets}. Their bounds give the value estimate.

Ordinary flow differentiation under expectation gives
\begin{equation}
\label{eq:qhat-a-der}
\nabla_a\widehat q_\lambda(n;a)
=\E[-i(J_\tau^{\lambda,a})^\top n\,e^{-in\cdot X_\tau^{\lambda,a}}].
\end{equation}
For an initial direction \(u\), first differentiate the weighted
characteristic identity in the initial position \(a\), and then take
\(m\) output-line derivatives in \(s\). This order uses the actual mixed
likelihood derivative and does not require an interchange of two orders
of differentiation. The resulting weighted expectation has two terms:
\[
\E[(\partial_s^mD_aL_{sw}[u]|_0)e^{-in\cdot X_\tau}]
+\E[(\partial_s^mL_{sw}|_0)(-in\cdot J_\tau u)e^{-in\cdot X_\tau}].
\]
The mixed derivative bound controls the first term; Cauchy--Schwarz and
\(\|J_\tau\|\le e^{L\tau}\) control the second by
\(B_{m,2}(w)|n|e^{L\tau}|u|\). Thus division by \(|n\cdot w|^m\)
gives the initial-gradient estimate. Finite sums over coordinate
initial and output directions give a constant independent of \(n\).
This is a derivative identity for the actual coefficient; it is not
obtained by differentiating the value inequality. The zero mode is
one and its initial derivative is zero. If there are no coordinates,
only this zero-mode case occurs.
\end{proof}

\subsection{Uniform convergence of density and initial-position derivative}

Let
\[
\widehat p(n;a)
:=
\E[e^{-in\cdot\bar X_\tau^a}]
\]
be the Fourier coefficient of the overdamped endpoint law.

\begin{lemma}[Coefficientwise convergence]
\label[lemma]{lem:fourier-coeff-conv}
For every fixed \(n\in\mathbb Z^d\),
\begin{align}
\sup_{a\in\T^d}
\abs{\widehat q_\lambda(n;a)-\widehat p(n;a)}
&\longrightarrow0,
\label{eq:coef-conv}\\
\sup_{a\in\T^d}
\norm{
\nabla_a\widehat q_\lambda(n;a)
-
\nabla_a\widehat p(n;a)
}
&\longrightarrow0.
\label{eq:coef-der-conv}
\end{align}
\end{lemma}

\begin{proof}
For fixed \(n\),
\[
\abs{
e^{-in\cdot X_\tau^{\lambda,a}}
-
e^{-in\cdot\bar X_\tau^a}
}
\le
\abs n\,
\abs{X_\tau^{\lambda,a}-\bar X_\tau^a}.
\]
Thus \eqref{eq:coef-conv} follows from \cref{lem:endpoint-conv}.

For the derivative, use \eqref{eq:qhat-a-der} and its overdamped analogue:
\[
\nabla_a\widehat p(n;a)
=
\E[
-i\,(\bar J_\tau^a)^\top n\,
e^{-in\cdot\bar X_\tau^a}
].
\]
Add and subtract \(-i(\bar J_\tau^a)^\top n e^{-in\cdot X_\tau^{\lambda,a}}\). The resulting difference is bounded by a constant times
\[
\abs n\,
\E\norm{J_\tau^{\lambda,a}-\bar J_\tau^a}
+
\abs n^2
\E[
\norm{\bar J_\tau^a}
\abs{X_\tau^{\lambda,a}-\bar X_\tau^a}
].
\]
The Jacobians are uniformly bounded, and \cref{lem:endpoint-conv,lem:J-conv} imply \eqref{eq:coef-der-conv}.
\end{proof}

\begin{theorem}[Fixed-time initial-position kernel stability]
\label{thm:kernel-stability}
Under \eqref{eq:torus-assumption}, for every fixed \(\tau>0\),
\begin{align}
\sup_{a,y\in\T^d}
\abs{
q_{\lambda,\tau}(y\mid a)-p_\tau(y\mid a)
}
&\longrightarrow0,
\label{eq:q-unif}\\
\sup_{a,y\in\T^d}
\norm{
\nabla_a q_{\lambda,\tau}(y\mid a)
-
\nabla_a p_\tau(y\mid a)
}
&\longrightarrow0.
\label{eq:q-der-unif}
\end{align}
\end{theorem}

\begin{proof}
Choose \(N>d+2\).  By \cref{lem:fourier-decay},
\[
\abs{\widehat q_\lambda(n;a)}
\le
C_N(1+\abs n)^{-N},
\]
uniformly in \(a,\lambda\).  Passing to the pointwise limit in \(\lambda\) using \cref{lem:fourier-coeff-conv} gives the same bound for \(\widehat p(n;a)\). Therefore
\[
q_{\lambda,\tau}(y\mid a)
=
\sum_{n\in\mathbb Z^d}
\widehat q_\lambda(n;a)e^{in\cdot y},
\qquad
p_\tau(y\mid a)
=
\sum_{n\in\mathbb Z^d}
\widehat p(n;a)e^{in\cdot y}
\]
converge absolutely and uniformly in \(a,y\).  The first series indeed represents the endpoint law: its Fourier coefficients agree with those of the law by construction, and trigonometric polynomials are dense in \(C(\T^d)\). The same holds for the overdamped law.

Now
\[
\sup_{a,y}
\abs{q_{\lambda,\tau}(y\mid a)-p_\tau(y\mid a)}
\le
\sum_{n\in\mathbb Z^d}
\sup_a
\abs{\widehat q_\lambda(n;a)-\widehat p(n;a)}.
\]
Each summand converges to zero by \eqref{eq:coef-conv} and is dominated by \(2C_N(1+\abs n)^{-N}\), which is summable.  Dominated convergence for series proves
\eqref{eq:q-unif}.

For derivatives, \eqref{eq:qhat-der-decay} gives the summable majorant \(C_N(1+\abs n)^{1-N}\) because \(N>d+2\).  Hence the differentiated Fourier series converges absolutely and uniformly, justifying termwise differentiation in \(a\).  By \eqref{eq:coef-der-conv} and dominated convergence,
\[
\sup_{a,y}
\norm{
\nabla_a q_{\lambda,\tau}(y\mid a)
-
\nabla_a p_\tau(y\mid a)
}
\to0.
\]
This proves \eqref{eq:q-der-unif}.
\end{proof}

\begin{lemma}[Stability through the second initial-position derivative]
\label[lemma]{lem:q-second-der}
Under \eqref{eq:torus-assumption}, for every fixed \(\tau>0\) there is \(C_\tau<\infty\) such that, for all sufficiently small \(\lambda\),
\begin{equation}
\label{eq:q-second-unif}
\sup_{a,y\in\T^d}
\norm{\nabla_a^2 q_{\lambda,\tau}(y\mid a)}
\le C_\tau.
\end{equation}
In fact,
\begin{equation}
\label{eq:q-second-conv}
\sup_{a,y}\norm{\nabla_a^2q_{\lambda,\tau}(y\mid a)-\nabla_a^2p_\tau(y\mid a)}\longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
For directions \(u,v\in\R^d\), let
\[
J_t^{\lambda,a}[u]
:=
\partial_aX_t^{\lambda,a}[u],
\qquad
J_t^{\lambda,(2),a}[u,v]
:=
\partial_a^2X_t^{\lambda,a}[u,v].
\]
Differentiating \eqref{eq:J-lambda} once more gives
\begin{align}
J_t^{\lambda,(2),a}[u,v]
=
\int_0^t K_\lambda(t-s)
\Big[
&\nabla b(X_s^{\lambda,a})
J_s^{\lambda,(2),a}[u,v]
\nonumber\\
&+
\nabla^2b(X_s^{\lambda,a})
\big[
J_s^{\lambda,a}[u],
J_s^{\lambda,a}[v]
\big]
\Big]\,\dd s.
\label{eq:J2-lambda}
\end{align}
Because \(0\le K_\lambda\le1\), \(\nabla b\) and \(\nabla^2b\) are bounded, and \(\sup_{a,t\le\tau}\norm{J_t^{\lambda,a}}\le e^{L\tau}\), Gronwall yields
\begin{equation}
\label{eq:J2-unif}
\sup_{0<\lambda\le\lambda_0}
\sup_{a\in\T^d}
\sup_{t\le\tau}
\norm{J_t^{\lambda,(2),a}}
<\infty.
\end{equation}

We next need a summable bound for the Hessian of each Fourier
coefficient. First obtain a uniform third derivative bound, without
decay in the frequency. Let \(\phi(t)=1-\chi(t)\), with \(\chi\) as
in \cref{lem:output-shift-law}. For the baseline \(X=X^{\lambda,a}\), set
\[
g_h(t)=\frac{(\lambda\phi''(t)+\phi'(t))h-b(X_t+\phi(t)h)+b(X_t)}{\sqrt{2D}},
\qquad
R_h^a=\exp\!\left(-\int_0^\tau g_h\cdot\dd W-\frac12\int_0^\tau|g_h|^2\dd t\right).
\]
The pair \((X+\phi h,V+\phi'h)\) starts at \((a+h,0)\) and ends at
the original endpoint. Under \(R_h^a\dd\Pp\) its driver
\(W+\int_0^\cdot g_h\dd t\) is Brownian. Hence
\[
\widehat q_\lambda(n;a+h)=\E[R_h^a e^{-in\cdot X_\tau^{\lambda,a}}].
\]
The proof of \cref{lem:output-likelihood-jets} applies to this control
with \(\phi\) in place of \(\chi\). For every fixed direction \(v\),
the first three derivatives of \(s\mapsto R_{sv}^a\) at zero are bounded
in \(L^1\) uniformly in \(a,\lambda\). Since the Fourier phase has
modulus one, \(D_v^3\widehat q_\lambda(n;a)\) is bounded uniformly
also in \(n\).

Differentiate \eqref{eq:qhat} twice with respect to the initial position.  For coordinate directions \(e_j,e_k\),
\begin{align}
\partial_{a_ja_k}^2\widehat q_\lambda(n;a)
=
\E\Big[
e^{-in\cdot X_\tau^{\lambda,a}}
\big(
&-i\,n\cdot J_{\tau,jk}^{\lambda,(2),a}
\nonumber\\
&-
(n\cdot J_{\tau,j}^{\lambda,a})
(n\cdot J_{\tau,k}^{\lambda,a})
\big)
\Big].
\label{eq:qhat-second}
\end{align}
Formula \eqref{eq:qhat-second} will give convergence for fixed \(n\).
For decay let \(F(a)=\widehat q_\lambda(n;a)\). Taylor's theorem
applied to \(D_v F\) on the lift gives, for \(t>0\),
\[
|D_v^2F(a)|\le \frac{2\|D_v F\|_\infty}{t}
       +\frac t2\|D_v^3F\|_\infty.
\]
For an integer \(m\ge1\), take \(N=2m+1\) in \cref{lem:fourier-decay}
and \(t=(1+|n|)^{-m}\). Both terms are \(O_v((1+|n|)^{-m})\).
Using \(v=e_j,e_k,e_j+e_k\) and polarization gives this bound for
each Hessian entry. Relabeling the order gives
\begin{equation}
\label{eq:qhat-second-decay}
\norm{\nabla_a^2\widehat q_\lambda(n;a)}
\le C_N(1+\abs n)^{2-N}
\end{equation}
uniformly in \(a,\lambda\). Choose \(N>d+3\).  The right side is summable over \(n\in\mathbb Z^d\), so the twice-differentiated Fourier series converges absolutely and uniformly in \((a,y)\).  Termwise differentiation is therefore justified and
\[
\nabla_a^2q_{\lambda,\tau}(y\mid a)
=
\sum_{n\in\mathbb Z^d}
\nabla_a^2\widehat q_\lambda(n;a)e^{in\cdot y}.
\]
Summing \eqref{eq:qhat-second-decay} proves \eqref{eq:q-second-unif}.

For convergence, let \(\bar J^{(2),a}\) solve the overdamped version of \eqref{eq:J2-lambda}, with \(K_\lambda\) replaced by one. Subtracting the two equations, using bounded third derivatives of \(b\), the deterministic bounds for \(J,J^{(2)}\), and \cref{lem:endpoint-conv,lem:J-conv}, gives
\[
\sup_a\norm{J_t^{\lambda,(2),a}-\bar J_t^{(2),a}}_{L^p}
\le L\int_0^t\sup_a\norm{J_s^{\lambda,(2),a}-\bar J_s^{(2),a}}_{L^p}\dd s+C_{p,\tau}\sqrt\lambda.
\]
The missing-kernel integral contributes only \(O(\lambda)\). Gronwall therefore gives an \(O(\sqrt\lambda)\) bound uniformly for \(t\le\tau\). Apply this convergence to the two terms of \eqref{eq:qhat-second}: for each fixed mode, the second parameter derivative converges uniformly in \(a\). The summable majorant \eqref{eq:qhat-second-decay} then permits dominated convergence of the Fourier series, proving \eqref{eq:q-second-conv}.
\end{proof}

\section{Root-density stability and Hellinger geometry}\label{sec:hellinger}

We record a direct argument for the strict positivity needed below.
Fix a start \(a\) and a delay \(\tau>0\). Let \(g\) be the strictly
positive wrapped Gaussian density for the free overdamped endpoint
\(Y\), and write \(p_+,p_-\) for the continuous densities constructed
in \cref{thm:kernel-stability} with drifts \(b,-b\).
On the free path put \(u_t=b(X_t)/\sqrt{2D}\) and
\[
L_\pm=\exp\!\left(\pm\int_0^\tau u_t\cdot\dd W_t
             -\tfrac12\int_0^\tau |u_t|^2\dd t\right).
\]
Girsanov gives \(p_\pm(Y)/g(Y)=\E[L_\pm\mid Y]\).
Conditional Cauchy--Schwarz implies
\[
\frac{p_+(Y)p_-(Y)}{g(Y)^2}
\ge \E[\sqrt{L_+L_-}\mid Y]^2
\ge \exp\!\left(-\frac{\tau\|b\|_\infty^2}{2D}\right).
\]
By continuity and full support of the wrapped Gaussian, the inequality
holds at every endpoint. Thus \(p_+=p_\tau(\cdot\mid a)\) is strictly
positive. Joint continuity and compactness now give
\begin{equation}
\label{eq:c-tau}
c_\tau
:=
\min_{a,y\in\T^d}
p_\tau(y\mid a)
>
0.
\end{equation}
By \eqref{eq:q-unif}, for sufficiently small \(\lambda\),
\begin{equation}
\label{eq:q-positive}
q_{\lambda,\tau}(y\mid a)\ge c_\tau/2
\qquad
\text{for all }a,y.
\end{equation}

Recall the initial-position Fisher matrix from \eqref{eq:I-pos}.

\begin{corollary}[Initial-position root-density stability]
\label[corollary]{cor:root-stability}
For every fixed \(\tau>0\),
\begin{equation}
\label{eq:root-der-unif}
\sup_{a,y\in\T^d}
\norm{
\nabla_a\sqrt{q_{\lambda,\tau}(y\mid a)}
-
\nabla_a\sqrt{p_\tau(y\mid a)}
}
\longrightarrow0.
\end{equation}
In particular,
\[
\nabla_a\sqrt{q_{\lambda,\tau}(\cdot\mid a)}
\longrightarrow
\nabla_a\sqrt{p_\tau(\cdot\mid a)}
\]
in \(L^2(m)\), locally uniformly in \(a\) (indeed uniformly on the torus).
\end{corollary}

\begin{proof}
By \eqref{eq:q-positive},
\[
\nabla_a\sqrt{q_{\lambda,\tau}}
=
\frac{\nabla_aq_{\lambda,\tau}}{2\sqrt{q_{\lambda,\tau}}},
\qquad
\nabla_a\sqrt{p_\tau}
=
\frac{\nabla_ap_\tau}{2\sqrt{p_\tau}}.
\]
The denominators are uniformly bounded away from zero, and the numerators and densities converge uniformly by \cref{thm:kernel-stability}.  The displayed uniform convergence follows.
\end{proof}

\subsection{The shifted initial-position experiment}

Here the shifted law is the kinetic endpoint law with zero initial velocity; the overdamped process supplies the limiting root-density tangent and Fisher matrix. For fixed \(x\), define
\[
a_\lambda(z):=x+\sqrt{\lambda}z
\quad\text{on }\T^d,
\]
and
\[
R_{\lambda,z}^{\mathrm{shift},x,\tau}
(\dd y)
=
q_{\lambda,\tau}(y\mid a_\lambda(z))\,m(\dd y).
\]

\begin{proposition}[Hellinger geometry of the shifted experiment]
\label[proposition]{prop:shift-H}
Fix a compact \(K\subset\R^d\).  Uniformly for \(z,z'\in K\),
\begin{equation}
\label{eq:shift-root-tangent}
\frac{
\sqrt{q_{\lambda,\tau}(\cdot\mid a_\lambda(z))}
-
\sqrt{q_{\lambda,\tau}(\cdot\mid a_\lambda(z'))}
}{
\sqrt{\lambda}
}
\longrightarrow
(z-z')^\top
\nabla_x\sqrt{p_\tau(\cdot\mid x)}
\end{equation}
in \(L^2(m)\), and
\begin{equation}
\label{eq:shift-H}
H^2(
R_{\lambda,z}^{\mathrm{shift},x,\tau},
R_{\lambda,z'}^{\mathrm{shift},x,\tau}
)
=
\frac{\lambda}{8}
(z-z')^\top
\cI_\tau^{\mathrm{pos}}(x)
(z-z')
+
o_K(\lambda).
\end{equation}
\end{proposition}

\begin{proof}
For sufficiently small \(\lambda\), compactness of \(K\) allows all points \(a_\lambda(z)\), \(z\in K\), to be represented in a common local lift of the torus around \(x\); periodicity makes the resulting calculation independent of the chosen lift.  By the fundamental theorem of calculus along the lifted segment from \(a_\lambda(z')\) to \(a_\lambda(z)\),
\begin{align*}
&\frac{
\sqrt{q_{\lambda,\tau}(\cdot\mid a_\lambda(z))}
-
\sqrt{q_{\lambda,\tau}(\cdot\mid a_\lambda(z'))}
}{
\sqrt{\lambda}
}\\
&\qquad=
\int_0^1
(z-z')^\top
\nabla_a
\sqrt{
q_{\lambda,\tau}
\left(
\cdot
\middle|
x+\sqrt{\lambda}[z'+s(z-z')]
\right)
}
\,\dd s.
\end{align*}
Because \(K\) is compact, all intermediate points converge uniformly to \(x\). The uniform convergence \eqref{eq:root-der-unif}, together with continuity of \(\nabla_x\sqrt{p_\tau(\cdot\mid x)}\) in \(x\), proves
\eqref{eq:shift-root-tangent} uniformly for \(z,z'\in K\).

Now
\[
H^2(R_{\lambda,z}^{\mathrm{shift}},R_{\lambda,z'}^{\mathrm{shift}})
=
\frac12
\norm{
\sqrt{q_{\lambda,\tau}(\cdot\mid a_\lambda(z))}
-
\sqrt{q_{\lambda,\tau}(\cdot\mid a_\lambda(z'))}
}_{L^2(m)}^2.
\]
Also,
\[
\cI_\tau^{\mathrm{pos}}(x)
=
4
\int_{\T^d}
\nabla_x\sqrt{p_\tau(y\mid x)}
\nabla_x\sqrt{p_\tau(y\mid x)}^\top
\,m(\dd y).
\]
Substitution of \eqref{eq:shift-root-tangent} proves \eqref{eq:shift-H}.
\end{proof}

\subsection{Nonlinear fixed-time velocity-experiment theorem}

\begin{theorem}[Nonlinear fixed-time Hellinger law on \(\T^d\)]
\label{thm:main-H}
Assume \(b\in C^\infty(\T^d;\R^d)\).  Fix \(x\in\T^d\), \(\tau>0\), and a compact \(K\subset\R^d\).  For the thermally scaled initial-velocity experiment
\[
P_{\lambda,z}^{\mathrm{vel},x,\tau}
=
\Law\!\left(
X_\tau^\lambda
\middle|
X_0=x,\,
V_0=z/\sqrt{\lambda}
\right),
\]
one has, uniformly for \(z,z'\in K\),
\begin{equation}
\label{eq:main-H}
H^2(
P_{\lambda,z}^{\mathrm{vel},x,\tau},
P_{\lambda,z'}^{\mathrm{vel},x,\tau}
)
=
\frac{\lambda}{8}
(z-z')^\top
\cI_\tau^{\mathrm{pos}}(x)
(z-z')
+
o_K(\lambda).
\end{equation}
Equivalently,
\begin{equation}
\label{eq:main-H-scaled}
\lambda^{-1}
H^2(
P_{\lambda,z}^{\mathrm{vel},x,\tau},
P_{\lambda,z'}^{\mathrm{vel},x,\tau}
)
\longrightarrow
\frac18
(z-z')^\top
\cI_\tau^{\mathrm{pos}}(x)
(z-z')
\end{equation}
uniformly on \(K\times K\).
\end{theorem}

\begin{proof}
By \cref{thm:fast-erasure} and the elementary inequality
\begin{equation}
\label{eq:H-KL}
H^2(P,Q)\le\frac12\KL(P\Vert Q),
\end{equation}
valid under our normalization of \(H^2\), the endpoint entropy estimate
\eqref{eq:erasure-KL} gives
\[
\sup_{z\in K}
H(
P_{\lambda,z}^{\mathrm{vel},x,\tau},
R_{\lambda,z}^{\mathrm{shift},x,\tau}
)
=
O_K(\lambda^{3/2}).
\]

By the triangle inequality,
\begin{align*}
&
\abs{
H(
P_{\lambda,z}^{\mathrm{vel}},
P_{\lambda,z'}^{\mathrm{vel}}
)
-
H(
R_{\lambda,z}^{\mathrm{shift}},
R_{\lambda,z'}^{\mathrm{shift}}
)
}\\
&\qquad\le
H(P_{\lambda,z}^{\mathrm{vel}},R_{\lambda,z}^{\mathrm{shift}})
+
H(P_{\lambda,z'}^{\mathrm{vel}},R_{\lambda,z'}^{\mathrm{shift}})
=
O_K(\lambda^{3/2}).
\end{align*}
By \cref{prop:shift-H},
\[
H(
R_{\lambda,z}^{\mathrm{shift}},
R_{\lambda,z'}^{\mathrm{shift}}
)
=
O_K(\sqrt{\lambda}).
\]
Therefore
\[
\abs{
H^2(P_{\lambda,z}^{\mathrm{vel}},P_{\lambda,z'}^{\mathrm{vel}})
-
H^2(R_{\lambda,z}^{\mathrm{shift}},R_{\lambda,z'}^{\mathrm{shift}})
}
=
O_K(\lambda^2).
\]
Combining this with \eqref{eq:shift-H} proves \eqref{eq:main-H}.
\end{proof}

\begin{remark}[Logical separation from the entropy and Fisher results]
\label[remark]{rem:H-not-enough}
The finite-separation Hellinger law \eqref{eq:main-H} does not by itself imply pairwise relative-entropy asymptotics or a derivative-defined Fisher theorem. Those statements are proved below from a stronger likelihood-ratio tangent and, for the Fisher statement, an explicit fixed-\(\lambda\) differentiability lemma.
\end{remark}

\section{Entropy-compatible outer tangent, relative entropy, and Fisher information}
\label{sec:outer-entropy}

Throughout this section \(b\in C^\infty(\T^d;\R^d)\), \(x\in\T^d\), and \(\tau>0\) are fixed.  To lighten notation write
\[
q_\lambda(y;a):=q_{\lambda,\tau}(y\mid a),
\qquad
Q_\lambda(\dd y):=q_\lambda(y;x)\,m(\dd y).
\]
By \cref{thm:kernel-stability} and compact positivity of the overdamped kernel, there exist constants \(0<c_\tau<C_\tau<\infty\) (renaming the lower bound in \eqref{eq:q-positive}) such that, for all sufficiently small \(\lambda\),
\begin{equation}
\label{eq:q-two-sided}
c_\tau
\le
q_\lambda(y;a)
\le
C_\tau
\qquad
(a,y\in\T^d).
\end{equation}
Define the underdamped initial-position score at \(x\),
\begin{equation}
\label{eq:S-lambda}
S_\lambda(y)
:=
\nabla_a\log q_\lambda(y;a)\big|_{a=x}.
\end{equation}
Then
\begin{equation}
\label{eq:S-mean-zero}
\E_{Q_\lambda}S_\lambda=0.
\end{equation}

\begin{proposition}[Shifted-experiment likelihood-ratio tangent]
\label[proposition]{prop:shift-LR}
For \(z\in\R^d\), let
\[
a_\lambda(z):=x+\sqrt{\lambda}z
\quad\text{on }\T^d.
\]
Then
\begin{equation}
\label{eq:shift-LR}
\frac{q_\lambda(y;a_\lambda(z))}{q_\lambda(y;x)}
=
1+\sqrt{\lambda}\,z^\top S_\lambda(y)
+
\rho_{\lambda,z}^{\mathrm{shift}}(y),
\end{equation}
where for every \(p\ge1\),
\begin{equation}
\label{eq:shift-rho-Lp}
\norm{\rho_{\lambda,z}^{\mathrm{shift}}}_{L^p(Q_\lambda)}
\le
C_{\tau,p}\lambda\abs z^2.
\end{equation}
Moreover,
\begin{equation}
\label{eq:S-unif-conv}
\sup_{y\in\T^d}
\norm{
S_\lambda(y)
-
s_\tau^{\mathrm{pos}}(y;x)
}
\longrightarrow0,
\qquad
s_\tau^{\mathrm{pos}}(y;x)
:=
\nabla_x\log p_\tau(y\mid x),
\end{equation}
and hence
\begin{equation}
\label{eq:I-lambda-conv}
\cI_{\lambda,\tau}^{\mathrm{shift}}(x)
:=
\E_{Q_\lambda}[S_\lambda S_\lambda^\top]
\longrightarrow
\cI_\tau^{\mathrm{pos}}(x).
\end{equation}
\end{proposition}

\begin{proof}
Work in a periodic lift around the segment joining \(x\) and \(x+\sqrt{\lambda}z\).  Taylor's theorem in the initial-position variable and \cref{lem:q-second-der} give
\[
q_\lambda(y;x+\sqrt{\lambda}z)
=
q_\lambda(y;x)
+
\sqrt{\lambda}\,
z^\top\nabla_aq_\lambda(y;x)
+
R_{\lambda,z}(y),
\]
with
\[
\abs{R_{\lambda,z}(y)}
\le
C_\tau\lambda\abs z^2.
\]
Divide by \(q_\lambda(y;x)\), which is bounded below by
\eqref{eq:q-two-sided}.  This proves \eqref{eq:shift-LR} and the pointwise bound
\[
\abs{\rho_{\lambda,z}^{\mathrm{shift}}(y)}
\le
C_\tau\lambda\abs z^2,
\]
hence \eqref{eq:shift-rho-Lp} for every \(p\ge1\).

Equation \eqref{eq:S-mean-zero} follows by differentiating \(\int q_\lambda(y;a)m(\dd y)=1\) at \(a=x\). The uniform kernel and derivative convergence in \cref{thm:kernel-stability}, together with the two-sided lower bound
\eqref{eq:q-two-sided}, gives \eqref{eq:S-unif-conv}.  Since the scores are then
uniformly bounded, \eqref{eq:I-lambda-conv} follows by dominated convergence.
\end{proof}

We next transfer the shifted likelihood-ratio tangent to the true velocity experiment.  Let \(p_{\lambda,z}\) denote the density with respect to \(m\) of \(P_{\lambda,z}^{\mathrm{vel},x,\tau}\).  At \(z=0\),
\begin{equation}
\label{eq:p0=q}
p_{\lambda,0}(y)=q_\lambda(y;x),
\end{equation}
so \(Q_\lambda=P_{\lambda,0}^{\mathrm{vel},x,\tau}\).

\begin{lemma}[Uniform density stability of the velocity family]
\label[lemma]{lem:vel-density-stability}
For every compact \(K\subset\R^d\),
\begin{equation}
\label{eq:vel-density-stability}
\sup_{z\in K}
\sup_{y\in\T^d}
\abs{
p_{\lambda,z}(y)-p_\tau(y\mid x)
}
\longrightarrow0.
\end{equation}
In particular, for every compact \(K\), there is \(c_{\tau,K}>0\) such that for all sufficiently small \(\lambda\),
\begin{equation}
\label{eq:pvel-positive}
\inf_{z\in K}\inf_{y\in\T^d}
p_{\lambda,z}(y)
\ge
c_{\tau,K}.
\end{equation}
\end{lemma}

\begin{proof}
Apply \cref{lem:output-shift-law} with initial velocity
\(z/\sqrt\lambda\). Since \(\chi(0)=\chi'(0)=0\), the shift
preserves that velocity. The bounds on the output derivatives
of \(c_{sw}\) involve only the derivatives of \(b\) and \(\chi\),
uniformly over the baseline paths. The likelihood derivative
estimates of \cref{lem:output-likelihood-jets} therefore hold for
every such velocity with the same constants. As in
\cref{lem:fourier-decay}, for every \(N\),
\begin{equation}
\label{eq:pvel-fourier-tail}
\sup_{z\in K}
\abs{\widehat p_{\lambda,z}(n)}
\le
C_{N,K}(1+\abs n)^{-N}.
\end{equation}

For each fixed Fourier mode \(n\), synchronously couple the velocity system with the shifted-position system.  By \cref{lem:path-erasure},
\[
\sup_{z\in K}
\E\abs{
X_\tau^{\mathrm{vel},z}
-
X_\tau^{\mathrm{shift},z}
}
=
O_K(\lambda^{3/2}),
\]
and therefore
\[
\sup_{z\in K}
\abs{
\widehat p_{\lambda,z}(n)
-
\widehat q_\lambda(n;x+\sqrt{\lambda}z)
}
\le
\abs n\,O_K(\lambda^{3/2}).
\]
By \cref{thm:kernel-stability}, \(q_\lambda(\cdot\mid a)\to p_\tau(\cdot\mid a)\) uniformly in \(a\), and continuity of \(p_\tau(\cdot\mid a)\) in the initial point gives
\[
\sup_{z\in K,y}
\abs{
q_\lambda(y\mid x+\sqrt{\lambda}z)-p_\tau(y\mid x)
}
\to0.
\]
Thus every fixed Fourier coefficient of \(p_{\lambda,z}\) converges uniformly on \(K\) to the corresponding coefficient of \(p_\tau(\cdot\mid x)\). Choose \(N>d+1\) in \eqref{eq:pvel-fourier-tail}; dominated convergence for the Fourier series yields \eqref{eq:vel-density-stability}. The lower bound \eqref{eq:pvel-positive} follows from strict positivity of \(p_\tau(\cdot\mid x)\) on the compact torus.
\end{proof}

\begin{theorem}[Entropy-compatible velocity likelihood-ratio tangent]
\label{thm:velocity-LR}
For each finite \(p\ge2\) and all sufficiently small positive \(\lambda\),
\begin{equation}
\label{eq:velocity-LR}
\frac{p_{\lambda,z}(y)}{p_{\lambda,0}(y)}
=
1+\sqrt{\lambda}\,z^\top S_\lambda(y)
+
\rho_{\lambda,z}^{\mathrm{vel}}(y),
\end{equation}
where, for every \(z\in\R^d\),
\begin{equation}
\label{eq:velocity-rho-Lp}
\norm{\rho_{\lambda,z}^{\mathrm{vel}}}_{L^p(Q_\lambda)}
\le
C_{p,\tau}
\left[
\lambda\abs z^2
+
\lambda^{3/2}\abs z
\exp\!\left(C_{p,\tau}\lambda^3\abs z^2\right)
\right].
\end{equation}
In particular, uniformly for \(z\) in compact sets,
\[
\norm{\rho_{\lambda,z}^{\mathrm{vel}}}_{L^p(Q_\lambda)}
=
O_K(\lambda).
\]
\end{theorem}

\begin{proof}
Write
\[
r_{\lambda,z}(y):=q_\lambda(y;x+\sqrt{\lambda}z).
\]
By \eqref{eq:q-two-sided},
\[
\sup_{\lambda,z,y}
\frac{r_{\lambda,z}(y)}{q_\lambda(y;x)}
\le
C_\tau,
\]
where the supremum in \(z\) is harmless because the shifted starting point is taken modulo the torus.

From \cref{prop:erasure-Lp},
\[
\int
\left|
\frac{p_{\lambda,z}}{r_{\lambda,z}}-1
\right|^p
r_{\lambda,z}\,\dd m
\le
C_{p,\tau}
\lambda^{3p/2}\abs z^p
e^{C_{p,\tau}\lambda^3\abs z^2}.
\]
Therefore
\begin{align*}
&
\norm{
(p_{\lambda,z}-r_{\lambda,z})/q_\lambda(\cdot;x)
}_{L^p(Q_\lambda)}^p
\\
&\qquad=
\int
\left|
\frac{p_{\lambda,z}}{r_{\lambda,z}}-1
\right|^p
\left(
\frac{r_{\lambda,z}}{q_\lambda(\cdot;x)}
\right)^{p-1}
r_{\lambda,z}\,\dd m
\\
&\qquad\le
C_{p,\tau}
\lambda^{3p/2}\abs z^p
e^{C_{p,\tau}\lambda^3\abs z^2}.
\end{align*}
Taking \(p\)-th roots and adding the shifted remainder from \cref{prop:shift-LR} proves \eqref{eq:velocity-LR}--\eqref{eq:velocity-rho-Lp}.
\end{proof}

\begin{theorem}[Fixed-time outer Maxwell mutual information]
\label{thm:outer-MI}
Let
\[
Z:=\sqrt{\lambda}V_0
\sim
N(0,D\Id)
\]
independently of the driving Brownian motion, conditional on \(X_0=x\).  Then
\begin{equation}
\label{eq:outer-MI}
I(V_0;X_\tau^\lambda\mid X_0=x)
=
\frac{D\lambda}{2}
\Tr\cI_\tau^{\mathrm{pos}}(x)
+
o(\lambda).
\end{equation}
\end{theorem}

\begin{proof}
Because \(V_0\mapsto Z=\sqrt{\lambda}V_0\) is invertible,
\[
I(V_0;X_\tau^\lambda\mid X_0=x)
=
I(Z;X_\tau^\lambda\mid X_0=x).
\]
Apply \cref{thm:abstract-MI} with
\[
\eps=\lambda,
\qquad
A=\Id,
\qquad
C=D\Id,
\qquad
Q_\lambda=P_{\lambda,0}^{\mathrm{vel},x,\tau},
\qquad
S_\lambda\ \text{as in \eqref{eq:S-lambda}}.
\]
By \eqref{eq:I-lambda-conv}, the score covariance converges to \(\cI_\tau^{\mathrm{pos}}(x)\), and the scores have uniformly bounded moments of every fixed order because of \eqref{eq:q-two-sided} and \cref{thm:kernel-stability}.

It remains to verify the averaged remainder assumptions. Using \eqref{eq:velocity-rho-Lp} with \(p=2\),
\[
\E_Z
\norm{\rho_{\lambda,Z}^{\mathrm{vel}}}_{L^2(Q_\lambda)}^2
=
O(\lambda^2).
\]
Using it with \(p=3\),
\[
\E_Z
\norm{\rho_{\lambda,Z}^{\mathrm{vel}}}_{L^3(Q_\lambda)}^3
=
O(\lambda^3).
\]
Indeed, for sufficiently small \(\lambda\), every Gaussian moment multiplied by \(\exp(C\lambda^3\abs Z^2)\) is uniformly finite.  These estimates are \(o(\lambda)\), so \cref{thm:abstract-MI} with \(\eta=1\) gives
\eqref{eq:outer-MI}.
\end{proof}

\begin{theorem}[Pairwise relative-entropy geometry]
\label{thm:outer-KL}
For every compact \(K\subset\R^d\), uniformly for \(z,z'\in K\),
\begin{equation}
\label{eq:outer-KL}
\KL\!\left(
P_{\lambda,z}^{\mathrm{vel},x,\tau}
\Vert
P_{\lambda,z'}^{\mathrm{vel},x,\tau}
\right)
=
\frac{\lambda}{2}
(z-z')^\top
\cI_\tau^{\mathrm{pos}}(x)
(z-z')
+
o_K(\lambda).
\end{equation}
\end{theorem}

\begin{proof}
Set
\[
\delta_{\lambda,z}
:=
\frac{p_{\lambda,z}}{q_\lambda(\cdot;x)}-1.
\]
By \cref{thm:velocity-LR}, uniformly for \(z\in K\),
\begin{equation}
\label{eq:delta-LR}
\delta_{\lambda,z}
=
\sqrt{\lambda}\,z^\top S_\lambda
+
\rho_{\lambda,z}^{\mathrm{vel}},
\qquad
\norm{\rho_{\lambda,z}^{\mathrm{vel}}}_{L^2(Q_\lambda)}
+
\norm{\rho_{\lambda,z}^{\mathrm{vel}}}_{L^3(Q_\lambda)}
=
O_K(\lambda).
\end{equation}
By \cref{lem:vel-density-stability} and \eqref{eq:q-two-sided},
\begin{equation}
\label{eq:denom-lower}
\inf_{z\in K,y}
\left(1+\delta_{\lambda,z}(y)\right)
=
\inf_{z\in K,y}
\frac{p_{\lambda,z}(y)}{q_\lambda(y;x)}
\ge
c_{\tau,K}'>0
\end{equation}
for small \(\lambda\).

For \(z,z'\in K\), define
\[
u_{\lambda,z,z'}
:=
\frac{
\delta_{\lambda,z}-\delta_{\lambda,z'}
}{
1+\delta_{\lambda,z'}
}.
\]
Then
\[
\frac{\dd P_{\lambda,z}^{\mathrm{vel}}}
     {\dd P_{\lambda,z'}^{\mathrm{vel}}}
=
1+u_{\lambda,z,z'},
\qquad
\E_{P_{\lambda,z'}^{\mathrm{vel}}}
u_{\lambda,z,z'}=0.
\]
From \eqref{eq:denom-lower}, \eqref{eq:delta-LR}, and uniform boundedness of \(S_\lambda\),
\begin{equation}
\label{eq:u-L3}
\E_{P_{\lambda,z'}^{\mathrm{vel}}}
\abs{u_{\lambda,z,z'}}^3
=
O_K(\lambda^{3/2}).
\end{equation}
Using the global expansion \eqref{eq:g-rem} with \(\eta=1\),
\begin{equation}
\label{eq:KL-u}
\KL(
P_{\lambda,z}^{\mathrm{vel}}
\Vert
P_{\lambda,z'}^{\mathrm{vel}})
=
\frac12
\E_{P_{\lambda,z'}^{\mathrm{vel}}}
u_{\lambda,z,z'}^2
+
o_K(\lambda).
\end{equation}

Now
\[
\E_{P_{\lambda,z'}^{\mathrm{vel}}}u_{\lambda,z,z'}^2
=
\E_{Q_\lambda}
\frac{
(\delta_{\lambda,z}-\delta_{\lambda,z'})^2
}{
1+\delta_{\lambda,z'}
}.
\]
The difference between this and \(\E_{Q_\lambda}(\delta_{\lambda,z}-\delta_{\lambda,z'})^2\) is bounded, by
\eqref{eq:denom-lower} and Hölder, by
\[
C
\norm{\delta_{\lambda,z}-\delta_{\lambda,z'}}_{L^3(Q_\lambda)}^2
\norm{\delta_{\lambda,z'}}_{L^3(Q_\lambda)}
=
O_K(\lambda^{3/2}).
\]
Finally \eqref{eq:delta-LR} gives
\begin{align*}
\E_{Q_\lambda}
(\delta_{\lambda,z}-\delta_{\lambda,z'})^2
&=
\lambda
(z-z')^\top
\E_{Q_\lambda}[S_\lambda S_\lambda^\top]
(z-z')
+
O_K(\lambda^{3/2})\\
&=
\lambda
(z-z')^\top
\cI_\tau^{\mathrm{pos}}(x)
(z-z')
+
o_K(\lambda),
\end{align*}
where the last line uses \eqref{eq:I-lambda-conv}. Substitution into \eqref{eq:KL-u} proves \eqref{eq:outer-KL}.
\end{proof}

\begin{lemma}[Fixed-\(\lambda\) weighted-\(L^2\) differentiability of the velocity family]
\label[lemma]{lem:vel-diff}
Fix \(\tau>0\).  There exists \(\lambda_\tau>0\) such that for every \(0<\lambda\le\lambda_\tau\) the map
\[
z\longmapsto
\frac{p_{\lambda,z}}{p_{\lambda,0}}
\]
is continuously differentiable from a neighborhood of \(0\in\R^d\) into \(L^2(Q_\lambda)\).  Equivalently, \(z\mapsto p_{\lambda,z}\) is continuously differentiable for the weighted norm
\begin{equation}
\label{eq:weighted-density-norm}
\norm f_{\lambda,*}^2
:=
\int_{\T^d}
\frac{\abs{f(y)}^2}{p_{\lambda,0}(y)}\,m(\dd y).
\end{equation}
Consequently, for every \(h\in\R^d\),
\begin{equation}
\label{eq:vel-score-diffquot}
\frac1t
\left(
\frac{p_{\lambda,th}}{p_{\lambda,0}}-1
\right)
\longrightarrow
h^\top s_{\lambda}^{\mathrm{vel}}
\quad\text{in }L^2(Q_\lambda)
\end{equation}
as \(t\to0\), where
\[
s_\lambda^{\mathrm{vel}}(y)
:=
\nabla_z\log p_{\lambda,z}(y)\big|_{z=0}.
\]
\end{lemma}

\begin{proof}
Fix \(0<\lambda\le\lambda_\tau\), with \(\lambda_\tau\) small enough that
\eqref{eq:q-two-sided} holds. We first compute how a change in the initial velocity affects the position along a fixed Brownian path. We then use the endpoint likelihood to prove differentiability of the density ratio.
For initial data
\[
X_0=x,\qquad V_0=z/\sqrt{\lambda},
\]
the position Volterra equation is
\begin{equation}
\label{eq:volterra-z}
X_t^{\lambda,z}
=
x
+
\sqrt{\lambda}K_\lambda(t)z
+
\int_0^t
K_\lambda(t-s)b(X_s^{\lambda,z})\,\dd s
+
\sqrt{2D}\int_0^tK_\lambda(t-s)\,\dd W_s.
\end{equation}
The derivative
\[
H_t^{\lambda,z}:=\nabla_zX_t^{\lambda,z}
\]
therefore exists pathwise and solves
\begin{equation}
\label{eq:H-z}
H_t^{\lambda,z}
=
\sqrt{\lambda}K_\lambda(t)\Id
+
\int_0^t
K_\lambda(t-s)
\nabla b(X_s^{\lambda,z})H_s^{\lambda,z}\,\dd s.
\end{equation}
Thus
\begin{equation}
\label{eq:H-z-bound}
\sup_{z\in U}\sup_{t\le\tau}
\norm{H_t^{\lambda,z}}
\le
\sqrt{\lambda}e^{L\tau}
\end{equation}
for every bounded neighborhood \(U\) of \(0\). Ordinary smooth-flow
estimates give the indicated parameter derivatives; a separate
likelihood argument below supplies their summable Fourier majorants.

For \(n\in\mathbb Z^d\), write
\[
\widehat p_{\lambda,z}(n)
=
\E e^{-in\cdot X_\tau^{\lambda,z}}.
\]
Differentiating under the expectation, justified by
\eqref{eq:H-z-bound}, gives for each coordinate \(j\)
\begin{equation}
\label{eq:p-hat-z-der}
\partial_{z_j}\widehat p_{\lambda,z}(n)
=
\E\left[
-i\,n\cdot H_{\tau,j}^{\lambda,z}
e^{-in\cdot X_\tau^{\lambda,z}}
\right].
\end{equation}
For the likelihood argument let \((X,V)\) denote the baseline with \(V_0=0\), and put \(Y=X_\tau\bmod 2\pi\), so \(Q_\lambda=\Law(Y)\). Use the function \(f\) defined in \eqref{eq:control-constants}--\eqref{eq:control-shape}. Those formulas make sense for all \(\lambda,\tau>0\), since \(A_{\lambda,\tau}>0\). Direct differentiation gives \(f(0)=f(\tau)=0\), \(f'(0)=1/\sqrt\lambda\) and \(\lambda f''(t)+f'(t)=-c_{\lambda,\tau}a_{\tau-t}\). On the lift put
\[
h_t(z)=\frac{b(X_t+f(t)z)-b(X_t)+c_{\lambda,\tau}a_{\tau-t}z}{\sqrt{2D}}.
\]
The shifted pair \((X+fz,V+f'z)\) starts at \((x,z/\sqrt\lambda)\) and has unchanged final position.
Substitution in \eqref{eq:langevin} gives the original drift evaluated on the shifted pair with driving process \(W-\int_0^\cdot h_t(z)\,\dd t\). Write
\[
U_z=\int_0^\tau h_t(z)\cdot\dd W_t-\tfrac12\int_0^\tau |h_t(z)|^2\dd t,
\qquad L_z=e^{U_z}.
\]
For fixed \(\lambda,\tau>0\), the control and its first three parameter derivatives are deterministically bounded on compact label sets, by smooth periodicity. Novikov's condition holds for every constant multiple of the control. Under \(L_z\,\dd\Pp\) the new driver is Brownian, so uniqueness in law gives, also after projection,
\[
\frac{\dd P_{\lambda,z}}{\dd Q_\lambda}(Y)
=\E[L_z\mid Y].
\]

Taylor's formula for the control and the Burkholder--Davis--Gundy inequality give two continuous parameter derivatives of \(U_z\) in every finite \(L^p\), locally bounded in \(z\). The same holds for the energy term by ordinary differentiation. Normalizing the exponential for each real multiple of \(h\) bounds \(\E e^{qU_z}\) locally for every real \(q\). Thus \(L_z\) is \(C^2\) into \(L^2\), with
\[
\partial_i L_z=L_z\partial_i U_z,\qquad
\partial_{ij}L_z=L_z(\partial_{ij}U_z+\partial_iU_z\,\partial_jU_z).
\]
Indeed, \(\abs{e^v-e^u-e^u(v-u)}\le (e^v+e^u)|v-u|^2/2\) and H\"older's inequality give the first formula in every finite \(L^p\). The product rule with doubled exponents gives the second. Conditional expectation is a contraction, so the endpoint ratio is \(C^2\) into \(L^2(Q_\lambda)\).

The preceding \(L^2\) argument required only \(\lambda,\tau>0\). To identify an ordinary density derivative, multiply this map by a smooth, compactly supported cutoff equal to one near a chosen label. Its Fourier coefficient functionals \(r\mapsto\int re^{-in\cdot y}\dd Q_\lambda\) have norm at most one. The cutoff coefficients have uniformly bounded second derivatives and, by \eqref{eq:pvel-fourier-tail}, values \(O((1+|n|)^{-2m})\) for every integer \(m\ge1\). A first difference with step \((1+|n|)^{-m}\) and Taylor's remainder bound give first derivatives \(O((1+|n|)^{-m})\). Taking \(m>d\) gives locally uniform summability of both series. Hence \(z\mapsto p_{\lambda,z}\) is \(C^1\) into \(C(\T^d)\). This argument works about every label. This Fourier argument uses only \(0<\lambda\le1\) and fixed \(\tau>0\), since the decay bound \eqref{eq:pvel-fourier-tail} holds throughout this range. The constants here may depend on \(\lambda,\tau\) and the chosen neighborhood.

At \(z=0\),
\[
p_{\lambda,0}(y)=q_\lambda(y;x)\ge c_\tau>0
\]
by \eqref{eq:q-two-sided}.  Hence uniform convergence in \(y\) of the ordinary density difference quotient implies convergence in the weighted norm: for every \(h\),
\begin{align*}
&
\norm{
\frac{p_{\lambda,th}-p_{\lambda,0}}{t}
-
h^\top\nabla_zp_{\lambda,0}
}_{\lambda,*}^2\\
&\qquad\le
\frac{m(\T^d)}{c_\tau}
\sup_{y\in\T^d}
\abs{
\frac{p_{\lambda,th}(y)-p_{\lambda,0}(y)}{t}
-
h^\top\nabla_zp_{\lambda,0}(y)
}^2
\longrightarrow0.
\end{align*}
Finally,
\[
h^\top s_\lambda^{\mathrm{vel}}
=
\frac{h^\top\nabla_zp_{\lambda,0}}{p_{\lambda,0}},
\]
and the identity between the weighted norm
\eqref{eq:weighted-density-norm} and \(L^2(Q_\lambda)\) after division by
\(p_{\lambda,0}\) gives \eqref{eq:vel-score-diffquot}.
\end{proof}

\begin{theorem}[Derivative-defined velocity Fisher law]
\label{thm:velocity-Fisher}
Define the genuine Fisher information matrix of the finite-\(\lambda\) velocity family at \(z=0\) by
\begin{equation}
\label{eq:J-vel}
\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)
:=
\E_{Q_\lambda}
\left[
s_\lambda^{\mathrm{vel}}
(s_\lambda^{\mathrm{vel}})^\top
\right].
\end{equation}
Then
\begin{equation}
\label{eq:score-conv}
\norm{
s_\lambda^{\mathrm{vel}}
-
\sqrt{\lambda}S_\lambda
}_{L^2(Q_\lambda)}
=
O_\tau(\lambda^{3/2}),
\end{equation}
and therefore
\begin{equation}
\label{eq:Fisher-law}
\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)
=
\lambda
\cI_\tau^{\mathrm{pos}}(x)
+
o(\lambda).
\end{equation}
Equivalently,
\[
\norm{
\lambda^{-1/2}s_\lambda^{\mathrm{vel}}
-
s_\tau^{\mathrm{pos}}(\cdot;x)
}_{L^2(Q_\lambda)}
\longrightarrow0,
\]
using \eqref{eq:S-unif-conv}.
\end{theorem}

\begin{proof}
Fix \(h\in\R^d\).  Substitute \(z=th\) in
\eqref{eq:velocity-LR} and divide by \(t\neq0\):
\[
\frac1t
\left(
\frac{p_{\lambda,th}}{p_{\lambda,0}}-1
\right)
=
\sqrt{\lambda}\,h^\top S_\lambda
+
\frac{\rho_{\lambda,th}^{\mathrm{vel}}}{t}.
\]
By \eqref{eq:velocity-rho-Lp} with \(p=2\),
\[
\norm{
\rho_{\lambda,th}^{\mathrm{vel}}/t
}_{L^2(Q_\lambda)}
\le
C_\tau
\left[
\lambda\abs t\abs h^2
+
\lambda^{3/2}\abs h
e^{C_\tau\lambda^3t^2\abs h^2}
\right].
\]
Let \(t\to0\).  By \cref{lem:vel-diff}, the density difference quotient converges to \(h^\top s_\lambda^{\mathrm{vel}}\) in \(L^2(Q_\lambda)\). Hence \(\rho_{\lambda,th}^{\mathrm{vel}}/t\) converges to \(h^\top(s_\lambda^{\mathrm{vel}}-\sqrt\lambda S_\lambda)\). Thus
\[
\norm{
h^\top(
s_\lambda^{\mathrm{vel}}
-
\sqrt{\lambda}S_\lambda)
}_{L^2(Q_\lambda)}
\le
C_\tau\lambda^{3/2}\abs h.
\]
Apply this to the coordinate directions to obtain \eqref{eq:score-conv}.

Now
\begin{align*}
\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)
&=
\lambda
\E_{Q_\lambda}[S_\lambda S_\lambda^\top]
+
O(\lambda^2)\\
&=
\lambda
\cI_\tau^{\mathrm{pos}}(x)
+
o(\lambda),
\end{align*}
where the \(O(\lambda^2)\) cross term follows from
\eqref{eq:score-conv} and uniform \(L^2\)-boundedness of \(S_\lambda\), while
\eqref{eq:I-lambda-conv} gives the last equality.
\end{proof}

\begin{proof}[Completion of \cref{thm:main}]
The Hellinger, relative-entropy, Fisher, and Maxwell-prior conclusions are \cref{thm:main-H,thm:outer-KL,thm:velocity-Fisher,thm:outer-MI}. To obtain experiment contraction, use \cref{thm:velocity-LR} and
\[
\norm{P_{\lambda,z}-Q_\lambda}_{\mathrm{TV}}
\le\tfrac12\norm{\dd P_{\lambda,z}/\dd Q_\lambda-1}_{L^2(Q_\lambda)}
=O_K(\sqrt\lambda).
\]
The identity kernel compares the experiment with the constant family \(\{Q_\lambda:z\in K\}\), which is exactly equivalent to observing a single parameter-independent point.
\end{proof}

\section{Uniform short-time geometry and matching}
\label{sec:matching}

The fixed-time density lower bound deteriorates as \(\tau\downarrow0\). We first combine an elementary overdamped Fisher estimate with the frozen-force comparisons to match information and pairwise geometry on explicit overlap windows. A direct path perturbation then supplies the missing uniform likelihood-ratio and derivative estimates and removes the overlap restriction.

\subsection{The position Fisher matrix and the comparison overlap}

\begin{proposition}[Short-time starting-position Fisher matrix]
\label[proposition]{prop:short-time-Fisher}
For \(b\in C^\infty(\T^d;\R^d)\) and fixed \(D>0\),
\begin{equation}
\label{eq:short-time-Fisher}
\cI_\tau^{\mathrm{pos}}(x)=\frac{1}{2D\tau}\Id+O(1),\qquad\tau\downarrow0,
\end{equation}
uniformly in \(x\), in operator norm.
\end{proposition}
\begin{proof}
Put \(\sigma=\sqrt{2D}\), write \(X_s\) for the lifted overdamped solution started at a fixed lift of \(x\), and let \(Y=X_\tau\bmod2\pi\). All constants below are uniform in \(x\) and \(0<\tau\le1\).
For a displacement \(z\), set \(w_s=1-s/\tau\) and
\[
u_s(z)=\sigma^{-1}\left[\frac z\tau+b(X_s+w_sz)-b(X_s)\right].
\]
The path \(X_s+w_sz\) starts at \(x+z\), has terminal value \(X_\tau\), and solves the original equation driven by \(W-\int_0^\cdot u_s(z)\dd s\). This adapted control is bounded by \(\sigma^{-1}(\tau^{-1}+\norm{\nabla b}_\infty)\abs z\). Its normalized Girsanov likelihood therefore represents the change of starting point. For bounded measurable \(f\), differentiating this likelihood at zero in \(L^p\) gives the integration-by-parts identity
\begin{equation}
\label{eq:short-time-IBP}
\partial_h\E_x f(Y)=\E_x[f(Y)A_h],\qquad
A_h=\frac1\sigma\int_0^\tau
\left\langle\frac h\tau+w_s\nabla b(X_s)h,\dd W_s\right\rangle.
\end{equation}
Here the nonlinear control has a quadratic remainder in \(z\), since \(\nabla^2b\) is bounded; the corresponding exponential-moment bounds justify the \(L^p\) differentiation. Conditioning shows that the genuine starting-position score satisfies \(S_h(Y)=\E[A_h\mid Y]\). Indeed, differentiating the continuous kernel under the integral using the bounded gradient from \cref{thm:kernel-stability} identifies \(S_h(y)=h^\top\nabla_x\log p_\tau(y\mid x)\) almost everywhere.

Let \(N_h=\langle h,W_\tau\rangle/(\sigma\tau)\) and \(C_h=\E[N_h\mid Y]\). Bounded \(\nabla b\), It\^o isometry, and conditional contraction give
\[
\norm{S_h-C_h}_2\le C\sqrt\tau\abs h,
\qquad
\norm{C_h}_2\le\norm{N_h}_2=\frac{\abs h}{\sqrt{2D\tau}}.
\]
For the reverse comparison, let \(\Delta_x(y)\) be the centered representative of \(y-x\), and set
\[
K_x(y)=\frac{\Delta_x(y)-\tau b(x)}{2D\tau},
\qquad
\operatorname{wind}(v)=v-\Delta_0(v\bmod2\pi).
\]
The integrated equation gives the exact identity
\[
K_x(Y)=\frac{W_\tau}{\sigma\tau}+R_\tau,
\quad
R_\tau=\frac{\int_0^\tau[b(X_s)-b(x)]\dd s-\operatorname{wind}(X_\tau-x)}{2D\tau}.
\]
The actual displacement moments satisfy \(\norm{X_s-x}_{L^q}\le C_q\sqrt s\) for \(s\le1\). Lipschitz continuity of \(b\) bounds the drift numerator in \(L^2\) by \(C\tau^{3/2}\). Also, \(\operatorname{wind}(v)=0\) for \(\abs v<\pi\) and \(\abs{\operatorname{wind}(v)}\le2\abs v\), so \(\abs{\operatorname{wind}(v)}\le2\abs v^3/\pi^2\). The sixth displacement moment gives the same \(L^2\) order for the winding numerator. Thus \(\norm{R_\tau}_2\le C\sqrt\tau\).

Conditional expectation is the \(L^2\) best approximation by functions of \(Y\). Consequently,
\[
0\le\norm{N_h}_2^2-\norm{C_h}_2^2
=\norm{N_h-C_h}_2^2
\le\norm{N_h-\langle h,K_x(Y)\rangle}_2^2
\le C\tau\abs h^2.
\]
Combining this with the score comparison and
\[
\left|\norm{S_h}_2^2-\norm{C_h}_2^2\right|
\le\norm{S_h-C_h}_2\left(2\norm{C_h}_2+\norm{S_h-C_h}_2\right)
\]
yields
\[
\left|h^\top\cI_\tau^{\mathrm{pos}}(x)h-\frac{\abs h^2}{2D\tau}\right|
\le C\abs h^2.
\]
Since the Fisher operator is symmetric, this is precisely the asserted uniform operator-norm bound.
\end{proof}

\begin{theorem}[Uniform mutual-information matching on overlap windows]
\label{thm:scalar-matching}
Let \(b\in C^\infty(\T^d;\R^d)\), use the Maxwell prior, and write \(J_\lambda(\tau)=I(V_0;X_\tau^\lambda\mid X_0=x)\) for the torus endpoint. There are \(C,c,\tau_0>0\) such that
\begin{equation}
\label{eq:matching-bound}
\left|J_\lambda(\tau)-\frac{D\lambda}{2}\Tr\cI_\tau^{\mathrm{pos}}(x)\right|
\le C\left(\frac{\lambda^2}{\tau^2}+\sqrt{\lambda\tau}+\tau^2+\lambda+e^{-c/\tau}\right)
\end{equation}
for \(0<\lambda\le\tau\le\tau_0\), uniformly in \(x\). Consequently, for any nonempty windows \(W_\lambda\subset[\lambda,\tau_0]\) satisfying
\begin{equation}
\label{eq:matching-window}
\sup_{\tau\in W_\lambda}\frac{\lambda}{\tau}\longrightarrow0,
\qquad
\sup_{\tau\in W_\lambda}\frac{\tau^3}{\lambda}\longrightarrow0,
\end{equation}
one has
\begin{equation}
\label{eq:scalar-match}
\sup_{x\in\T^d,\,\tau\in W_\lambda}
\frac{\tau}{\lambda}
\left|J_\lambda(\tau)-\frac{D\lambda}{2}\Tr\cI_\tau^{\mathrm{pos}}(x)\right|
\longrightarrow0.
\end{equation}
For example, \(W_\lambda=[\lambda^{3/4},\lambda^{1/2}]\) satisfies these conditions for small \(\lambda\).
\end{theorem}
\begin{proof}
By \cref{prop:short-time-Fisher}, \((D\lambda/2)\Tr\cI_\tau^{\mathrm{pos}}(x)=d\lambda/(4\tau)+O(\lambda)\). Combine this with \cref{cor:torus-overlap} to obtain \eqref{eq:matching-bound}. After multiplication by \(\tau/\lambda\), its algebraic errors are bounded by a constant times
\[
\lambda/\tau+\sqrt{\tau^3/\lambda}+\tau^3/\lambda+\tau.
\]
All vanish uniformly under \eqref{eq:matching-window}. These conditions force \(\sup_{W_\lambda}\tau\to0\) and eventually \(\lambda\ge\tau^3\) throughout the window. Thus the exponential error is at most \(\tau^{-2}e^{-c/\tau}\), also uniformly vanishing. This proves \eqref{eq:scalar-match}.
\end{proof}

\begin{corollary}[Prior-free geometry on the comparison overlap]
\label[corollary]{cor:pairwise-overlap}
Under the smooth-torus assumptions, each of
\[
\left|H^2(P_{\lambda,z}^{x,\tau},P_{\lambda,z'}^{x,\tau})-\frac\lambda8\Delta z^\top\cI_\tau^{\mathrm{pos}}(x)\Delta z\right|,
\]
\[
\left|\KL(P_{\lambda,z}^{x,\tau}\Vert P_{\lambda,z'}^{x,\tau})-\frac\lambda2\Delta z^\top\cI_\tau^{\mathrm{pos}}(x)\Delta z\right|
\]
is bounded by \(C_K(\lambda^2/\tau^2+\sqrt{\lambda\tau}+\tau^2+\lambda+e^{-c/\tau})\), uniformly for \(x\in\T^d\) and \(z,z'\in K\), where \(\Delta z=z-z'\). After multiplication by \(\tau/\lambda\), both errors tend to zero uniformly on the windows \eqref{eq:matching-window}.
\end{corollary}
\begin{proof}
Combine \cref{thm:frozen-pairwise,prop:short-time-Fisher}. The normalization is identical to the proof of \cref{thm:scalar-matching}.
\end{proof}

\subsection{An endpoint-preserving likelihood-ratio representation}

We now remove the overlap restriction. The key is to perturb a baseline path so that its initial velocity changes while its final position stays fixed. Girsanov's theorem then differentiates the endpoint law directly, without a heat-kernel lower bound uniform in time. Controlled derivative representations for degenerate diffusions are established methodology; see Wang and Zhang \cite{WangZhang2011}. The deterministic control and all estimates needed here are given explicitly.

Throughout this subsection \(b\in C^\infty(\T^d;\R^d)\), \(D>0\), \(0<\lambda\le\tau\le\tau_0\le1\), and \(\kappa=\lambda/\tau\). All path calculations use the periodic lift. For the baseline \(V_0=0\), let \(Y=X_\tau\bmod 2\pi\) be the observed endpoint. All conditioning below is on \(Y\), so the winding number is unobserved. Write \(Q_{\lambda,\tau}=P_{\lambda,0}^{x,\tau}=\Law(Y)\), and let \(s_{\lambda,\tau}^{\mathrm{vel}}\) denote the score for \(z\) at zero. The constants below are uniform in \(x\).

\begin{lemma}[A controlled endpoint density and its derivatives]
\label[lemma]{lem:controlled-density}
Set \(a_t=1-e^{-t/\lambda}\) and
\begin{align}
A_{\lambda,\tau}&=\int_0^\tau a_{\tau-s}^2\dd s=\lambda Q(\tau/\lambda)/2,
&c_{\lambda,\tau}&=\frac{\sqrt\lambda a_\tau}{A_{\lambda,\tau}},\label{eq:control-constants}\\
f_t&=\sqrt\lambda a_t-c_{\lambda,\tau}\int_0^t a_{t-s}a_{\tau-s}\dd s.
&&\label{eq:control-shape}
\end{align}
For the baseline path with \(V_0=0\), define
\[
h_t(z)=\frac{c_{\lambda,\tau}a_{\tau-t}z+b(X_t+f_tz)-b(X_t)}{\sqrt{2D}},
\qquad
L_z=\exp\!\left(\int_0^\tau h_t(z)\cdot\dd W_t-\frac12\int_0^\tau\abs{h_t(z)}^2\dd t\right).
\]
Then the endpoint density ratio is
\begin{equation}
\label{eq:controlled-ratio}
r_z:=\frac{\dd P_{\lambda,z}^{x,\tau}}{\dd Q_{\lambda,\tau}},
\qquad r_z(Y)=\E[L_z\mid Y],
\end{equation}
and its genuine parameter score is
\begin{equation}
\label{eq:controlled-score}
s_{\lambda,\tau}^{\mathrm{vel}}(Y)=\E[M_{\lambda,\tau}\mid Y],
\qquad
M_{\lambda,\tau}
=\frac{c_{\lambda,\tau}}{\sqrt{2D}}\int_0^\tau a_{\tau-t}\dd W_t
+\frac1{\sqrt{2D}}\int_0^\tau f_t\nabla b(X_t)^\top\dd W_t.
\end{equation}
For every fixed finite \(p\ge2\),
\begin{align}
\norm{r_z-1}_{L^p(Q_{\lambda,\tau})}
&\le C_p\sqrt\kappa\,\abs z\,e^{C_p\kappa\abs z^2},\label{eq:controlled-first}\\
\norm{r_z-1-z^\top s_{\lambda,\tau}^{\mathrm{vel}}}_{L^p(Q_{\lambda,\tau})}
&\le C_p\kappa\abs z^2e^{C_p\kappa\abs z^2},\label{eq:controlled-second}\\
\E_{Q_{\lambda,\tau}}[r_z^p+r_z^{-p}]
&\le 2e^{C_p\kappa\abs z^2}.\label{eq:controlled-inverse}
\end{align}
The map \(z\mapsto r_z\) is twice continuously differentiable in each such \(L^p\) space locally in \(z\), and the family is differentiable in quadratic mean at zero.
\end{lemma}
\begin{proof}
The choice of \(f\) follows from solving
\(\lambda f''+f'=g\) with \(f_0=0\), \(f'_0=1/\sqrt\lambda\).
The solution is \(f_t=\sqrt\lambda a_t+\int_0^t a_{t-s}g_s\dd s\).
To cancel the terminal displacement it suffices to choose \(g_s\)
proportional to \(a_{\tau-s}\), with proportionality constant
\(-c_{\lambda,\tau}\) from \eqref{eq:control-constants}. Thus
\[
f_0=f_\tau=0,\qquad f'_0=1/\sqrt\lambda,\qquad
\lambda f''_t+f'_t=-c_{\lambda,\tau}a_{\tau-t}.
\]
On \(0\le s\le\tau/2\), \(a_{\tau-s}\ge1-e^{-1/2}\) since \(\lambda\le\tau\).
Hence \(A_{\lambda,\tau}\asymp\tau\), \(c_{\lambda,\tau}\le C\sqrt\lambda/\tau\), and \(\sup_t|f_t|\le2\sqrt\lambda\). For the last assertion, Cauchy--Schwarz bounds the convolution in \eqref{eq:control-shape} by \(A_{\lambda,\tau}\), since both of its squared-kernel integrals are at most that quantity.

Consider \(X_t^z=X_t+f_tz\) and \(V_t^z=V_t+f'_tz\). Their initial data are \((x,z/\sqrt\lambda)\), and their endpoint position equals \(X_\tau\). Direct substitution into the Langevin equation shows that they solve the equation with drift \(b\) driven by \(W_t-\int_0^t h_s(z)\dd s\). The two terms of \(\sqrt{2D}h\) have time-\(L^2\) norms bounded by
\(c_{\lambda,\tau}\sqrt{A_{\lambda,\tau}}|z|\) and
\(2\|\nabla b\|_\infty\sqrt{\lambda\tau}|z|\), respectively. Thus
\begin{equation}
\label{eq:control-energy}
\int_0^\tau\abs{h_t(z)}^2\dd t\le C\kappa\abs z^2
\end{equation}
deterministically, so Novikov's condition holds. Under the probability measure with density \(L_z\), that driving process is Brownian. Uniqueness in law proves \eqref{eq:controlled-ratio}, also after torus projection.

As in \cref{lem:vel-diff}, the bounded parameter derivatives of
the control on compact sets and the exponential moments of the log
likelihood give two continuous derivatives of \(L_z\) in every
finite \(L^p\). To keep track of the constants, put
\(U_z=\log L_z\) and \(a=\sqrt\kappa|z|\) in the following estimates.
For every real \(q\), normalization with control \(qh(z)\) gives
\[
\E e^{qU_z}\le \exp\!\left(\tfrac12 (q^2-q)_+ C a^2\right).
\]
Here \((r)_+=\max(r,0)\). The time-\(L^2\) norm of
\(h(z)-D_z h(0)[z]\) is at most
\(C\lambda\sqrt\tau|z|^2\le Ca^2\) by Taylor's theorem for \(b\)
and the bound on \(f\). Since \(\int D_z h(0)[z]\cdot\dd W
=z^\top M_{\lambda,\tau}\), the Burkholder--Davis--Gundy inequality
and \eqref{eq:control-energy} give
\[
\|U_z-z^\top M_{\lambda,\tau}\|_p\le C_pa^2,
\qquad \|U_z\|_p\le C_p(a+a^2).
\]
The exponential remainder inequality in the proof of \cref{lem:output-likelihood-jets}
and H\"older give
\[
\|L_z-1-U_z\|_p
\le\tfrac12\|1+L_z\|_{2p}\|U_z\|_{4p}^2
\le C_p a^2 e^{C_p a^2}.
\]
The bound on \(\|L_z-1\|_p\) follows directly from \cref{lem:stoch-exp-Lp}.
Conditional expectation now gives \eqref{eq:controlled-score}--\eqref{eq:controlled-second}.
Conditional Jensen applied to \(t^p\) and \(t^{-p}\) gives
\eqref{eq:controlled-inverse}.

Thus the likelihood ratio has the asserted Banach-space derivatives;
at zero its derivative is the score because \(r_0=1\). For fixed positive
\(\lambda\le1\) and \(\tau\), the Fourier reconstruction and summable
coefficient-derivative estimates in the proof of \cref{lem:vel-diff} give the actual continuous density as a
\(C^1\) function of the thermal parameter in the uniform norm. The baseline law is equivalent to Haar measure: the Girsanov tilt with bounded control relating it to the wrapped free Gaussian is strictly positive, and that Gaussian has a positive density. Hence the baseline density is positive almost everywhere. Differentiating \(P_{\lambda,z}^{x,\tau}=r_z Q_{\lambda,\tau}\) against bounded test functions at zero identifies the ordinary log-density derivative with the likelihood score almost everywhere. This is the pointwise identification used below; no simultaneous
endpointwise \(C^\infty\) version assertion is needed. Finally,
\[
\abs{\sqrt{1+w}-1-w/2}\le w^2/2,\qquad w\ge-1,
\]
together with the \(L^4\) first-order and \(L^2\) second-order bounds, gives quadratic-mean differentiability directly. No differentiation of a finite-separation divergence is involved.
\end{proof}

\begin{theorem}[Uniform short-time score and Fisher matching]
\label{thm:uniform-score}
For every fixed finite \(p\ge2\), uniformly in \(x\) and \(0<\lambda\le\tau\le\tau_0\),
\begin{equation}
\label{eq:uniform-score-match}
\norm{s_{\lambda,\tau}^{\mathrm{vel}}-\sqrt\lambda\,s_\tau^{\mathrm{pos}}(\cdot;x)}_{L^p(Q_{\lambda,\tau})}
\le C_p\sqrt\kappa\,(\tau+\kappa).
\end{equation}
In operator norm, the velocity Fisher matrix satisfies the stronger inner-to-outer estimate
\begin{equation}
\label{eq:uniform-Fisher-free}
\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)
=\frac{(1-e^{-\tau/\lambda})^2}{DQ(\tau/\lambda)}\Id+O(\lambda),
\end{equation}
and therefore
\begin{equation}
\label{eq:uniform-Fisher-match}
\norm{\cJ_{\lambda,\tau}^{\mathrm{vel}}(x)-\lambda\cI_\tau^{\mathrm{pos}}(x)}
\le C(\kappa^2+\lambda).
\end{equation}
For every compact \(K\), the corresponding position-score tangent obeys
\begin{equation}
\label{eq:uniform-LR-pos}
\sup_{z\in K}\norm{r_z-1-\sqrt\lambda\,z^\top s_\tau^{\mathrm{pos}}(\cdot;x)}_{L^p(Q_{\lambda,\tau})}
\le C_{p,K}(\kappa+\tau\sqrt\kappa).
\end{equation}
\end{theorem}
\begin{proof}
Let \(\rho_x(y)\in[-\pi,\pi)^d\) be the representative of \(y-x\), and put \(\beta=b(x)\), \(A=A_{\lambda,\tau}\), \(c=c_{\lambda,\tau}\). Define the endpoint statistics
\[
k_{\mathrm{kin}}(y)=\frac{c}{2D}\big(\rho_x(y)-\beta[\tau-\lambda a_\tau]\big),
\qquad
k_{\mathrm{od}}(y)=\frac{\rho_x(y)-\beta\tau}{2D\tau}.
\]
First, on the baseline kinetic probability space, let
\[
M^0=\frac{c}{\sqrt{2D}}\int_0^\tau a_{\tau-t}\dd W_t.
\]
Bounded force gives \(\norm{X_t-x}_{L^p}\le C_p(\sqrt t+t)\) on the lift. Lipschitz continuity and the integrated equation then show that replacing \(M^0\) by the corresponding linear statistic on the lift, before reducing the displacement modulo \(2\pi\), incurs an \(L^p\) error at most
\[
C_pc\int_0^\tau\norm{X_t-x}_{L^p}\dd t\le C_p\sqrt{\lambda\tau}.
\]
The lift-to-representative correction has the same bound: the integer winding vector has every fixed moment bounded by \(C_pe^{-c_p/\tau}\), by the bounded-force Gaussian-tail argument of \cref{lem:wrapping}; indeed \(c e^{-c_p/\tau}\le C_p\sqrt{\lambda\tau}\). The second stochastic integral in \eqref{eq:controlled-score} is also \(O_{L^p}(\sqrt{\lambda\tau})\). Conditional Jensen therefore gives
\begin{equation}
\label{eq:kin-linear-score}
\norm{s_{\lambda,\tau}^{\mathrm{vel}}-k_{\mathrm{kin}}}_{L^p(Q_{\lambda,\tau})}
\le C_p\sqrt{\lambda\tau},
\qquad
\norm{s_{\lambda,\tau}^{\mathrm{vel}}(Y)-M^0}_{L^p}
\le C_p\sqrt{\lambda\tau}.
\end{equation}
Since \(\E M^0=0\), \(\E M^0(M^0)^\top=\lambda a_\tau^2(2DA)^{-1}\Id\), and \(\norm{M^0}_2=O(\sqrt\kappa)\), the second estimate proves \eqref{eq:uniform-Fisher-free}: its covariance error is \(O(\sqrt\kappa\sqrt{\lambda\tau}+\lambda\tau)=O(\lambda)\). The expansion of \(a(u)^2/Q(u)\), together with \cref{prop:short-time-Fisher}, proves \eqref{eq:uniform-Fisher-match}.

For the overdamped endpoint law \(\bar P=\Law_x(\bar X_\tau)\), the adapted representation \eqref{eq:short-time-IBP} and boundedness of \(\nabla b\) show that its score differs from the conditional expectation of \(W_\tau/(\sqrt{2D}\tau)\) by \(O_{L^p(\bar P)}(\sqrt\tau)\). Indeed, the remaining vector stochastic integral has uniformly bounded integrand \((1-s/\tau)\nabla b(\bar X_s)^\top/\sqrt{2D}\). The integrated equation, Lipschitz continuity, and the same wrapping estimate consequently give
\begin{equation}
\label{eq:od-linear-score}
\norm{s_\tau^{\mathrm{pos}}-k_{\mathrm{od}}}_{L^p(\bar P)}\le C_p\sqrt\tau.
\end{equation}
We must transfer this bound to the kinetic reference; closeness in total variation alone would not suffice. Let \(G\) and \(\bar G\) be the frozen kinetic and overdamped endpoint laws at \(z=0\). On the lift their variances satisfy
\[
\bar\sigma^2-\sigma^2
=D\lambda a_\tau(3-e^{-\tau/\lambda})\asymp\lambda,
\qquad \sigma^2\asymp\bar\sigma^2\asymp\tau,
\]
and their means differ by \(-\beta\lambda a_\tau\). Completing the square in the Gaussian density ratio gives
\[
r:=\dd G/\dd\bar G\le
\left(\frac{\bar\sigma^2}{\sigma^2}\right)^{d/2}
\exp\!\left(\frac{|\beta\lambda a_\tau|^2}{2(\bar\sigma^2-\sigma^2)}\right)\le C.
\]
The bound passes to the torus by conditional expectation. Write \(q=\dd Q_{\lambda,\tau}/\dd G\) and \(\bar q=\dd\bar P/\dd\bar G\). The frozen-force comparison bounds every fixed positive moment of \(q\); its overdamped counterpart bounds every fixed moment of \(\bar q^{-1}\) under \(\bar P\). The latter follows from the same bounded-control proof, using \(\norm{\bar X_t-x}_{L^p}\le C_p\sqrt t\). For any fixed \(v>1\), H\"older gives
\begin{align*}
\E_{\bar P}\left(\frac{\dd Q_{\lambda,\tau}}{\dd\bar P}\right)^v
&=\E_G[q^v r^{v-1}\bar q^{1-v}]\\
&\le C_v(\E_Gq^{2v})^{1/2}(\E_G\bar q^{-2(v-1)})^{1/2}\le C_v,
\end{align*}
because \(G\le C\bar G\) and \(\E_{\bar G}\bar q^{-w}=\E_{\bar P}\bar q^{-(w+1)}\). Applying this with \(v=2\) transfers \eqref{eq:od-linear-score}, with moment \(2p\), to \(L^p(Q_{\lambda,\tau})\).

Finally, \(c=\sqrt\lambda\tau^{-1}(1+O(\kappa))\), and \(\norm{\rho_x-\beta\tau}_{L^p(Q_{\lambda,\tau})}\le C_p\sqrt\tau\).
The difference of the statistics is
\[
k_{\mathrm{kin}}-\sqrt\lambda k_{\mathrm{od}}
=\frac{(c-\sqrt\lambda/\tau)(\rho_x-\beta\tau)+c\beta\lambda a_\tau}{2D}.
\]
The first term is \(O_{L^p}(\kappa^{3/2})\), and the second is
\(O(\kappa^{3/2}\sqrt\tau)\). Thus
\[
\norm{k_{\mathrm{kin}}-\sqrt\lambda k_{\mathrm{od}}}_{L^p(Q_{\lambda,\tau})}
\le C_p\kappa^{3/2}.
\]
Together with \eqref{eq:kin-linear-score} and the transferred overdamped bound, this proves \eqref{eq:uniform-score-match}. Combining it with \eqref{eq:controlled-second} proves \eqref{eq:uniform-LR-pos}.
\end{proof}

\subsection{Matching throughout the vanishing-time outer regime}

\begin{theorem}[Uniform Hellinger, entropy, and Maxwell-prior matching]
\label{thm:full-matching}
Let \(b\in C^\infty(\T^d;\R^d)\) and \(K\subset\R^d\) be compact. There are \(\tau_0,\kappa_0>0\) such that, uniformly in \(x\), \(z,z'\in K\), \(0<\tau\le\tau_0\), and \(0<\kappa=\lambda/\tau\le\kappa_0\),
\begin{align}
H^2(P_{\lambda,z}^{x,\tau},P_{\lambda,z'}^{x,\tau})
&=\frac\lambda8\Delta z^\top\cI_\tau^{\mathrm{pos}}(x)\Delta z
+O_K(\kappa^{3/2}+\lambda),\label{eq:full-H}\\
\KL(P_{\lambda,z}^{x,\tau}\Vert P_{\lambda,z'}^{x,\tau})
&=\frac\lambda2\Delta z^\top\cI_\tau^{\mathrm{pos}}(x)\Delta z
+O_K(\kappa^{3/2}+\lambda),\label{eq:full-KL}\\
I(V_0;X_\tau^\lambda\mid X_0=x)
&=\frac{D\lambda}{2}\Tr\cI_\tau^{\mathrm{pos}}(x)
+O(\kappa^{3/2}+\lambda),\label{eq:full-MI}
\end{align}
where \(\Delta z=z-z'\), and the last line uses the Maxwell prior. Thus all three errors are \(o(\lambda/\tau)\), and \eqref{eq:uniform-Fisher-match} gives the same conclusion for Fisher information, uniformly on any nonempty windows \(W_\lambda\) with
\begin{equation}
\label{eq:full-window}
\sup_{\tau\in W_\lambda}\tau\longrightarrow0,
\qquad
\sup_{\tau\in W_\lambda}\lambda/\tau\longrightarrow0.
\end{equation}
The score error in \eqref{eq:uniform-score-match} and the likelihood-ratio remainder in \eqref{eq:uniform-LR-pos}, divided by \(\sqrt{\lambda/\tau}\), also tend to zero uniformly on these windows in every fixed finite \(L^p\), \(p\ge2\).
\end{theorem}
\begin{proof}
Write \(Q=Q_{\lambda,\tau}\), \(s=s_{\lambda,\tau}^{\mathrm{vel}}\), \(\cJ=\E_Qss^\top\), and \(w_z=r_z-1\). The controlled-density lemma gives, uniformly on compact parameter sets and in every fixed finite \(L^p(Q)\),
\[
w_z=z^\top s+O_K(\kappa),\qquad
\norm{w_z}_p=O_K(\sqrt\kappa),\qquad
\E_Qr_z^{-p}=O_K(1).
\]
For Hellinger distance, the global square-root remainder bound used in that lemma gives
\[
H^2(P_z,P_{z'})=\tfrac18\E_Q(w_z-w_{z'})^2+O_K(\kappa^{3/2})
=\tfrac18\Delta z^\top\cJ\Delta z+O_K(\kappa^{3/2}).
\]
For relative entropy, Taylor's theorem gives the global bound
\[
\abs{\log(1+w)-w+w^2/2}
\le C|w|^3\big(1+(1+w)^{-3}\big),\qquad w>-1.
\]
For \(u,v\in K\), the error after integration against \(P_u\)
is controlled by H\"older's inequality:
\[
\E_Q[r_u|w_v|^3(1+r_v^{-3})]
\le \|r_u\|_4\|w_v\|_6^3(1+\|r_v^{-1}\|_{12}^3)
=O_K(\kappa^{3/2}).
\] In \(\E_Q[r_z(\log r_z-\log r_{z'})]\), the linear integrals cancel because \(\E_Qw_z=\E_Qw_{z'}=0\). The quadratic terms are exactly \(\tfrac12\E_Q(w_z-w_{z'})^2\); all remaining cubic terms have the same error bound. Hence
\[
\KL(P_z\Vert P_{z'})=\tfrac12\Delta z^\top\cJ\Delta z+O_K(\kappa^{3/2}).
\]
Equation \eqref{eq:uniform-Fisher-match} proves \eqref{eq:full-H}--\eqref{eq:full-KL}, since \(\kappa^2\le\kappa^{3/2}\) in the stated range.

For the Gaussian prior \(\mu=N(0,D\Id)\), choose \(\kappa_0\) sufficiently small that the exponential factors in \eqref{eq:controlled-first}--\eqref{eq:controlled-second}, with the finitely many moments used below, are integrable against \(\mu\). Then
\[
\int\norm{w_z-z^\top s}_2^2\mu(\dd z)=O(\kappa^2),\qquad
\int\norm{w_z}_3^3\mu(\dd z)=O(\kappa^{3/2}).
\]
The entropy remainder \eqref{eq:g-rem} with \(\eta=1\) gives
\[
\int\KL(P_z\Vert Q)\mu(\dd z)
=\tfrac12\int\E_Q w_z^2\mu(\dd z)+O(\kappa^{3/2})
=\tfrac D2\Tr\cJ+O(\kappa^{3/2}).
\]
The mixture density \(m=\int r_z\mu(\dd z)\) obeys \(\norm{m-1}_2=O(\kappa)\), because the prior is centered and the integrated Taylor remainder is \(O(\kappa)\). Thus \(\KL(mQ\Vert Q)\le\chi^2(mQ\Vert Q)=O(\kappa^2)\). The finite information-radius identity
\[
I(Z;X_\tau)=\int\KL(P_z\Vert Q)\mu(\dd z)-\KL(mQ\Vert Q)
\]
proves \eqref{eq:full-MI}, again using \eqref{eq:uniform-Fisher-match}. This is a direct torus calculation; no unnormalized wrapping error remains to be compared with \(\lambda/\tau\). Finally, the normalized errors are bounded by \(C_K(\sqrt\kappa+\tau)\) for the divergences and information, and by \(C(\kappa+\tau)\) for Fisher information and the score. The likelihood-ratio remainder has the former bound. These all vanish under \eqref{eq:full-window}.
\end{proof}

\section{Scope and further questions}
\label{sec:outlook}

For smooth drift on the torus, at a fixed positive delay the thermally scaled initial-velocity experiment contracts on compact label sets, and its leading quadratic forms are inherited from the overdamped starting-position experiment. The exact identity \(X_0+\lambda V_0=x+\sqrt\lambda z\) explains the displacement; the likelihood-ratio and differentiability estimates establish its statistical consequences. The Maxwell-prior law is one functional of this experiment.

These conclusions concern one endpoint. In the free model, finite samples and delayed paths have the same leading macroscopic coefficient but generally different kinetic profiles (\cref{sec:other-targets}). A path observed from time zero reveals the initial velocity by its right derivative. We give no nonlinear fixed-time Fisher theorem for an entire delayed path.

We measure what the initial velocity adds to a prediction given the starting position. A first-order Markov description poses a different question. Given the current position, how much do earlier readings add to prediction of the next one? We do not bound the cumulative cost of ignoring that history. For noisy readings, the question also requires a joint model of the measurement errors.

For vanishing delays the conditional frozen-force estimate gives absolute Le Cam matching at rate \(O_K(\tau+\lambda/\tau)\). Its pairwise Hellinger and relative-entropy bounds identify the shrinking geometry on \(\lambda\ll\tau\ll\lambda^{1/3}\). The endpoint-preserving construction gives score, derivative-defined Fisher, pairwise divergence and Maxwell-prior information matching throughout \(\tau\downarrow0\), \(\lambda/\tau\to0\), including all powers \(\tau=\lambda^\alpha\), \(0<\alpha<1\).

Absolute equivalence to a contracting experiment alone would leave its relative geometry undetermined. The score representation and higher-moment remainder establish the derivative-defined Fisher law separately from the finite-separation estimates.

On \(\R^d\), identifying the overdamped position score at arbitrary fixed times would require weighted endpoint and score estimates beyond our short-time comparison. Position-dependent friction or noise would change the slow coordinate and the change of measure. Nonlinear delayed paths would require estimates for a richer observation than a single endpoint.

\appendix
\section{Information lemmas for a moving reference}\label{sec:info-lemmas}

This section isolates the information-theoretic statements used to separate quadratic-mean/Hellinger geometry from entropy.

\subsection{Perturbing and wrapping Gaussian comparisons}

\begin{lemma}[A pairwise relative-entropy perturbation bound]
\label[lemma]{lem:pairwise-perturbation}
Let \(P=\ell G\), \(P'=\ell'G'\), and \(r=\dd G/\dd G'\), with strictly positive densities. Suppose
\[
\norm{\ell-1}_{L^4(G)}\le C\eta,\qquad
\chi^2(G'\Vert P')\le C\eta^2,
\]
and
\[
\norm{r-1}_{L^2(G')}+\norm{\log r}_{L^2(G)}\le C\delta,
\qquad \norm r_{L^2(G)}\le C.
\]
Then
\[
\abs{\KL(P\Vert P')-\KL(G\Vert G')}
\le C'(\eta\delta+\eta^2).
\]
\end{lemma}
\begin{proof}
For \(t>0\), put \(u=\tfrac12\log t\). Then
\((t-1)^2/t=4\sinh^2u\ge4u^2=(\log t)^2\).
Applying this to the reverse density \(t=\dd G'/\dd P'=1/\ell'\) gives
\[
\norm{\log\ell'}_{L^2(G')}^2
\le\chi^2(G'\Vert P')\le C\eta^2.
\]
Also \(\KL(P\Vert G)\le\chi^2(P\Vert G)=O(\eta^2)\), and \(\E_{G'}\log\ell'=-\KL(G'\Vert P')=O(\eta^2)\). The identity
\[
\KL(P\Vert P')-\KL(G\Vert G')
=\E_G[(\ell-1)\log r]+\KL(P\Vert G)-\E_P\log\ell'
\]
therefore reduces the problem to the last expectation. Write
\[
\E_P\log\ell'
=\E_{G'}\log\ell'
+\E_{G'}[(r-1)\log\ell']
+\E_{G'}[r(\ell-1)\log\ell'].
\]
The middle term is \(O(\delta\eta)\). For the last one,
\[
\norm{r(\ell-1)}_{L^2(G')}^2
=\E_G[r(\ell-1)^2]
\le\norm r_{L^2(G)}\norm{\ell-1}_{L^4(G)}^2
=O(\eta^2),
\]
so it is \(O(\eta^2)\). Cauchy--Schwarz treats the first term of the preceding identity. These estimates also establish the required logarithmic integrability, so all identities are between finite quantities.
\end{proof}

\begin{lemma}[Wrapped Gaussian Hellinger and relative-entropy losses]
\label[lemma]{lem:wrapped-gaussian-pair}
Let \(G=N(\mu,\sigma^2\Id)\) and \(G'=N(\nu,\sigma^2\Id)\), and let \(G^\circ,G'^\circ\) be their projections to \(\T^d\). Suppose \(\abs\mu_\infty,\abs\nu_\infty\le\pi/4\) and \(c_0\tau\le\sigma^2\le C_0\tau\) for fixed constants \(0<c_0\le C_0\). For sufficiently small positive \(\tau\),
\begin{align*}
0&\le H^2(G,G')-H^2(G^\circ,G'^\circ)\le Ce^{-c/\tau},\\
0&\le\KL(G\Vert G')-\KL(G^\circ\Vert G'^\circ)\le Ce^{-c/\tau}.
\end{align*}
The constants depend only on \(c_0,C_0,d\). A common translation of the means and of the fundamental cell leaves the statement unchanged.
\end{lemma}
\begin{proof}
Data processing gives both lower bounds. Let \(Y\in[-\pi,\pi)^d\) represent the projection of \(X\), and write \(X=Y+2\pi N\). The probability that the principal representative fails to recover \(X\), under either Gaussian, is at most \(Ce^{-c/\tau}\). Its recovered law is therefore within that total-variation distance of the original Gaussian. Since \(H^2\le\norm{\cdot}_{\mathrm{TV}}\), the triangle inequality for \(H\) gives the upper bound for the squared Hellinger loss after decreasing \(c\).

For relative entropy, let \(q_\nu\) be the Euclidean Lebesgue density of \(G'\). In this proof \(q_\nu^\circ(y)=\sum_{n\in\mathbb Z^d}q_\nu(y+2\pi n)\) denotes the Lebesgue density of the principal representative on \([-\pi,\pi)^d\); the torus density with respect to normalized Haar measure is \((2\pi)^d q_\nu^\circ(y)\). Under \(G'\), the conditional mass at \(N=n\) given \(Y=y\) equals \(q_\nu(y+2\pi n)/q_\nu^\circ(y)\). The relative-entropy loss is the \(G\)-average of the conditional relative entropy of \(N\) given \(Y\). Bounding the log conditional mass under \(G\) by zero gives
\[
\KL(G\Vert G')-\KL(G^\circ\Vert G'^\circ)
\le\E_G\log\frac{q_\nu^\circ(Y)}{q_\nu(X)}.
\]
On \(\{\abs X_\infty\le\pi/2\}\), one has \(Y=X\). For every nonzero integer vector \(n\),
\[
\abs{X+2\pi n-\nu}^2-\abs{X-\nu}^2
\ge\pi^2\abs n^2,
\]
because \(\abs{X-\nu}_\infty\le3\pi/4\) and \(\sum_j|n_j|\le\sum_j n_j^2\). The logarithm is consequently bounded by \(Ce^{-c/\tau}\) there. Everywhere, the Gaussian lattice sum gives \(q_\nu^\circ(Y)\le C\sigma^{-d}\), and hence
\[
0\le\log\frac{q_\nu^\circ(Y)}{q_\nu(X)}
\le C+\frac{\abs{X-\nu}^2}{2\sigma^2}.
\]
The complement of the central event has a Gaussian tail uniformly separated from \(\mu\). Its contribution, including the displayed quadratic weight, is at most \(Ce^{-c/\tau}\). This also justifies the conditional-entropy calculation and proves the claim.
\end{proof}

\subsection{A prior-free Hellinger tangent lemma}

\begin{theorem}[Compact-uniform root-likelihood geometry]
\label{thm:abstract-hellinger}
Let \(Q_\eps\) be probability measures on a common measurable space \((\mathsf Y,\mathcal Y)\).  For \(z\in\R^r\), suppose \(P_{\eps,z}\ll Q_\eps\) with
\[
r_{\eps,z}
:=
\frac{\dd P_{\eps,z}}{\dd Q_\eps}
=
1+\sqrt{\eps}\,(Az)^\top S_\eps+\rho_{\eps,z},
\]
where \(A\in\R^{p\times r}\), \(S_\eps:\mathsf Y\to\R^p\), and
\[
\E_{Q_\eps}S_\eps=0,
\qquad
\E_{Q_\eps}[S_\eps S_\eps^\top]\longrightarrow\cI.
\]
Assume that for some \(0<\eta\le1\),
\[
\sup_\eps\E_{Q_\eps}\norm{S_\eps}^{2+\eta}<\infty.
\]
For every compact \(K\subset\R^r\), assume
\begin{align}
\sup_{z\in K}\norm{\rho_{\eps,z}}_{L^2(Q_\eps)}
&=o(\sqrt{\eps}),
\label{eq:E1}\\
\sup_{z\in K}
\norm{\rho_{\eps,z}}_{L^{2+\eta}(Q_\eps)}^{2+\eta}
&=o(\eps).
\label{eq:E2}
\end{align}
Then, uniformly for \(z,z'\in K\),
\begin{equation}
\label{eq:root-exp}
\sqrt{r_{\eps,z}}
=
1+\frac{\sqrt{\eps}}2(Az)^\top S_\eps
+
o_{L^2(Q_\eps)}(\sqrt{\eps}),
\end{equation}
and
\begin{equation}
\label{eq:abstract-H}
H^2(P_{\eps,z},P_{\eps,z'})
=
\frac{\eps}{8}
(z-z')^\top A^\top\cI A(z-z')
+
o_K(\eps).
\end{equation}
Moreover,
\[
\sup_{z\in K}\norm{P_{\eps,z}-Q_\eps}_{\mathrm{TV}}
=
O_K(\sqrt{\eps}),
\]
so the restricted experiment \(\{P_{\eps,z}:z\in K\}\) converges in Le Cam distance to the parameter-independent experiment \(\{Q_\eps:z\in K\}\).
\end{theorem}

\begin{proof}
Set
\[
\delta_{\eps,z}
:=
\sqrt{\eps}(Az)^\top S_\eps+\rho_{\eps,z}.
\]
For \(t\ge-1\) and \(0<\eta\le1\), there exists \(C_\eta<\infty\) such that
\begin{equation}
\label{eq:sqrt-rem}
\abs{\sqrt{1+t}-1-\frac t2}^2
\le
C_\eta\abs{t}^{2+\eta}.
\end{equation}
Indeed, for \(\abs t\le1/2\), Taylor's theorem gives a bound by \(C t^4\), and \(t^4\le\abs t^{2+\eta}\).  On the complementary set \(\{t\ge-1,\abs t>1/2\}\), the left-hand side is bounded by \(C(1+t^2)\), which is bounded by \(C_\eta\abs t^{2+\eta}\).

Uniformly for \(z\in K\),
\[
\norm{\sqrt{\eps}(Az)^\top S_\eps}_{2+\eta}^{2+\eta}
=
O_K(\eps^{1+\eta/2})
=
o(\eps).
\]
Together with \eqref{eq:E2} and the elementary inequality \(\abs{a+b}^{2+\eta}\le C_\eta(\abs a^{2+\eta}+\abs b^{2+\eta})\), this gives
\[
\sup_{z\in K}
\norm{\delta_{\eps,z}}_{2+\eta}^{2+\eta}
=
o(\eps).
\]
Applying \eqref{eq:sqrt-rem} pointwise and integrating,
\[
\sqrt{r_{\eps,z}}
=
1+\frac12\delta_{\eps,z}
+
o_{L^2}(\sqrt{\eps})
\]
uniformly on \(K\).  Equation \eqref{eq:E1} then yields \eqref{eq:root-exp}.

Subtracting the root expansions for \(z\) and \(z'\),
\[
\sqrt{r_{\eps,z}}-\sqrt{r_{\eps,z'}}
=
\frac{\sqrt{\eps}}2[A(z-z')]^\top S_\eps
+
o_{L^2}(\sqrt{\eps})
\]
uniformly for \(z,z'\in K\).  Therefore
\begin{align*}
H^2(P_{\eps,z},P_{\eps,z'})
&=
\frac12
\norm{\sqrt{r_{\eps,z}}-\sqrt{r_{\eps,z'}}}_{L^2(Q_\eps)}^2\\
&=
\frac{\eps}{8}
(z-z')^\top
A^\top
\E_{Q_\eps}[S_\eps S_\eps^\top]
A
(z-z')
+
o_K(\eps),
\end{align*}
which proves \eqref{eq:abstract-H}.

Finally,
\[
\norm{P_{\eps,z}-Q_\eps}_{\mathrm{TV}}
=
\frac12\norm{\delta_{\eps,z}}_{L^1(Q_\eps)}
\le
\frac12\norm{\delta_{\eps,z}}_{L^2(Q_\eps)}
=
O_K(\sqrt{\eps}).
\]
The Le Cam conclusion follows from \eqref{eq:lecam-id}.
\end{proof}

\subsection{An entropy-compatible Maxwell-prior lemma}

\begin{theorem}[Moving-reference mutual-information expansion]
\label{thm:abstract-MI}
Let \(Z\sim N(0,C)\) in \(\R^r\), where \(C\succeq0\).  For each \(\eps>0\), assume that \(z\mapsto P_{\eps,z}\) is a Markov probability kernel, and choose the displayed density and remainder versions jointly measurable in \((z,y)\). For every \(\eps>0\), let \(Q_\eps\) be a probability measure and let
\[
P_{\eps,z}\ll Q_\eps,
\qquad
\frac{\dd P_{\eps,z}}{\dd Q_\eps}
=
1+\delta_{\eps,z}.
\]
Let \(S_\eps:\mathsf Y\to\R^p\) satisfy
\[
\E_{Q_\eps}S_\eps=0,
\qquad
\cI_\eps
:=
\E_{Q_\eps}[S_\eps S_\eps^\top]
\longrightarrow\cI,
\]
and, for some \(0<\eta\le1\),
\[
\sup_\eps\E_{Q_\eps}\norm{S_\eps}^{2+\eta}<\infty.
\]
Fix \(A\in\R^{p\times r}\) and set
\[
\rho_{\eps,z}
:=
\delta_{\eps,z}
-
\sqrt{\eps}(Az)^\top S_\eps.
\]
Assume
\begin{align}
\E_Z
\norm{\rho_{\eps,Z}}_{L^2(Q_\eps)}^2
&=
o(\eps),
\label{eq:A1}\\
\E_Z
\norm{\rho_{\eps,Z}}_{L^{2+\eta}(Q_\eps)}^{2+\eta}
&=
o(\eps).
\label{eq:A2}
\end{align}
If \(Y_\eps\mid Z=z\sim P_{\eps,z}\), then
\begin{equation}
\label{eq:abstract-MI-result}
I(Z;Y_\eps)
=
\frac{\eps}{2}
\Tr(ACA^\top\cI)
+
o(\eps).
\end{equation}
The reference law \(Q_\eps\) may depend arbitrarily on \(\eps\).
\end{theorem}

\begin{proof}
For \(t\ge-1\), let
\[
g(t):=(1+t)\log(1+t)-t.
\]
At \(t=-1\), use \(0\log0=0\). For every \(0<\eta\le1\), there is \(K_\eta<\infty\) such that
\begin{equation}
\label{eq:g-rem}
g(t)=\frac{t^2}{2}+R_\eta(t),
\qquad
\abs{R_\eta(t)}
\le
K_\eta\abs t^{2+\eta}.
\end{equation}
The proof is the same three-region argument as for \eqref{eq:sqrt-rem}: Taylor expansion near zero, continuity on a compact subset of \([-1,\infty)\setminus\{0\}\), with the continuous extension \(0\log0=0\), and the fact that \(t\log t=o(t^{2+\eta})\) as \(t\to\infty\).

For all sufficiently small positive \(\eps\), assumptions \eqref{eq:A1}--\eqref{eq:A2} give finite section moments for Gaussian-almost every \(z\). For these labels, \(1+\delta_{\eps,z}\) is a probability density relative to \(Q_\eps\), \(\E_{Q_\eps}\delta_{\eps,z}=0\), and the entropy remainder bound gives
\begin{equation}
\label{eq:kl-Q-expand}
\KL(P_{\eps,z}\Vert Q_\eps)
=
\frac12\norm{\delta_{\eps,z}}_2^2
+
O\!\left(
\norm{\delta_{\eps,z}}_{2+\eta}^{2+\eta}
\right).
\end{equation}
Since \(Z\) is Gaussian and \(S_\eps\) has a uniformly bounded \((2+\eta)\)-moment,
\[
\E_Z
\norm{\sqrt{\eps}(AZ)^\top S_\eps}_{2+\eta}^{2+\eta}
=
O(\eps^{1+\eta/2})
=
o(\eps).
\]
Together with \eqref{eq:A2},
\begin{equation}
\label{eq:delta-high}
\E_Z\norm{\delta_{\eps,Z}}_{2+\eta}^{2+\eta}
=
o(\eps).
\end{equation}
Also, by \eqref{eq:A1} and Cauchy--Schwarz,
\begin{align}
\E_Z\norm{\delta_{\eps,Z}}_2^2
&=
\eps\,
\E_Z
\left[
Z^\top A^\top\cI_\eps AZ
\right]
+
o(\eps)\notag\\
&=
\eps\,
\Tr(ACA^\top\cI_\eps)
+
o(\eps).
\label{eq:delta-L2}
\end{align}
Averaging \eqref{eq:kl-Q-expand} and using
\eqref{eq:delta-high}--\eqref{eq:delta-L2},
\begin{equation}
\label{eq:avg-kl-Q}
\E_Z\KL(P_{\eps,Z}\Vert Q_\eps)
=
\frac{\eps}{2}
\Tr(ACA^\top\cI_\eps)
+
o(\eps).
\end{equation}

Let
\[
\mu=\Law(Z),\qquad
\bar P_\eps:=\int P_{\eps,z}\,\mu(\dd z),
\qquad
\frac{\dd\bar P_\eps}{\dd Q_\eps}
=
1+\bar\delta_\eps,
\qquad
\bar\delta_\eps:=\E_Z\delta_{\eps,Z}.
\]
Since \(\E Z=0\),
\[
\bar\delta_\eps=\E_Z\rho_{\eps,Z}.
\]
Jensen's inequality gives
\[
\norm{\bar\delta_\eps}_2^2
\le
\E_Z\norm{\rho_{\eps,Z}}_2^2
=
o(\eps)
\]
for all sufficiently small \(\eps\), with the exchange of integrals justified by \eqref{eq:A1}. Since \(1+\bar\delta_\eps\) is the mixture density, the relative-entropy bound
\[
0\le\KL(\bar P_\eps\Vert Q_\eps)
\le\chi^2(\bar P_\eps\Vert Q_\eps)
=\norm{\bar\delta_\eps}_2^2
\]
already proves
\begin{equation}
\label{eq:mix-kl}
\KL(\bar P_\eps\Vert Q_\eps)=o(\eps).
\end{equation}

Finally, \eqref{eq:avg-kl-Q} shows that \(\KL(\Law(Z,Y_\eps)\Vert\mu\otimes Q_\eps)\) is finite. Evaluating this divergence by conditioning on the input and then by factoring through the output marginal gives the information-radius identity
\begin{equation}
\label{eq:info-radius}
I(Z;Y_\eps)
=
\E_Z\KL(P_{\eps,Z}\Vert Q_\eps)
-
\KL(\bar P_\eps\Vert Q_\eps).
\end{equation}
Combining \eqref{eq:avg-kl-Q}, \eqref{eq:mix-kl}, and \(\cI_\eps\to\cI\) proves \eqref{eq:abstract-MI-result}.
\end{proof}

\paragraph{A higher-moment bound for the mixture.}
The estimate
\[
\norm{\bar\delta_\eps}_{2+\eta}^{2+\eta}
\le\E_Z\norm{\rho_{\eps,Z}}_{2+\eta}^{2+\eta}
=o(\eps)
\]
holds for sufficiently small \(\eps>0\). Indeed, the centered prior gives
\(\bar\delta_\eps(y)=\int\rho_{\eps,z}(y)\,\mu(\dd z)\) for \(Q_\eps\)-almost every \(y\), where \(\mu=\Law(Z)\). Apply Jensen to \(\abs{\cdot}^{2+\eta}\) at each such \(y\), integrate against \(Q_\eps\), and use Tonelli and \eqref{eq:A2}. The preceding \(L^2\) hypothesis ensures integrable sections. Together with \eqref{eq:g-rem} and the centered \(L^2\) estimate above, it gives another proof of \eqref{eq:mix-kl}.

\begin{remark}
\label[remark]{rem:KL-hierarchy}
\Cref{thm:abstract-hellinger} is a finite-separation root-likelihood statement. Differentiability in quadratic mean of a parameterized family requires its own parameter derivative. Pairwise KL asymptotics require stronger control.  In particular, a finite-separation Hellinger expansion should not be differentiated backward to infer a finite-\(\eps\) Fisher matrix without a derivative-level statement for the underlying family.
\end{remark}

\section{Other observation targets}\label{sec:other-targets}

\paragraph{Random initial position and conditional information.}
In this appendix \(X_0\) is a genuinely random initial position, with an arbitrary probability law \(\mu\); no moment assumption on \(\mu\) is imposed. Initial positions and velocities are measurable at time zero in a filtration relative to which the driving process is standard Brownian motion: its future increments are independent of the entire past filtration. In particular the Brownian future is independent of the joint initial data, not merely independent of the velocity marginal. Anticipating choices of \(X_0\) depending on future Brownian increments are outside this initialization convention. This is the standard adapted weak-solution convention, made explicit here; we do not deduce it from marginal velocity/noise independence alone.

A prescribed initial velocity prior means a conditional probability kernel \(\pi_x=\Law(V_0\mid X_0=x)\). Whenever a Maxwell prior is invoked, it means
\[
\pi_x=N(0,(D/\lambda)\Id)\qquad\text{for \(\mu\)-almost every \(x\)}.
\]
It does not mean only that the unconditional marginal of \(V_0\) is Gaussian. For example, in Euclidean free motion take \(X_0=V_0\) with \(V_0\) Maxwell distributed and independent of the driving Brownian motion. The marginal velocity law is then exactly Maxwell, yet \(I(V_0;Y\mid X_0)=0\) for every observation \(Y\): the recorded velocity is conditionally a point mass. Maxwell initialization is required only in statements that invoke it. In particular, the delayed-path reduction in \cref{prop:path-reduction} permits arbitrary prescribed conditional velocity priors and assumes the stated Markov solution exists; it does not require Gaussian initial data or assert general weak uniqueness.

All observations below take values in their standard Borel state or continuous-path spaces. Conditional mutual information has its ordinary disintegration meaning: if \(J_x\) is a regular conditional law of \((V_0,Y)\) given \(X_0=x\), then
\[
I(V_0;Y\mid X_0)
=\int \KL\!\left(J_x\,\middle\Vert\,(J_x)_{V_0}\otimes(J_x)_Y\right)\,\mu(\dd x).
\]
This quantity is independent of the version of \(J_x\) and is allowed to equal \(+\infty\). It is not a convention replacing random \(X_0\) by a single deterministic starting point. The free-model formulas below identify these conditional laws with the fixed-start laws and then average their information; translation covariance makes the resulting information profiles independent of \(x\). The Markov reduction is understood as an equality of extended nonnegative conditional informations, without subtracting infinities.

\subsection{Finite sampled futures}

Throughout this subsection the motion is free on \(\R^d\). Let
\[
0<\tau_1<\cdots<\tau_n,
\qquad
Y^\mathrm{fin}
:=
(X_{\tau_1}-X_0,\ldots,X_{\tau_n}-X_0).
\]

\begin{proposition}[Earliest macroscopic sample controls the leading term]
\label[proposition]{prop:finite-sample-outer}
For free motion in \(d\) dimensions, under the Maxwell prior \(V_0\mid X_0\sim N(0,(D/\lambda)\Id)\), independent of the driving Brownian motion,
\begin{equation}
\label{eq:finite-sample-outer}
I(V_0;Y^\mathrm{fin}\mid X_0)
=
\frac{d\lambda}{4\tau_1}
+
O(\lambda^2)
\qquad
(\lambda\downarrow0).
\end{equation}
\end{proposition}

\begin{proof}
It suffices to work in one coordinate and multiply the answer by \(d\). Write
\[
b_{\lambda,i}
:=
\lambda(1-e^{-\tau_i/\lambda}).
\]
Conditional on \(V_0\), the noise covariance is
\[
(C_\lambda)_{ij}
=
2D
\int_0^{\min(\tau_i,\tau_j)}
\left(1-e^{-(\tau_i-s)/\lambda}\right)
\left(1-e^{-(\tau_j-s)/\lambda}\right)\dd s.
\]
Since the times are fixed and strictly positive,
\[
b_\lambda
=
\lambda\bm 1+O(\lambda e^{-\tau_1/\lambda}),
\]
and
\[
C_\lambda
=
2D(M+O(\lambda)),
\qquad
M_{ij}:=\min(\tau_i,\tau_j),
\]
where the matrix error is entrywise, hence also in operator norm in fixed dimension. Indeed, each error integral is bounded by the sum of two exponential integrals, each at most \(\lambda\). With \(\tau_0=0\),
\[
v^\top Mv=\sum_{k=1}^n(\tau_k-\tau_{k-1})
                  \left(\sum_{i=k}^n v_i\right)^2.
\]
Thus \(M\) is positive definite, so \(C_\lambda^{-1}=(2D)^{-1}M^{-1}+O(\lambda)\) by continuity of inversion and the resolvent identity. The first column of \(M\) is \(\tau_1\bm 1\), so
\[
M\frac{e_1}{\tau_1}
=
\bm 1,
\qquad
\bm 1^\top M^{-1}\bm 1
=
\frac1{\tau_1}.
\]
Because \(\Var(V_0)=D/\lambda\), the scalar Gaussian-channel formula gives
\[
I(V_0;Y^\mathrm{fin}\mid X_0)
=
\frac12
\log
\left[
1+
\frac{D}{\lambda}
b_\lambda^\top C_\lambda^{-1}b_\lambda
\right].
\]
Now
\[
\frac{D}{\lambda}
b_\lambda^\top C_\lambda^{-1}b_\lambda
=
\frac{\lambda}{2\tau_1}
+
O(\lambda^2),
\]
and \(\frac12\log(1+r)=r/2+O(r^2)\), proving the one-dimensional result. Independence across coordinates multiplies mutual information by \(d\).
\end{proof}

For kinetic-scale sampling, fix
\[
1=a_1<a_2<\cdots<a_n,
\qquad
\tau_i=a_i c\lambda.
\]
Define
\[
\alpha_i(c):=1-e^{-a_i c},
\]
and
\begin{equation}
\label{eq:K-inner}
K_{ij}(c)
:=
2\int_0^{\min(a_ic,a_jc)}
\left(1-e^{-(a_ic-r)}\right)
\left(1-e^{-(a_jc-r)}\right)\dd r.
\end{equation}

\begin{proposition}[Finite-sample inner profile]
\label[proposition]{prop:finite-inner}
In one dimension, under the Maxwell prior,
\begin{equation}
\label{eq:G-profile}
I\!\left(
V_0;
X_{a_1c\lambda},\ldots,X_{a_nc\lambda}
\mid X_0
\right)
=
G_{\bm a}(c)
:=
\frac12
\log\left(
1+\alpha(c)^\top K(c)^{-1}\alpha(c)
\right),
\end{equation}
exactly for every \(\lambda>0\).  In \(d\) isotropic dimensions the answer is \(dG_{\bm a}(c)\).
\end{proposition}

\begin{proof}
Conditionally on \(X_0\), subtract the known \(X_0\) from each observation and scale by \(1/\sqrt{\lambda}\); this invertible conditional translation preserves information. Write \(Z=\sqrt{\lambda}V_0\). Given \((X_0,Z)\), the resulting mean vector is \(\alpha(c)Z\) and the noise covariance is \(DK(c)\). Apply the rank-one Gaussian-channel formula. Distinct positive sample times make \(K(c)\) positive definite: the deterministic Brownian kernels are linearly independent, as is seen successively on the intervals between the last two sampling times, and then the preceding times.

As \(c\to\infty\), \(K(c)=2cM_{\bm a}+O(1)\), where \((M_{\bm a})_{ij}=\min(a_i,a_j)\), and \(\alpha(c)=\bm1+O(e^{-c})\). Since \(a_1=1\), the first column of \(M_{\bm a}\) is \(\bm1\), so \(\bm1^\top M_{\bm a}^{-1}\bm1=1\). Consequently \(G_{\bm a}(c)=1/(4c)+O(c^{-2})\), which justifies the common outer coefficient used below.
\end{proof}

\subsection{Exact delayed position path}

Fix \(0<\tau<T\).  For every \(\lambda>0\), the underdamped position path is continuously differentiable with derivative \(V_t\). The following reduction also holds on the torus, with derivatives understood in its canonical tangent coordinates.

\begin{proposition}[Exact delayed-path reduction]
\label[proposition]{prop:path-reduction}
For any Langevin dynamics of the form \eqref{eq:langevin} for which the Markov solution exists with a prescribed initial velocity law independent of future Brownian increments,
\begin{equation}
\label{eq:path-reduction}
I(V_0;X_{[\tau,T]}\mid X_0)
=
I(V_0;X_\tau,V_\tau\mid X_0).
\end{equation}
\end{proposition}

\begin{proof}
The restriction \(X_{[\tau,T]}\) determines \(X_\tau\) and, because the path is \(C^1\), also the right derivative
\[
V_\tau
=
\lim_{h\downarrow0}\frac{X_{\tau+h}-X_\tau}{h}.
\]
The derivative is a measurable limit of difference quotients along a fixed sequence \(h_n\downarrow0\); on the null set where the limit fails, define it arbitrarily. On the torus, use the Borel representative in \([-\pi,\pi)^d\) of each increment. By continuity it agrees eventually with the increment in a local lift. Thus \((X_\tau,V_\tau)\) is measurable with respect to \(X_{[\tau,T]}\). Conversely, conditional on \(X_0\), the phase-space Markov property gives the Markov chain
\[
V_0
\longrightarrow
(X_\tau,V_\tau)
\longrightarrow
X_{[\tau,T]}.
\]
Data processing in the two directions yields equality.
\end{proof}

The following Gaussian formulas concern the free model on \(\R^d\). Set \(u=\tau/\lambda\) and \(a(u)=1-e^{-u}\).  In rescaled variables
\[
Y_u:=\frac{X_\tau-X_0}{\sqrt{\lambda}},
\qquad
U_u:=\sqrt{\lambda}V_\tau,
\qquad
Z:=\sqrt{\lambda}V_0,
\]
the conditional Gaussian channel has signal vector
\[
h(u)=
\begin{pmatrix}
a(u)\\ e^{-u}
\end{pmatrix}
\]
and conditional noise covariance, in each coordinate,
\[
D
\begin{pmatrix}
Q(u) & a(u)^2\\
a(u)^2 & 1-e^{-2u}
\end{pmatrix}.
\]

\begin{proposition}[Free exact-path information profile]
\label[proposition]{prop:path-profile}
Under the Maxwell prior,
\begin{equation}
\label{eq:H-profile}
I(V_0;X_{[\tau,T]}\mid X_0)
=
dH(u),
\qquad
H(u):=\frac12\log(1+R(u)),
\end{equation}
where
\begin{equation}
\label{eq:R-def}
R(u)
=
\frac{
2u+e^{2u}-4e^u+3
}{
2(e^u-1)(ue^u+u-2e^u+2)
}.
\end{equation}
Moreover
\[
R(u)\sim\frac1{2u},
\qquad
H(u)\sim\frac1{4u},
\qquad
u\to\infty.
\]
Thus, at fixed \(\tau>0\) and in positive dimension \(d>0\),
\[
I(V_0;X_{[\tau,T]}\mid X_0)
\sim
\frac{d\lambda}{4\tau}.
\]
In dimension \(d=0\), the information is identically zero; the exact profile formula above remains valid.
\end{proposition}

\begin{proof}
In one coordinate the rank-one Gaussian-channel formula gives
\[
I(Z;Y_u,U_u)
=
\frac12\log\left(1+h(u)^\top\Sigma_0(u)^{-1}h(u)\right),
\]
where
\[
\Sigma_0(u)
=
\begin{pmatrix}
Q(u) & a(u)^2\\
a(u)^2 & 1-e^{-2u}
\end{pmatrix}.
\]
The off-diagonal entry is \(2\int_0^u(1-e^{-s})e^{-s}\dd s=a(u)^2\). The kernels \(1-e^{-s}\) and \(e^{-s}\) are linearly independent on \([0,u]\), so their scaled Gram matrix \(\Sigma_0\) is positive definite. With \(\alpha=e^{-u}\), its determinant and the numerator of the inverse quadratic form are
\begin{align*}
\det\Sigma_0&=2(1-\alpha)\bigl[u(1+\alpha)-2(1-\alpha)\bigr],\\
h^\top\operatorname{adj}(\Sigma_0)h&=1-4\alpha+(3+2u)\alpha^2.
\end{align*}
Their ratio gives \(R(u)\) in \eqref{eq:R-def} after multiplying both by \(e^{2u}\).  The large-\(u\) asymptotic follows by dividing numerator and denominator in \eqref{eq:R-def} by \(e^{2u}\). Independence of coordinates multiplies the information by \(d\).
\end{proof}

\subsection{Target-indexed predictive boundary layers}

The phrase ``predictive boundary layer'' is only meaningful after the future target is specified.

\begin{definition}[Target-indexed residual predictive information]
Let \(Y_\tau^\lambda\) be a family of future observables. Under a specified conditional velocity prior \(\pi_x\), define
\[
\mathcal R_\lambda^Y(\tau)
:=
I(V_0;Y_\tau^\lambda\mid X_0),
\]
and for \(\eps>0\),
\[
\tau_{\eps}^{Y}(\lambda)
:=
\inf\{\tau>0:\mathcal R_\lambda^Y(\tau)\le\eps\}.
\]
The residual and the infimum take values in \([0,+\infty]\), with the infimum of an empty crossing set equal to \(+\infty\). No finiteness or monotonicity is imposed on a general observation family.

\emph{Mass-scale boundary layer.} We say that the family
has a predictive boundary layer on the mass scale if there is a finite
real-valued profile \(r_Y:(0,\infty)\to(0,\infty)\) such that, for every
fixed \(c>0\), \(\mathcal R_\lambda^Y(c\lambda)\to r_Y(c)\) as
\(\lambda\downarrow0\), while for every fixed \(\tau>0\),
\(\mathcal R_\lambda^Y(\tau)\to0\). This specifies fixed positive multiples
of the mass scale, not every path satisfying only \(\tau=O(\lambda)\),
and imposes no monotonicity on general targets. In positive dimension, the
three free observation families treated above satisfy this definition: the
endpoint, the specified finite samples, and the delayed path on
\([\tau,\tau+H]\) with \(H>0\) fixed. In dimension zero the information is
zero, so the strictly positive inner-profile condition fails.
\end{definition}

For \(d>0\) and the free one-point target \(Y_\tau=X_\tau\), \cref{prop:F} gives
\[
\tau_\eps^{(1)}(\lambda)
=
\lambda\,F_d^{-1}(\eps),
\qquad
F_d:=dF,
\]
whenever \(0<\eps<\infty\).  Without monotonicity of \(\mathcal R_\lambda^Y\), the infimum is only a first threshold crossing; it need not describe all later delays. The free one-point function is strictly decreasing, so that ambiguity does not arise in the displayed formula. The finite-sample and exact-path targets have in general different inner profiles, respectively \(dG_{\bm a}\) and \(dH\), even though all three share the same large-inner-time outer coefficient \(d/(4u)\).

This target dependence is why one should not speak of a unique boundary-layer profile without specifying the observation family.

Reale and ChatGPT Astra \cite[Theorem~2.2 and pp.~7--8]{Reale2026} compare a split numerical step with the exact future. They recover the delayed phase from exact positions accumulating from the right and prove that even the infinite grid \(u,2u,\ldots\) carries strictly less information than that phase for known starting position. The free-particle computation agrees with \cref{prop:path-profile}. At \(\lambda=1\), \(D=1/2\), known starting position and \(t=u\), put \(\alpha=e^{-u}\) and \(c=(1-\alpha)/(1+\alpha)\). Their independent innovations give Fisher information \(I_{\rm phase}=\alpha^2/[(1-\alpha^2)/2]+c^2/(u-2c)\) for one velocity coordinate. Multiplying by the Maxwell variance \(1/2\) gives \(R(u)=I_{\rm phase}/2\) in \eqref{eq:R-def}.

\paragraph{What does the delayed path add to one exact position?}
The grid comparison already implies strict gain over one position in the free Gaussian model. We quantify it under the conditional Maxwell prior. In one coordinate \(H(u)>F(u)\) for \(u>0\), and
\[
  \lim_{u\to\infty}u^2\bigl(H(u)-F(u)\bigr)=\frac18 .
\]
Indeed, set \(S(u)=a(u)^2/Q(u)\) and \(g(u)=u(1+\alpha)-2(1-\alpha)\). Subtraction in \eqref{eq:R-def} gives
\[
 R(u)-S(u)=\frac{(1-\alpha^2-2u\alpha)^2}{2(1-\alpha)g(u)Q(u)}.
\]
The numerator is positive since \(1-\alpha^2-2u\alpha=2\alpha(\sinh u-u)>0\). Also \(g(0)=0\) and \(g'(u)=1-(1+u)e^{-u}>0\) for \(u>0\). As \(u\to\infty\), the numerator tends to one, \(g(u)/u\to1\) and \(Q(u)/u\to2\). Hence \(u^2(R(u)-S(u))\to1/4\). Since \(S(u)\to0\), applying \(\log(1+x)\sim x\) to \(x=(R(u)-S(u))/(1+S(u))\) proves the limit. At fixed \(\tau>0\) the extra information in \(d>0\) coordinates is thus asymptotic to \(d\lambda^2/(8\tau^2)\), even though both targets have leading term \(d\lambda/(4\tau)\).


\begin{thebibliography}{99}

\bibitem{BallyCaramellino2014}
V.~Bally and L.~Caramellino,
\newblock On the distances between probability density functions,
\newblock \emph{Electronic Journal of Probability} \textbf{19} (2014), Article 110,
1--33.
\newblock DOI: \href{https://doi.org/10.1214/EJP.v19-3175}{10.1214/EJP.v19-3175}.

\bibitem{BirrellWehr2020}
J.~Birrell and J.~Wehr,
\newblock Langevin equations in the small-mass limit: Higher-order approximations,
\newblock \emph{Annales Henri Poincar\'e} \textbf{21} (2020), no.~6, 1765--1811.
\newblock DOI:
\href{https://doi.org/10.1007/s00023-020-00910-8}{10.1007/s00023-020-00910-8}.

\bibitem{Blassel2026}
No\'e Blassel,
\newblock Overdamped limits for Langevin dynamics with position-dependent
coefficients via \(L^2\)-hypocoercivity,
\newblock \emph{Stochastic Processes and their Applications} \textbf{199} (2026),
104995.
\newblock DOI:
\href{https://doi.org/10.1016/j.spa.2026.104995}{10.1016/j.spa.2026.104995}.

\bibitem{Kramers1940}
H.~A. Kramers,
\newblock Brownian motion in a field of force and the diffusion model of chemical reactions,
\newblock \emph{Physica} \textbf{7} (1940), 284--304.
\newblock DOI: \href{https://doi.org/10.1016/S0031-8914(40)90098-2}{10.1016/S0031-8914(40)90098-2}.

\bibitem{Kostal2010}
L.~Kostal,
\newblock Information capacity in the weak-signal approximation,
\newblock \emph{Physical Review E} \textbf{82} (2010), 026115.
\newblock DOI:
\href{https://doi.org/10.1103/PhysRevE.82.026115}{10.1103/PhysRevE.82.026115}.

\bibitem{Nguyen2026}
Nguyen Van Tan,
\newblock Smoluchowski--Kramers approximation for the derivative of solutions,
\newblock \emph{Acta Mathematica Vietnamica} \textbf{51} (2026), 201--218.
\newblock DOI:
\href{https://doi.org/10.1007/s40306-026-00628-5}{10.1007/s40306-026-00628-5}.

\bibitem{SonLeDuong}
T.~C. Son, D.~Q. Le and M.~H. Duong,
\newblock Rate of convergence in the Smoluchowski--Kramers approximation for mean-field stochastic differential equations,
\newblock \emph{Potential Analysis} \textbf{60} (2024), 1031--1065.
\newblock DOI: \href{https://doi.org/10.1007/s11118-023-10078-5}{10.1007/s11118-023-10078-5}.

\bibitem{Nualart2006}
D.~Nualart,
\newblock \emph{The Malliavin Calculus and Related Topics},
\newblock second ed., Springer, Berlin, 2006.
\newblock DOI: \href{https://doi.org/10.1007/3-540-28329-3}{10.1007/3-540-28329-3}.

\bibitem{Reale2026}
M.~J. Reale and ChatGPT Astra,
\newblock A statistical phase transition in split Langevin molecular dynamics,
\newblock \emph{Hexagon}, \href{https://hexagonmath.org/2612.06161v2}{2612.06161v2}, 22 December 2026.

\bibitem{Titulaer1978}
U.~M. Titulaer,
\newblock A systematic solution procedure for the Fokker--Planck equation of a Brownian particle in the high-friction case,
\newblock \emph{Physica A} \textbf{91} (1978), 321--344.
\newblock DOI: \href{https://doi.org/10.1016/0378-4371(78)90182-6}{10.1016/0378-4371(78)90182-6}.

\bibitem{WangZhang2011}
F.-Y.~Wang and X.-C.~Zhang,
\newblock Derivative formula and applications for degenerate diffusion semigroups,
\newblock \emph{Journal de Math\'ematiques Pures et Appliqu\'ees} \textbf{99} (2013), no.~6, 726--740.
\newblock DOI: \href{https://doi.org/10.1016/j.matpur.2012.10.007}{10.1016/j.matpur.2012.10.007}.

\end{thebibliography}
\end{document}